\documentclass[11pt]{article}
\usepackage[colorlinks]{pubpaper}
\RequirePackage{amsmath,amssymb,amsthm,mathtools}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\F}{\mathbb F}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\DeclareMathOperator{\sgn}{sgn}
\usepackage{tikz}
\usepackage[section]{placeins}
\usetikzlibrary{arrows.meta,calc,decorations.pathreplacing}

\title{Cyclic determinant coefficients, a congruence at orders $4p$, and the Alon--Tarsi conjecture at order 124}
\author{Nils Juenemann}
\date{December 16, 2026}
\hypersetup{pdftitle={Cyclic determinant coefficients, a congruence at orders 4p, and the Alon--Tarsi conjecture at order 124},pdfauthor={Nils Juenemann}}

\begin{document}
\maketitle

\begin{abstract}
Let $D_n$ be the coefficient of $x_{11} x_{12} \cdots x_{nn}$ in $\det(X)^n$, so that the Alon--Tarsi conjecture states $D_n \ne 0$ for
even $n$. I prove that for every prime $p \ge 7$
\[
  D_{4p} \equiv 864\, p^{17} c_p \pmod{p^{18}} ,
\]
where $c_p$ is an explicit fourfold correlation over $\F_p$ of the coefficients of the integral polynomial $(\det(Y)^p - \det(y_{ij}^p))/p$ for a $4 \times 4$ matrix $Y$ of
indeterminates. The proof rests on an explicit product formula for cyclic determinant coefficients at every border $dp$, $1 \le d < p$,
which also shows that the common $p$-adic factor of the weighted determinant coefficients is sharp and determines the $p$-Schaper
numbers of the rectangular partitions with at most $p(p-1)$ rows. The same method gives an additional
factor $p$ at the orders $2kp$ for $k \ge 3$ and $p > 2k + 1$. A computation gives $c_{31} = 1$, establishing the Alon--Tarsi
conjecture at order $124$, the smallest even order not covered by earlier results, and hence at every even order up to $206$.
The proofs are formalised in Lean; the computed values enter the formal proof as
data.
\end{abstract}

\section{Introduction}\label{sec:introduction}

\subsection{Background}\label{subsec:background}

The sign of a Latin square is the product of the signs of its rows and columns read as permutations, and the
Alon--Tarsi conjecture \cite{AT} states that for even $n$ the numbers $L_n^e$ and $L_n^o$ of Latin squares of order $n$
with sign $+1$ and $-1$ differ. With
\[
  D_n = [x_{11} x_{12} \cdots x_{nn}] \det(X)^n
\]
one has $L_n^e - L_n^o = (-1)^{\binom n2} D_n$ by Janssen's identity \cite[Theorem~3.2]{Janssen}, and the conjecture is
$D_n \ne 0$ for even $n$. The two counts agree to leading order \cite{Alpoge, CavenaghWanless}, so the conjecture concerns a
comparatively tiny difference, and the known criteria that decide infinitely many orders are arithmetic. The conjecture is known
for $n = p \pm 1$ with $p$ an odd prime \cite[Theorem~3.2]{Glynn}, \cite[Theorem~9]{Drisko97}, for $n = p + 3$ and
$n = p + 5$ for large ranges of primes \cite{AT26}, for ten orders $n = p + 7$ \cite{PartII}, and for $n = 2p$ whenever
$p \ge 7$ is not a Wolstenholme prime \cite{AT2p}. Together these results settle every even order $n \le 122$, and the
even orders up to $400$ that remain open are $124$, $208$, $220$, $304$ and $328$ \cite[Corollary~1.2]{AT2p}. The main result of this paper,
Theorem~\ref{thm:main}, determines the residue of $D_{4p}/p^{17}$ modulo $p$ for every prime $p \ge 7$, and a computation at $p = 31$
then proves the conjecture at order $124$.

Orders of the form $4p$, such as $124 = 4 \cdot 31$, have been claimed before: the title of a paper of
Drisko \cite{Drisko98} claims the conjecture for all orders $2^r p$, but, as Stones and Wanless explain
\cite[p.~7]{SW12}, the passage from $p$ to $2^r p$ relies on a result of Zappa that Glynn found to be unreliable. The orders
$4p$ are not reached from the orders $2p$ by any known doubling step; the proof below works directly at order $4p$. 

All the criteria mentioned above have the same shape: a power $p^e$ of a prime divides $D_n$, and the residue of $D_n/p^e$
modulo $p$ is computed and shown to be nonzero (Table~\ref{tab:residues}). The exponent $e$ grows quickly with the number
of blocks of size $p$. For $n = p \pm 1$ it is at most $2$, for $n = p + m$ it is $3$, and for $n = 2p$ it is $6$. For
$n = 4p$ it is $17$. A short transport argument shows that $p^{10}$ divides the integers $T!\,[X^T] \det(X)^{4p}$ for all
tables $T$ of nonnegative integers of order at least $4$ with all row and column sums $4p$ (Section~\ref{sec:gram}); the seven further factors of
$p$ come from the special structure of the all-ones table (Section~\ref{sec:filter}). 

\begin{table}[ht]
\centering
\small
\begin{tabular}{lccl}
\toprule
order $n$ & divisor & residue modulo $p$ & source\\
\midrule
$p - 1$ & $1$ & $D_n \equiv 1$ & \cite{Glynn}\\
$p + 1$ & $p^2$ & $D_n/p^2 \equiv 1$ & \cite{Drisko97}\\
$p + m$, $m$ odd, $3 \le m < p$ & $p^3$ & $D_n/p^3$, sum of factorials & \cite{AT26, PartI}\\
$2p$, $p \ge 5$ & $p^6$ & $D_n/p^6 \equiv 5 W_p$ & \cite{AT2p}\\
$4p$, $p \ge 7$ & $p^{17}$ & $D_n/p^{17} \equiv 864\, c_p$ & Theorem~\ref{thm:main}\\
\bottomrule
\end{tabular}
\caption{$p$-adic divisibility and nonvanishing criteria for families of even orders. Here $p$ is an odd prime, the divisor
is a power of $p$ that divides $D_n$, and a nonzero residue of $D_n$ divided by it proves $D_n \ne 0$. $W_p$ is the
Wolstenholme quotient $(\binom{2p}{p} - 2)/p^3$, and $c_p$ is defined in Section~\ref{subsec:results}.}
\label{tab:residues}
\end{table}

\subsection{Results}\label{subsec:results}

The residue is built from the coefficients of the $p$-th power of a $4 \times 4$ determinant. Let $Y = (y_{ij})$ be a
$4 \times 4$ matrix of indeterminates. For a $4 \times 4$ matrix $M$ of nonnegative integers with all row and column sums
equal to $p$, let
\[
  a(M) = [Y^M] \det(Y)^p
\]
be the coefficient of $\prod_{i,j} y_{ij}^{M_{ij}}$ in $\det(Y)^p$. Since $\det(Y)^p \equiv \det(y_{ij}^p) \pmod p$, the prime
$p$ divides $a(M)$ unless $M = pP$ for a permutation matrix $P$. Let $V$ be the space of $4 \times 4$ matrices over $\F_p$
with all row and column sums zero; it has dimension $9$. For $W \in V$ put
\[
  A(W) = \sum_{M} \frac{a(M)}{p} \bmod p ,
\]
where $M$ runs over the matrices as above that are not of the form $pP$ and reduce to $W$ modulo $p$. Equivalently, $A(W)$ is the
sum of the coefficients of the integral polynomial
\[
  \Xi_p(Y) = \frac{\det(Y)^p - \det(Y^{[p]})}{p}, \qquad Y^{[p]} = (y_{ij}^p),
\]
at all exponent matrices congruent to $W$, reduced modulo $p$: $\Xi_p$ has the coefficient $a(M)/p$ at every $M$ not of the form $pP$ and the
coefficient $0$ at the matrices $pP$. For
$u = (u_0, u_1, u_2, u_3) \in \F_p^4$ let
\[
  \mathcal C(u) = \sum A(W_0)\, A(W_1)\, A(W_2)\, A(W_3),
\]
the sum over all $(W_0, W_1, W_2, W_3) \in V^4$ with $W_0 + W_1 + W_2 + W_3 = 0$ and
$u_0 W_0 + u_1 W_1 + u_2 W_2 + u_3 W_3 = 0$, and define
\begin{equation}\label{eq:cp}
  c_p = \sum_{x, y, z \in \F_p} \mathcal C(0, x, y, z) \in \F_p .
\end{equation}

\begin{theorem}\label{thm:main}
Let $p \ge 7$ be a prime. Then $p^{17}$ divides $D_{4p}$, and
\[
  \frac{D_{4p}}{p^{17}} \equiv 864\, c_p \pmod p .
\]
\end{theorem}

The divisibility $p^{17} \mid D_{4p}$ is proved on the way, in Section~\ref{sec:filter}. The constant $864 = 2^5 3^3$ is a unit for $p \ge 7$,
so the Alon--Tarsi conjecture holds at order $4p$ whenever $c_p \ne 0$. Exchanging the summations in \eqref{eq:cp} gives a description by
ranks (Section~\ref{subsec:collisions}): $c_p$ is the sum of $\prod_i A(W_i)$ over the quadruples with $W_0 + \cdots + W_3 = 0$ whose span
has the largest possible dimension $3$.

The sum \eqref{eq:cp} is finite but large: for fixed nonconstant $u$ the conditions leave $p^{18}$ quadruples. It becomes computable for
small $p$ because $A(W)$ is zero or a single signed cofactor of a $4 \times 4$ or $3 \times 3$ integer matrix built from $W$, divided by a product of factorials (Lemma~\ref{lem:cofactor}
and Corollary~\ref{cor:weight-cases}), because
$\mathcal C$ vanishes when two colours coincide and is invariant under the affine group of $\F_p$ (Lemma~\ref{lem:colour-symmetry}), so that
only the affine classes of the sets $\{0, 1, x, y\}$ matter, and by a reduction to pairs of rows (Section~\ref{sec:computation}). This gives
the following values.

\begin{theorem}\label{thm:values}
For the primes $7 \le p \le 31$ the values of $c_p$ and of $D_{4p}/p^{17}$ modulo $p$ are
\begin{center}
\begin{tabular}{lcccccccc}
\toprule
$p$ & $7$ & $11$ & $13$ & $17$ & $19$ & $23$ & $29$ & $31$\\
\midrule
$c_p$ & $0$ & $3$ & $11$ & $0$ & $16$ & $7$ & $18$ & $1$\\
$D_{4p}/p^{17} \bmod p$ & $0$ & $7$ & $1$ & $0$ & $11$ & $22$ & $8$ & $27$\\
\bottomrule
\end{tabular}
\end{center}
\end{theorem}

At $p = 31$ the orbits of the sets $\{0, 1, x, y\}$ form $38$ classes, and the computation evaluates $\mathcal C$ once for each
class. Since $124!\, 123! / 31^7 \equiv 4!\, 3! \equiv 20 \pmod{31}$ by Wilson's theorem, the signed number
$D_{124}/(124!\, 123!)$ of reduced Latin squares of order $124$ is congruent to $27 \cdot 20^{-1} \cdot 31^{10} \equiv 6 \cdot 31^{10}$
modulo $31^{11}$.

\begin{corollary}\label{cor:124}
$D_{124} \equiv 27 \cdot 31^{17} \pmod{31^{18}}$. In particular $v_{31}(D_{124}) = 17$, and the Alon--Tarsi conjecture holds
at order $124$. Together with \cite[Corollary~1.2]{AT2p}, it holds at every even order $n \le 206$.
\end{corollary}

Here $v_p(x)$ is the exponent of the largest power of $p$ dividing an integer $x$.

All numbered statements of Sections~\ref{sec:gram} to~\ref{sec:rem}, and Theorem~\ref{thm:main} and Corollary~\ref{cor:124}, are
formalised in Lean, with two inputs taken from outside the formal proofs (Section~\ref{subsec:lean}): the
class values computed in Section~\ref{sec:computation} enter the formal proofs of Theorem~\ref{thm:values} and Corollary~\ref{cor:124} as
explicit hypotheses, and the identification of the common factor with the $p$-Schaper number in Corollary~\ref{cor:schaper} is taken from
\cite{Fayers, Ercan2}. The consequence for the orders up to $206$ rests on \cite{AT2p}.

The other orders $4p$ in Theorem~\ref{thm:values} were already covered: $28$ and $52$ by Glynn, $44$ and $68$ by Drisko, and
$76$, $92$ and $116$ by the criterion for $p + 3$. For these orders the theorem adds the exact valuation $v_p(D_{4p}) = 17$ at
$p = 11, 13, 19, 23, 29$, and $p^{18} \mid D_{4p}$ at $p = 7$ and $p = 17$. The zeros show that Theorem~\ref{thm:main} does
not decide every order $4p$ by itself. Among the orders $4p$, the first one not covered by any of the results above is
$428 = 4 \cdot 107$.

The proof rests on a structure theorem for cyclic determinant coefficients, which holds for every border $dp$ with $d < p$. For a seed
$m = (m_j)_{j \in \Z/p}$ of nonnegative integers with sum $dp$ let $C(m)$ be the circulant $p \times p$ table with entries $m_{j-i}$. The
numbers $C(m)!\, [Y^{C(m)}] \det(Y)^{dp}$ are divisible by $p^{\binom{d+1}{2}}$; let $h_{dp}(m)$ be the quotient modulo $p$, and for the
moment series $A(u) = \sum_{i=0}^{p-1} X_i u^i/i!$ of seed variables $x_j$, with $X_i = \sum_j j^i x_j$, put
$P_n(A) = -\frac1n [u^{n-1}]\, A^{p-1} A'$.

\begin{theorem}\label{thm:intro-product}
Let $p$ be an odd prime and $1 \le d < p$. In $\F_p[x_j : j \in \Z/p]/(x_j^p)$, with the sum over the profiles $m$ with all entries less than $p$,
\[
  \sum_m h_{dp}(m)\, \frac{x^m}{m!} = \varepsilon_d\, P_{p-1}(A)\, P_{2(p-1)}(A) \cdots P_{d(p-1)}(A), \qquad
  \varepsilon_d = (-1)^{\binom d2}\, \frac{(d!)^d}{\bigl(\prod_{j=1}^{d-1} j!\bigr)^2} .
\]
\end{theorem}

This is Theorem~\ref{thm:product}. More precisely, the products $P_{p-l_1}(A) \cdots P_{dp-l_d}(A)$ with $1 \le l_1 < \cdots < l_d \le p-1$ form a
basis of the space of solutions of the lowering equations of Section~\ref{subsec:moments} (Theorem~\ref{thm:basis}), and the cyclic form is
a nonzero multiple of the unique basis vector of largest weight. The generating function is homogeneous of weight $\binom{d+1}{2}(p-1)$ in the moments, and the same holds,
in an explicit form, for every border up to $p(p-1)$ (Corollary~\ref{cor:borders}). Two consequences complete the picture of the common
factor. The transport bound $p^{B_n(s)}$ of Section~\ref{sec:gram} is attained for every order $n$ and every border $s \le p(p-1)$
(Theorem~\ref{thm:sharp}), which determines the $p$-Schaper numbers of the rectangular partitions with at most $p(p-1)$ rows
(Corollary~\ref{cor:schaper}), and on every minimal support the normalised coefficients have a universal sum; for instance
$\sum h_{dp}(m) = \varepsilon_d$ over the profiles with a given support of $d + 1$ elements (Corollary~\ref{cor:support-sums}). Restricted
to the profiles with index moment $\sum_j j\, m_j = a$, the sum is $\varepsilon_d (\mathbf 1_{a=0} - \binom{d+1}{2})$
(Corollary~\ref{cor:index-moments}); for $d = 4$ and $a = 0$ this is the source of the constant $864$. The block
reduction works for all even $d \ge 4$ and gives the following.

\begin{theorem}\label{thm:intro-blocks}
Let $d \ge 4$ be even and $p > d + 1$ a prime. Then $p^{\binom{d+1}{2} + 2d - 1}$ divides $D_{dp}$, and the residue is a sum over a double
star with $(d-1)^2$ phases of the cyclic form (Theorem~\ref{thm:double-star}). For $d = 2k \ge 6$ the residue vanishes: $p^{2k^2 + 5k}$ divides $D_{2kp}$ for
$k \ge 3$ and $p > 2k + 1$.
\end{theorem}

The phases need the weight $(d-1)^2 (p-1)$, which exceeds $\binom{d+1}{2}(p-1)$ for $d \ge 6$. At
order $4p$ the cyclic form has exactly one unit of $p - 1$ more than the nine phases need, and on the whole solution space of the lowering
equations the phase functional is $c_p$ times the coefficient of a single monomial after the projection onto the index moment $0$
(Theorem~\ref{thm:kernel-functional}); applied to the cyclic form this gives the constant $864$. Section~\ref{sec:rem} writes $c_p$ as $-T_{p-1}/45$ for an integer sequence $T_n$ defined by a fixed power series
(Proposition~\ref{prop:universal}).

\subsection{Idea and roadmap}\label{subsec:roadmap}

Write a matrix of order $4p$ as three upper blocks and one lower block of $p$ rows, and split its columns into four blocks
of $p$. Expanding $\det(X)^{4p}$ along the lower block gives a polynomial in the upper $3p \times 4p$ matrix whose coefficients
are combinations of the integers $T!\,[Y^T] \det(Y)^{4p}$, where $T$ runs over $p \times p$ tables with all row and column sums
$4p$ and $T! = \prod_{i,j} T_{ij}!$. These integers are divisible by $p^{10}$ (Section~\ref{sec:gram}), and the orderings of the
rows give one more factor $p$; for the constant table $4J_p$, whose rows are all equal, the extra factor comes from Lemma~\ref{lem:four-J}. Independent cyclic rotations of the three row blocks and the four column blocks act on the
binary evaluations given by inclusion and exclusion, with stabilisers of dimension at most one on the evaluations that contribute; this gives six further factors
$p$ and leaves only circulant blocks modulo $p$. In this way $D_{4p}/p^{17}$ becomes a sum over a double star of extractions of the
cyclic form $H$, the generating function of the numbers $T!\,[Y^T] \det(Y)^{4p}/p^{10}$ for circulant tables $T$.

Section~\ref{sec:gram} proves the transport bound and its consequences for group rings and top coefficients. Section~\ref{sec:gram-form}
proves the product formula for the cyclic forms of all borders $dp$: they are covariant under multiplication of seeds and satisfy lowering
equations in the moments, which reduces them to $d + 1$ seed positions, and there a norm reduction on a cyclic covering and an
interpolation identify them with the product; the sharpness of the transport bound follows. Section~\ref{sec:filter} carries out the block
reduction for all even $d$ and replaces the binary evaluations by phases. Section~\ref{sec:factorisation} uses one derivation on the
normalised seeds of the double star to show that the phase functional is constant on the lowering kernel, that only the weights $9(p-1)$
and $10(p-1)$ contribute, and that at the trivial seeds a form of weight $9(p-1)$ becomes a coefficient of a $4 \times 4$ determinant.
Section~\ref{sec:colours} expands these coefficients into four colours; the vanishing of the square of the residue weight
(Lemma~\ref{lem:square-zero}) makes the colour sum divisible by a Vandermonde power, and all coefficients of the quotient with exponents less
than $p$ are proportional to $c_p$ (Proposition~\ref{prop:Q-coefficients}). The derivation and the projection onto the index moment $0$ then
give the value on the top form, and $D_{4p}/p^{17} \equiv 864\, c_p$ (Theorem~\ref{thm:kernel-functional}).
Section~\ref{sec:computation} describes the computation for Theorem~\ref{thm:values}, and Section~\ref{sec:rem} the universal
sequence, the zeros at $7$ and $17$ and the open questions.
Figure~\ref{fig:proofmap} shows how the parts fit together.

\begin{figure}[ht]
\centering
\resizebox{0.92\textwidth}{!}{\begin{tikzpicture}[
  font=\footnotesize,
  box/.style={draw=black!60, rounded corners=2pt, align=center, text width=3.0cm, minimum height=1.05cm, inner sep=3pt, fill=blue!6},
  main/.style={box, fill=orange!15},
  cons/.style={box, fill=green!8, dashed},
  arr/.style={-{Stealth[length=2.2mm]}, thick, black!65},
  carr/.style={arr, dashed}]
  \node[box] (in4) at (3.7,2.3) {norm reduction, alternating formula, nilpotent series\\ Props.~\ref{prop:norm}, \ref{prop:alternating}, Lemma~\ref{lem:invariance}};
  \node[box] (t49) at (7.4,2.3) {product formula, index moments\\ $H_{dp} = \varepsilon_d \prod_i P_{ib}(A)$\\ Thm.~\ref{thm:product}, Cor.~\ref{cor:index-moments}};
  \node[cons] (shp) at (11.1,2.3) {sharp bound, support sums\\ Thm.~\ref{thm:sharp}, Cor.~\ref{cor:support-sums}};
  \node[box] (c23) at (0,0) {content $p^{10}$, group rings\\ Prop.~\ref{prop:content}, \ref{prop:group-ring}};
  \node[box] (t31) at (3.7,0) {double star, phases\\ $p^{e_d} \mid D_{dp}$\\ Theorem~\ref{thm:double-star}};
  \node[box] (t56) at (7.4,0) {derivation, trivial seeds\\ $\mathcal F_G$ constant on $\mathcal K_4$\\ Prop.~\ref{prop:independent}, Lemma~\ref{lem:trivial-seeds}};
  \node[cons] (kp) at (11.1,0) {$p^{2k^2+5k} \mid D_{2kp}$, $k \ge 3$\\ Corollary~\ref{cor:2kp}};
  \node[box] (t12) at (0,-2.3) {values of $c_p$, $7 \le p \le 31$\\ Theorem~\ref{thm:values}};
  \node[main] (c13) at (3.7,-2.3) {AT at order $124$\\ Corollary~\ref{cor:124}};
  \node[main] (t11) at (7.4,-2.3) {$D_{4p}/p^{17} \equiv 864\, c_p$\\ Theorem~\ref{thm:main}};
  \node[box] (t65) at (11.1,-2.3) {phase functional\\ $\mathcal F_G = c_p\, L(G)$\\ Theorem~\ref{thm:kernel-functional}};
  \node[box] (p72) at (0,-4.6) {row pairs, computation\\ Prop.~\ref{prop:blocks}};
  \node[cons] (p81) at (7.4,-4.6) {$c_p \equiv -T_{p-1}/45$\\ Prop.~\ref{prop:universal}};
  \node[box] (l66) at (11.1,-4.6) {$\mathcal A^2 = 0$, four colours, weight $9(p-1)$\\ Lemma~\ref{lem:square-zero}, Props.~\ref{prop:Q-coefficients}, \ref{prop:weight-9b}};
  \draw[arr] (in4) -- (t49);
  \draw[carr] (t49) -- (shp);
  \draw[arr] (t49.south west) -- (t31.north east);
  \draw[arr] (t49) -- (t56);
  \draw[arr] (c23) -- (t31);
  \draw[arr] (t31) -- (t56);
  \draw[carr] (t49.south east) -- (kp.north west);
  \draw[arr] (t56.south east) -- (t65.north west);
  \draw[arr] (l66) -- (t65);
  \draw[arr] (t65) -- (t11);
  \draw[arr] (t11) -- (c13);
  \draw[arr] (t12) -- (c13);
  \draw[arr] (p72) -- (t12);
  \draw[carr] (t65.south west) -- (p81.north east);
\end{tikzpicture}}
\caption{The structure of the proof. Dashed boxes are further consequences of the results.}
\label{fig:proofmap}
\end{figure}

\section{Weighted coefficients and their common factor}\label{sec:gram}

Throughout the paper a \emph{table} is a square matrix of nonnegative integers, and a table is \emph{regular} with border
$s$ if all its row and column sums equal $s$. For an $n \times n$ table $T$ let $T! = \prod_{i,j} T_{ij}!$, and define the
\emph{weighted coefficient}
\[
  G_s(T) = T!\, [Y^T] \det(Y)^s ,
\]
where $Y$ is an $n \times n$ matrix of indeterminates. It is zero unless $T$ is regular with border $s$, and
$D_n = G_n(J_n)$ for the all-ones table $J_n$ of order $n$. The factorials make these numbers behave well under the
elimination of one row and one column, which is the content of the next lemma. Since $\det(Y^{\mathsf T}) = \det(Y)$ and a
permutation of the rows changes $\det(Y)^s$ by a sign, $G_s(T)$ is unchanged by transposition and changes at most by a sign
under permutations of the rows or columns of $T$.

\begin{lemma}\label{lem:transport}
Let $T$ be a regular $n \times n$ table with border $s$ and $n \ge 2$, and write its first row as $(a, \gamma_2, \dots, \gamma_n)$, its first
column as $(a, \beta_2, \dots, \beta_n)^{\mathsf T}$ and its lower right block as $C$. Then
\[
  G_s(T) = (-1)^{s - a}\, a!\, \beta!\, \gamma! \sum_{U} \frac{G_s(C + U)}{U!} ,
\]
where $U$ runs over the $(n-1) \times (n-1)$ tables with row sums $\beta_2, \dots, \beta_n$ and column sums
$\gamma_2, \dots, \gamma_n$, and $\beta! = \prod_i \beta_i!$, $\gamma! = \prod_j \gamma_j!$.
\end{lemma}

Since $\beta!/U! = \prod_i \binom{\beta_i}{U_{i2}, \dots, U_{in}}$ is an integer, the right side is $a!\,\gamma!$ times an
integer combination of weighted coefficients of order $n - 1$.

\begin{proof}
Write the generic matrix as $Y = \begin{pmatrix} x & c^{\mathsf T} \\ b & Y' \end{pmatrix}$. Over $\Q[Y][x^{-1}]$ the
Schur complement gives $\det(Y) = x \det(Z)$ with $Z = Y' - b c^{\mathsf T}/x$, so $\det(Y)^s = x^s \det(Z)^s$. Expand
$\det(Z)^s = \sum_E ([Z^E] \det(Z)^s)\, Z^E$ and each entry power
\[
  Z_{ij}^{E_{ij}} = \sum_{U_{ij} = 0}^{E_{ij}} \binom{E_{ij}}{U_{ij}}\, y_{ij}^{E_{ij} - U_{ij}}\, (-1)^{U_{ij}} b_i^{U_{ij}}
  c_j^{U_{ij}} x^{-U_{ij}} .
\]
The monomial $Y^T$ arises exactly when $E = C + U$, the row sums of $U$ are the $\beta_i$, its column sums are the
$\gamma_j$, and $|U| = s - a$; the last condition follows from the others, since $\sum_i \beta_i = s - a$ for a regular table. Hence
\[
  [Y^T] \det(Y)^s = (-1)^{s-a} \sum_U \prod_{i,j} \binom{C_{ij} + U_{ij}}{U_{ij}}\, [Z^{C + U}] \det(Z)^s .
\]
Multiplying by $T! = a!\, \beta!\, \gamma!\, C!$ and using $C! \prod_{i,j} \binom{C_{ij} + U_{ij}}{U_{ij}} = (C + U)!/U!$ gives
the lemma.
\end{proof}

The lemma gives a lower bound for the $p$-adic valuation by induction on $n$. For a prime $p$ and $j \ge 1$ put
\[
  g_j(s) = \max\Bigl(0, \Bigl\lceil \frac{s - j(p-1)}{p} \Bigr\rceil\Bigr), \qquad B_n(s) = \sum_{j=1}^n g_j(s) .
\]
If $x_1, \dots, x_j$ are nonnegative integers with sum $s$, then
$\sum_i v_p(x_i!) \ge \sum_i \lfloor x_i/p \rfloor \ge g_j(s)$, since $x_i \le p \lfloor x_i/p \rfloor + p - 1$. In words, a
row of length $j$ and sum $s$ carries at least $g_j(s)$ factors $p$ in the product of the factorials of its entries.

\begin{proposition}\label{prop:content}
Let $p$ be a prime and $T$ an $n \times n$ table that is regular with border $s$. Then $p^{B_n(s)}$ divides $G_s(T)$. If
some row or column of $T$ has entries $x_1, \dots, x_n$ with $\sum_i v_p(x_i!) > g_n(s)$, then $p^{B_n(s) + 1}$ divides
$G_s(T)$.
\end{proposition}

\begin{proof}
For $n = 1$ the table is $(s)$ and $G_s((s)) = s!$, which is divisible by $p^{g_1(s)}$. For $n \ge 2$, permute the rows and
columns, and transpose if necessary, so that a row or column of largest valuation $\sum_i v_p(x_i!)$ becomes the first row.
By Lemma~\ref{lem:transport}, $G_s(T)$ is $a!\,\gamma!$ times an integer combination of the numbers $G_s(C + U)$, which are
weighted coefficients of regular tables of order $n - 1$ with border $s$. By induction they are divisible by
$p^{B_{n-1}(s)}$, and $v_p(a!\,\gamma!) \ge g_n(s)$, with strict inequality in the second case.
\end{proof}

Proposition~\ref{prop:content} is the first term of the bound in \cite[Theorem~2.4]{AT1116}, which also contains the higher terms of
Legendre's formula; for the borders $s < p^2$, in particular for all borders of this paper, the two bounds agree. The new point here is that
the bound is attained (Theorem~\ref{thm:sharp}). For the borders $dp$ with $d < p$ the bound is the same for all orders $n \ge d$.

\begin{corollary}\label{cor:content}
Let $p$ be a prime, $1 \le d < p$, $q = \binom{d+1}{2}$ and $n \ge d$. Then $B_n(dp) = d + (d-1) + \cdots + 1 = q$, and $p^q$
divides $G_{dp}(T)$ for every regular $n \times n$ table $T$ with border $dp$. If $n \ge d + 1$ and some entry of $T$ is at least
$p$, then $p^{q+1}$ divides $G_{dp}(T)$. In particular $p^{10}$ divides $D_{4p}$ for $p \ge 5$.
\end{corollary}

\begin{proof}
For $1 \le j \le d$ one has $(dp - j(p-1))/p = d - j + j/p$ with $0 < j/p < 1$, so $g_j(dp) = d + 1 - j$. For $j \ge d + 1$,
$dp - j(p-1) \le d + 1 - p \le 0$, so $g_j(dp) = 0$. In particular $g_n(dp) = 0$ for $n \ge d + 1$, and an entry $x \ge p$ gives
$v_p(x!) \ge 1$, so Proposition~\ref{prop:content} gives the extra factor. Finally $D_{4p} = G_{4p}(J_{4p})$.
\end{proof}

Section~\ref{subsec:sharp} shows that the bound of Proposition~\ref{prop:content} is attained for every border up to $p(p-1)$. The
same bound holds in group rings.

\begin{proposition}\label{prop:group-ring}
Let $Y = (Y_{ij})$ be an $n \times n$ matrix of elements of a finite abelian group $\Gamma$ of exponent $p$, and $X_{ij} = Y_{ij} - 1$
in the integral group ring $\Z[\Gamma]$. Then $\det(X)^s \in p^{B_n(s)}\, \Z[\Gamma]$ for every $s \ge 0$.
\end{proposition}

\begin{proof}
The integer polynomial $(z - 1)^p - (z^p - 1)$ is $p$ times a polynomial that vanishes at $z = 1$, hence equal to $p (z-1) h(z)$ with
$h \in \Z[z]$. For $Y \in \Gamma$ one has $Y^p = 1$, so $X = Y - 1$ satisfies $X^p = p X h(Y)$, and by induction
$X^{1 + k(p-1)} \in p^k X\, \Z[\Gamma]$. Hence $X^a \in p^{\lfloor (a-1)/(p-1) \rfloor} \Z[\Gamma]$ for $a \ge 1$. By Legendre's formula
$v_p(a!) = (a - \sigma_p(a))/(p-1) \le (a-1)/(p-1)$, with $\sigma_p$ the digit sum, so each monomial $X^M$ lies in $p^{v_p(M!)} \Z[\Gamma]$.
The coefficient of $X^M$ in $\det(X)^s$ is the integer $G_s(M)/M!$, whose valuation is at least $B_n(s) - v_p(M!)$ by
Proposition~\ref{prop:content}.
\end{proof}

The last general tool is the behaviour of top coefficients under linear changes of variables in characteristic $p$.

\begin{lemma}\label{lem:top}
Let $\mathbb K$ be a field of characteristic $p$, $b = p - 1$, and $R_{\mathbb K} = \mathbb K[z_1, \dots, z_n]/(z_1^p, \dots, z_n^p)$. A linear change of variables
$z \mapsto Gz$ with $G \in \mathrm{GL}_n(\mathbb K)$ induces an automorphism of $R_{\mathbb K}$, and for every form $F$ of degree $nb$,
$[z_1^b \cdots z_n^b]\, F(Gz) = \det(G)^b\, [z_1^b \cdots z_n^b]\, F(z)$.
\end{lemma}

\begin{proof}
Since $(\sum_k g_{jk} z_k)^p = \sum_k g_{jk}^p z_k^p$, the change maps the ideal generated by the $z_j^p$ to itself. The part of degree $nb$ of
$R_{\mathbb K}$ is spanned by $z_1^b \cdots z_n^b$, so the automorphism acts there by a scalar $\chi(G)$, and $\chi$ is multiplicative. A diagonal matrix
acts by the product of its entries to the power $b$, and an elementary matrix $z_1 \mapsto z_1 + c z_2$ acts trivially, since
$(z_1 + c z_2)^b z_2^b \equiv z_1^b z_2^b$. Hence $\chi(G) = \det(G)^b$.
\end{proof}

The block decomposition of Section~\ref{sec:filter} expands $\det(X)^{dp}$ along $p$ rows, and its coefficients are weighted
coefficients of $p \times p$ tables with border $dp$. Among these, one table needs an extra factor that Proposition~\ref{prop:content}
does not give.

\begin{lemma}\label{lem:four-J}
Let $d \ge 2$ be even, $p > d + 1$ a prime, $q = \binom{d+1}{2}$, and let $dJ_p$ be the $p \times p$ table with all entries $d$. Then
$p^{q+1}$ divides $G_{dp}(dJ_p)$.
\end{lemma}

\begin{proof}
Write $s = dp$ and $h(T) = G_s(T)/p^q$ for regular $p \times p$ tables $T$ with border $s$; these are integers by
Corollary~\ref{cor:content}. Fix two columns $a \ne b$. Replacing column $a$ of the generic matrix $Y$ by
$Y_{\cdot a} + t\, Y_{\cdot b}$ does not change $\det(Y)$, so in $\det(Y)^s$ after this substitution the coefficient of
$t^p Y^L$ is zero for every table $L$. Take for $L$ the table with all entries of column $a$ equal to $d - 1$, all entries of
column $b$ equal to $d + 1$, and all other entries $d$. Its row sums are $s$, and its columns $a$ and $b$ have sums $s - p$ and
$s + p$. Collecting terms as in the proof of Lemma~\ref{lem:transport} gives
\[
  0 = \sum_{u} \prod_{i=1}^p \binom{L_{ia} + u_i}{u_i}\, [Y^{L_u}] \det(Y)^s ,
\]
where $u$ runs over the vectors in $\{0, \dots, d+1\}^p$ with $|u| = p$ and $L_u$ is $L$ with $u$ added to column $a$ and
subtracted from column $b$. Each $L_u$ is regular with border $s$, and
$L!\, \prod_i \binom{L_{ia} + u_i}{u_i} / L_u! = \prod_i \binom{L_{ib}}{u_i} = \prod_i \binom{d+1}{u_i}$. Multiplying by
$L!$ and dividing by $p^q$ therefore gives
\[
  0 = \sum_u \prod_{i=1}^p \binom{d+1}{u_i}\, h(L_u) .
\]
A cyclic shift of the rows maps $u$ to a shifted vector and $L_u$ to a table with permuted rows; since $s$ is even, $h$ is
unchanged. Every orbit of length $p$ contributes a multiple of $p$. The only fixed vector is $u = (1, \dots, 1)$, with
weight $(d+1)^p \equiv d + 1 \pmod p$ and $L_u = dJ_p$. Hence $(d + 1)\, h(dJ_p) \equiv 0 \pmod p$, and $p > d + 1$ gives the lemma.
\end{proof}

\section{Cyclic determinant forms}\label{sec:gram-form}

The weighted coefficients of circulant tables have generating functions that, normalised by the common factor of
Proposition~\ref{prop:content}, are explicit products of forms of degree $p$ (Theorem~\ref{thm:product}), and the bound of
Proposition~\ref{prop:content} is sharp (Theorem~\ref{thm:sharp}). Throughout, $p$ is an odd prime and $b = p - 1$.

\subsection{Circulants and seeds}\label{subsec:seeds}

Index the rows and columns of a $p \times p$ matrix by $\Z/p$. A \emph{seed} is a vector $x = (x_d)_{d \in \Z/p}$ with
entries in some commutative ring, and $C(x)$ is the circulant matrix with $C(x)_{ij} = x_{j - i}$. It is convenient to
identify a seed with the element $\sum_d x_d t^d$ of the group algebra over $\Z/p$; then $C(xy) = C(x) C(y)$. Write
$\bar x = \sum_d x_d$ for the augmentation. Over $\F_p$ the group algebra is $\mathsf A = \F_p[t]/(t^p - 1) = \F_p[t]/((t-1)^p)$, a
local ring whose units are the elements with $\bar x \ne 0$. Since the eigenvalues of $C(x)$ are the values of $x$ at the
$p$-th roots of unity, which are all congruent to $\bar x$ modulo a prime above $p$,
\begin{equation}\label{eq:circ-det}
  \det C(x) \equiv \bar x^{\,p} \pmod p .
\end{equation}
More generally, for a $k \times k$ matrix $b$ over the group algebra, the block matrix $(C(b_{ij}))$ of order $kp$ has
determinant congruent to $\overline{\det_{\mathsf A} b}^{\,p}$ modulo $p$, where $\det_{\mathsf A} b$ is the determinant over the
commutative ring $\mathsf A$. Indeed, over $\Q(\zeta)$ with $\zeta$ a primitive $p$-th root of unity, the Fourier matrix diagonalises all
circulants at once, so for integral seeds the block matrix is similar to the direct sum of the $k \times k$ matrices $b(\zeta^e)$,
$e \in \Z/p$. Its determinant is therefore $\prod_e (\det b)(\zeta^e)$, an identity in $\Z[\zeta]$, and modulo the prime $(1 - \zeta)$
above $p$ every factor is congruent to $(\det b)(1)$.

For $0 \le s \le bp$ let $B(s) = B_p(s)$ be the exponent of Proposition~\ref{prop:content} for $p \times p$ tables. A \emph{profile} with
border $s$ is a seed $m$ of nonnegative integers with $|m| = \sum_j m_j = s$. Then $C(m)$ is a regular table with border $s$, and
$p^{B(s)}$ divides $G_s(C(m))$. Put $h_s(m) = G_s(C(m))/p^{B(s)} \bmod p$ and
\[
  H_s(x) = \sum_m h_s(m)\, \frac{x^m}{m!} \in R = \F_p[x_j : j \in \Z/p]/(x_j^p : j \in \Z/p) ,
\]
the sum over the profiles with border $s$ and all entries less than $p$; call $H_s$ the \emph{cyclic form} of border $s$. It is homogeneous
of degree $s$, and it is invariant under translations and under the scalings $x_j \mapsto x_{rj}$, $r \in \F_p^\times$: a translation permutes the
columns of $C(m)$ by a cyclic shift, an even permutation, and a scaling permutes the rows and the columns by the same permutation, so
the two signs cancel. Since $g_p(s) = 0$ for $s \le bp$, a $p \times p$ table with
border $s$ and an entry at least $p$ has $p^{B(s)+1} \mid G_s(T)$ by Proposition~\ref{prop:content}; in particular $h_s(m) = 0$ if an entry
of $m$ is at least $p$. The main case is $s = dp$ with $1 \le d \le b$, where $B(dp) = q = \binom{d+1}{2}$ by Corollary~\ref{cor:content}.
For $d = 4$ and $p \ge 7$ write $h = h_{4p}$ and $H = H_{4p}$; this is the form used in Sections~\ref{sec:factorisation} and~\ref{sec:colours}.

\subsection{Covariance}\label{subsec:covariance}

\begin{lemma}\label{lem:covariance}
Let $u$ be a seed of independent variables and $xu$ the product in the group algebra. Then in $R[u]$
\[
  H_s(xu) = \bar u^{\,s}\, H_s(x) .
\]
\end{lemma}

\begin{proof}
Let $Y$ and $L$ be $p \times p$ matrices of indeterminates, and let $E$ be a $p \times p$ table with all entries less than $p$.
Expanding $(YL)^T = \prod_{i,k} (\sum_j Y_{ij} L_{jk})^{T_{ik}}$ by the multinomial theorem,
\[
  [Y^E] \det(YL)^s = \sum_T G_s(T) \sum_{n} \prod_{i,j,k} \frac{L_{jk}^{n_{ijk}}}{n_{ijk}!} ,
\]
where $T$ runs over the regular tables with border $s$ and $n$ over the arrays of nonnegative integers with
$\sum_j n_{ijk} = T_{ik}$ and $\sum_k n_{ijk} = E_{ij}$. The denominators are units, since $n_{ijk} \le E_{ij} < p$. Divide by
$p^{B(s)}$ and reduce modulo $p$. The tables $T$ with an entry at least $p$ disappear, and for
the others the inner sum is $[Y^E] (YL)^T/T!$, with $T!$ a unit. Hence, with
\[
  \mathcal G(Z) = \sum_{T} \frac{G_s(T)}{p^{B(s)}}\, \frac{Z^T}{T!} \bmod p ,
\]
the sum over the regular tables $T$ with all entries less than $p$, one has
$p^{-B(s)} [Y^E] \det(YL)^s \equiv [Y^E]\, \mathcal G(YL)$ for every such $E$. Since $\det(YL)^s = \det(L)^s \det(Y)^s$, it follows
that $\mathcal G(YL) = \det(L)^s\, \mathcal G(Y)$ modulo the $p$-th powers of the entries of $Y$.

Now let $L = C(l)$ be a circulant with a seed $l$ of variables, and let $S$ be the cyclic shift matrix. Since $G_s(T)$ is
invariant under simultaneous permutations of rows and columns and $C(l)$ commutes with $S$, the polynomial $\mathcal G(Y C(l))$
is invariant under $Y \mapsto S Y S^{-1}$. On invariant polynomials in the truncated ring, let $\Phi$ discard all monomials
not fixed by the rotation and send the fixed monomial $\prod_{i,d} Y_{i,i+d}^{v_d}$ to $y^v$, in $\F_p[y]/(y_d^p)$. The map
$\Phi$ is multiplicative, because pairs of monomials with a fixed product that are not both fixed form rotation orbits of
length $p$. In $\mathcal G(YC(l))$ the nonfixed $T$ cancel in their orbits on every fixed monomial. For a fixed $T = C(v)$ one
has $T! = (v!)^p \equiv v!$, and
\[
  \Phi\Bigl(\prod_i (Y C(l))_{i, i+d}\Bigr) = \sum_e y_e\, l_{d-e}^p ,
\]
since only the choices with a constant offset $e$ are fixed. By multiplicativity, $\Phi(\mathcal G(Y C(l))) = H_s(y\, l^{[p]})$,
where $l^{[p]}$ is the seed with entries $l_d^p$. On the other side, $\Phi(\det(C(l))^s \mathcal G(Y)) = \bar l^{\,ps} H_s(y)$ by
\eqref{eq:circ-det}. Since $\bar l^{\,p}$ is the augmentation of $l^{[p]}$ and the $l_d^p$ are algebraically independent, the
lemma follows with $u = l^{[p]}$.
\end{proof}

\subsection{Moments and the lowering equations}\label{subsec:moments}

The covariance is best expressed in moments. For a seed $x$ put
\[
  X_i = \sum_{j \in \F_p} j^i x_j \quad (0 \le i \le b), \qquad 0^0 = 1, \qquad Y_i = X_i / i! .
\]
The Vandermonde matrix $(j^i)$ is invertible over $\F_p$, so the $X_i$ are coordinates on the space of seeds, and since the
change of coordinates is linear it preserves the ideal generated by the $p$-th powers. Give $X^\alpha = \prod_i X_i^{\alpha_i}$
the \emph{weight} $\sum_i i \alpha_i$. A scaling $x_j \mapsto x_{rj}$ multiplies $X_i$ by $r^{-i}$, so by the scaling invariance
of $H_s$ every weight occurring in $H_s$ is a multiple of $b$. For the product of two seeds,
$\sum_n n^i (xu)_n = \sum_{j} \binom ij X_j U_{i-j}$ with the moments $U_k$ of $u$, so in the coordinates $Y_i$ and
$U_k/k!$ the product of seeds is the product of truncated power series. Comparing in Lemma~\ref{lem:covariance} the terms
linear in $U_k/k!$ at $U_0 = 1$ gives the \emph{lowering equations}
\begin{equation}\label{eq:lowering}
  D_k H_s = 0, \qquad D_k = \sum_{i=k}^{b} Y_{i-k}\, \partial_{Y_i}, \qquad 1 \le k \le b .
\end{equation}
Each weight component of $H_s$ satisfies \eqref{eq:lowering} separately, since $D_k$ lowers the weight by $k$.

\begin{proposition}\label{prop:triangular}
Let $1 \le d \le b$ and let $F$ be a nonzero form of degree $dp$ in the truncated ring
$\F_p[Y_0, \dots, Y_b]/(Y_0^p, \dots, Y_b^p)$ with $D_k F = 0$ for $1 \le k \le b$. Then the lexicographically smallest monomial of $F$, in the order $Y_0, Y_1, \dots$, is of the
form $Y_0^{p - l_0} Y_1^{p - l_1} \cdots Y_d^{p - l_d}$ with all $l_i \ge 1$ and $\sum_i l_i = p$. In particular the restriction to
$Y_{d+1} = \cdots = Y_b = 0$ is injective on such forms.
\end{proposition}

\begin{proof}
Work more generally with variables $Y_0, \dots, Y_{n-1}$, $n \le p$, truncated at exponent $p$, and the operators $D_k$ restricted
to them. Write $F = \sum_a Y_0^a F_a$ with $F_a$ free of $Y_0$. The coefficient of $Y_0^{a+1}$ in $D_j F = 0$ gives, for $a < b$,
\[
  \partial_{Y_j} F_a = - \sum_{i > j} Y_{i-j}\, \partial_{Y_i} F_{a+1} .
\]
By descending induction on $a$ this shows $\partial_{Y_j} F_a = 0$ for all $j > n - p + a$: for $a = b$ there is nothing to
prove, and on the right side $i > j > n - p + a$ forces $i > n - p + a + 1$. Since all exponents are less than $p$,
$\partial_{Y_j} F_a = 0$ means that $F_a$ does not involve $Y_j$. For the smallest $a$ with $F_a \ne 0$, the coefficient of
$Y_0^a$ in $D_j F = 0$ shows that $F_a$ satisfies the same equations in the variables $Y_1, Y_2, \dots$, shifted down by one, and $F_a$ involves at most $n - (p - a)$ of them, none if this number is not positive.

Apply this repeatedly to the lexicographically smallest monomial $Y_0^{\alpha_0} Y_1^{\alpha_1} \cdots$ of $F$, starting with
$n = p$: after the steps $0, \dots, i-1$ at most $p - \sum_{t < i} (p - \alpha_t)$ variables remain. Let $k$ be the last index
with $\alpha_k > 0$. Then $\sum_{t < k} (p - \alpha_t) < p$, and every term $p - \alpha_t$ is positive, so
\[
  0 < \sum_{t \le k} (p - \alpha_t) = (k + 1)p - dp < 2p .
\]
Hence $k = d$ and $\sum_{t \le d} (p - \alpha_t) = p$, which is the first statement with $l_t = p - \alpha_t$. If $F$ vanishes
at $Y_{d+1} = \cdots = Y_b = 0$, its smallest monomial cannot be of this form, so the restriction is injective.
\end{proof}

\begin{corollary}\label{cor:support}
Let $F$ be as in Proposition~\ref{prop:triangular}. Then the restriction of $F$ to the seeds supported on any set $S \subset \F_p$ of $d + 1$
elements is nonzero.
\end{corollary}

\begin{proof}
On these seeds the moments $X_0, \dots, X_d$ are coordinates, by the Vandermonde matrix on $S$, and for $i > d$ the
moment $X_i$ is a linear combination of $X_0, \dots, X_d$, so substituting it lowers the weight. Let $F_w$ be the component of $F$ of
largest weight. It satisfies the lowering equations, so $F_w$ does not vanish at $X_{d+1} = \cdots = X_b = 0$ by
Proposition~\ref{prop:triangular}, and this is the component of weight $w$ of the restriction; the reduction modulo the $p$-th
powers preserves weights, and the other components of $F$ contribute only smaller weights.
\end{proof}

\subsection{Power series with nilpotent coefficients}\label{subsec:invariance}

The product formula and the four colours of Section~\ref{sec:colours} rest on one property of the expression $A^b A'$. Write
$\Delta(u) = \prod_{i<j} (u_j - u_i)$ for variables $u_1, \dots, u_k$. Let $I$ be
an ideal of a commutative $\F_p$-algebra in which every element has vanishing $p$-th power (this does not mean $I^p = 0$), and let
$A(u)$ be a polynomial with coefficients in $I$. Put $\mathcal N = A^b A'$, and for $n > 0$ with $p \nmid n$ let
\[
  P_n(A) = -\frac1n\, [u^{n-1}]\, A(u)^b A'(u), \qquad
  \mathcal P_l(A) = \prod_{i=1}^k P_{ip - l_i}(A) \quad (1 \le l_i \le b)
\]
for $k \ge 1$ and $l = (l_1, \dots, l_k)$. For the moment series $A(u) = \sum_{i=0}^b X_i u^i/i! = \sum_i Y_i u^i$, in the truncated
ring of the moments, the multinomial theorem gives $P_n(A) = \sum_\alpha \prod_i Y_i^{\alpha_i}/\alpha_i!$ over the exponent vectors
with $|\alpha| = p$, all $\alpha_i < p$ and weight $n$, because the coefficient of $Y^\alpha$ in $A^b A'$ is
$b!\, \sum_i i \alpha_i/\alpha!$ and $b! \equiv -1$. In particular $P_n(A)$ has degree $p$ and weight $n$.

\begin{lemma}\label{lem:invariance}
Let $k \ge 1$ and let $u = (u_1, \dots, u_k)$.
\begin{enumerate}[label=(\alph*)]
\item $\Delta(u)^p$ divides $\prod_{i=1}^k \mathcal N(u_i)$, and also $A(u_i)^b C(u_i) \prod_{j \ne i} \mathcal N(u_j)$ for every polynomial $C$ with
coefficients in the algebra.
\item $[\prod_i u_i^{b - l_i}]\, \prod_i \mathcal N(u_i)/\Delta(u)^p = (\prod_i l_i)\, \mathcal P_l(A)$; in particular $\mathcal P_l$ is
alternating in $l$. If $n_1, \dots, n_k > 0$ are prime to $p$ with $\sum_i \lfloor n_i/p \rfloor < \binom k2$, then
$\prod_i P_{n_i}(A) = 0$.
\item $\mathcal P_l(A)$ depends only on $A$ modulo $u^p$, among polynomials with coefficients in $I$.
\item Let $\delta$ be a derivation of the algebra with $\delta I \subset I$ and $\delta A \equiv u^j A' \pmod{u^p}$ for some $j \ge 0$.
Then $\delta\, \mathcal P_l(A)$ is obtained by replacing, in turn, each factor $P_n$ by $(n + 1 - j) P_{n+1-j}$ and adding; here a
factor with $n + 1 - j \le 0$ or $p \mid n + 1 - j$ is replaced by zero.
\item Let $\delta$ be a derivation of the algebra with $\delta I \subset I$ and $\delta A \equiv u^j A \pmod{u^p}$ for some $j \ge 0$.
Then $\delta\, \mathcal P_l(A) = 0$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) In two variables write $A(w) = A(v) + (w - v) E(v, w)$. Since $A(v)^p = 0$, $A(v)^b A(w)^b = (w - v)^b A(v)^b E^b$; moreover
$A'(w) = E + (w - v) \partial_w E$ and $E^p = 0$, as the coefficients of $E$ lie in $I$. Hence $\mathcal N(v) \mathcal N(w)$ and $A(v)^b C(v) \mathcal N(w)$
are divisible by $(w - v)^p$. Writing the coefficients in a basis of the algebra over $\F_p$, these divisibilities for all pairs
combine to divisibility by $\Delta(u)^p$, because the $(u_j - u_i)^p$ are pairwise coprime in $\F_p[u]$.

(b) Every term of $\Delta(u)^p = \Delta(u_1^p, \dots, u_k^p)$ has as exponents a permutation of $0, p, \dots, (k-1)p$. Extracting
$\prod_i u_i^{n_i - 1}$ from $\prod_i \mathcal N(u_i) = \Delta(u)^p \cdot (\prod_i \mathcal N(u_i)/\Delta(u)^p)$ therefore gives zero when
$\sum_i \lfloor n_i/p \rfloor < \binom k2$. For $n_i = ip - l_i$ a term with the exponent $(\sigma(i) - 1)p$ at $u_i$ contributes only if
$\sigma(i) \le i$ for all $i$, so only the diagonal term contributes, with sign $+1$. Since $[u^{n-1}] \mathcal N = -n P_n$ and
$-n_i \equiv l_i$, this gives the formula; the quotient is alternating, hence so is $\mathcal P_l$.

(c) It suffices to change one coefficient of degree at least $p$ at a time. Let $A_s = A + s\, c\, u^m$ with $m \ge p$, $c \in I$ and a
new variable $s$; the ideal $I[s]$ again consists of elements with vanishing $p$-th power. Then
$\partial_s (A_s^b A_s') = \partial_u (A_s^b c u^m) = u^p\, \partial_u (A_s^b c u^{m-p})$. By (a), $A_s(u_i)^b c\, u_i^{m-p}
\prod_{j \ne i} \mathcal N_s(u_j)$ is $\Delta(u)^p$ times a polynomial, and $\partial_{u_i} \Delta(u)^p = 0$, so $\partial_s \prod_i \mathcal N_s(u_i)$ is a
sum of terms $u_i^p \Delta(u)^p G_i$. In the extraction of $\prod_i u_i^{n_i - 1}$ with $n_i = ip - l_i$, a term of $\Delta(u)^p$ with the exponent
$(\sigma(i') - 1)p$ at $u_{i'}$, multiplied by $u_i^p$, would need $\sigma(i') + [i' = i] \le i'$ for all $i'$, which is impossible; so $\partial_s \mathcal P_l(A_s) = 0$. Since $c^p = 0$, the degree of
$\mathcal P_l(A_s)$ in $s$ is less than $p$, so it is constant in $s$.

(d) For a derivation $\delta$ and a polynomial expression $Q$ in the coefficients of $A$, $\delta Q(A)$ is the derivative at $s = 0$ of
$Q(A + s\, \delta A)$. By (c), the derivative of the whole product $\mathcal P_l(A + s\, \delta A)$ at $s = 0$ does not change if $\delta A$
is replaced by $u^j A'$; for a single factor this replacement is not allowed. For the variation $A + s u^j A'$ one has
$\partial_s \mathcal N(A + s u^j A')|_{s=0} = \partial_u (u^j \mathcal N(A))$, so the derivative of the factor $P_n$ is
$-[u^{n-j}]\, \mathcal N(A) = (n + 1 - j) P_{n+1-j}(A)$. If $p \mid n + 1 - j$, the coefficient $[u^{n-j}] \mathcal N(A)$ vanishes, because a
monomial $\prod_i a_i^{\alpha_i}$ of the coefficients $a_i$ of $A$ occurs in $A^b A'$ at the exponent $\sum_i i \alpha_i - 1$ with the
coefficient $b! \sum_i i\alpha_i/\alpha!$, and the monomials with some $\alpha_i \ge p$ vanish. The product rule gives the assertion.

(e) As in (d), $\delta \mathcal P_l(A)$ is the derivative at $s = 0$ of $\mathcal P_l((1 + s u^j) A)$. Since $A^p = 0$,
\[
    \mathcal N\bigl((1 + s u^j) A\bigr) = (1 + s u^j)^b A^b \bigl(j s u^{j-1} A + (1 + s u^j) A'\bigr) = (1 + s^p u^{jp})\, \mathcal N(A) ,
\]
whose derivative in $s$ vanishes.
\end{proof}

\subsection{The lowering kernel}\label{subsec:kernel}

For $1 \le d \le b$ let $\mathcal K_d$ be the space of forms of degree $dp$ in $\F_p[Y_0, \dots, Y_b]/(Y_0^p, \dots, Y_b^p)$ that satisfy
the lowering equations \eqref{eq:lowering}. The forms $\mathcal P_l(A)$ of Lemma~\ref{lem:invariance} for the moment series $A$, with
$k = d$ factors, describe it completely. The tool is an interpolation identity.

\begin{lemma}\label{lem:interpolation}
Let $1 \le d \le b$, $q = \binom{d+1}{2}$, let $f(z) = \sum_{j=0}^d x_j z^j$ with the variables of the truncated ring
$\F_p[x_0, \dots, x_d]/(x_0^p, \dots, x_d^p)$, and let $\phi(x)$ be homogeneous of degree $b - d$. Then
$\prod_{i=1}^d f(z_i)^b f'(z_i)/\Delta(z)^p$ is a polynomial in $z = (z_1, \dots, z_d)$, and
\[
  [x_0^b \cdots x_d^b]\, \phi(x)\, \frac{\prod_{i=1}^d f(z_i)^b f'(z_i)}{\Delta(z)^p}
  = (-1)^q \Bigl(\prod_i z_i\Bigr)^{b-1} \Delta(v)\, \phi(e(v)), \qquad v_i = -1/z_i ,
\]
with $e(v) = (1, e_1(v), \dots, e_d(v))$ and the elementary symmetric polynomials $e_j$; both sides are polynomials in $z$.
\end{lemma}

\begin{proof}
The quotient is a polynomial by Lemma~\ref{lem:invariance}(a) for $f$. Over the field $\F_p(z)$ change the coordinates $x_0, \dots, x_d$ to
$a_0 = f(0)$ and $a_i = f(z_i)$, $1 \le i \le d$. The determinant of this change is $(\prod_i z_i)\, \Delta(z)$, and by Lemma~\ref{lem:top}
the top coefficient in degree $(d+1)b$ is multiplied by its $b$-th power. The factors $f(z_i)^b = a_i^b$ saturate the variables
$a_1, \dots, a_d$, so in the remaining factors one may put $a_1 = \cdots = a_d = 0$, that is $f(t) = a_0 \prod_i (1 + v_i t)$. Then
$x_j = a_0 e_j(v)$, $\phi(x) = a_0^{b-d} \phi(e(v))$ and $z_i f'(z_i) = -a_0 \prod_{k \ne i} (1 - z_i/z_k)$, and
$\prod_i \prod_{k \ne i} (1 - z_i/z_k) = (-1)^{\binom d2} \Delta(z)^2/(\prod_i z_i)^{d-1}$. Collecting the factors, with
$\Delta(z) = \Delta(v) (\prod_i v_i)^{1-d}$ and $\prod_i z_i = (-1)^d/\prod_i v_i$, gives the identity. The right side is a polynomial,
since $\Delta(v) \phi(e(v))$ has degree at most $b - 1$ in each $v_i$.
\end{proof}

\begin{theorem}\label{thm:basis}
Let $1 \le d \le b$. The forms $\mathcal P_l(A)$ with $1 \le l_1 < \cdots < l_d \le b$ form a basis of $\mathcal K_d$, so
$\dim \mathcal K_d = \binom{b}{d}$. The restriction to $Y_{d+1} = \cdots = Y_b = 0$ is an isomorphism from $\mathcal K_d$ onto the space of all
forms of degree $dp$ in $Y_0, \dots, Y_d$ with exponents less than $p$.
\end{theorem}

\begin{proof}
In the scaled moments $D_k A \equiv u^k A \pmod{u^p}$, so every $\mathcal P_l(A)$ lies in $\mathcal K_d$ by Lemma~\ref{lem:invariance}(e). By
Proposition~\ref{prop:triangular} the restriction is injective on $\mathcal K_d$, and the target space has dimension $\binom bd$: the
complementary exponents $b - \alpha_i$ of a monomial are $d + 1$ nonnegative integers with sum $(d+1)b - dp = b - d$. It remains to show
that the restrictions of the $\binom bd$ forms $\mathcal P_l$ are linearly independent. The restriction of $A$ is
$A_d(u) = \sum_{j=0}^d Y_j u^j$, and by Lemma~\ref{lem:invariance}(b) and Lemma~\ref{lem:interpolation} with $f = A_d$, for $\phi$ of
degree $b - d$,
\[
  \Bigl(\prod_i l_i\Bigr) [Y^{b\mathbf 1}]\, \phi\, \mathcal P_l(A_d) = \Bigl[\prod_i u_i^{b - l_i}\Bigr]\, (-1)^q \Bigl(\prod_i u_i\Bigr)^{b-1}
  \Delta(v)\, \phi(e(v))
\]
with $v_i = -1/u_i$, and this is $\pm\, [v_1^{l_1 - 1} \cdots v_d^{l_d - 1}]\, \Delta(v)\, \phi(e(v))$, so it is a coefficient of the
alternating polynomial $\Delta(v)\, \phi(e(v))$.
The map $\phi \mapsto \Delta(v) \phi(e(v))$ is injective, since $\phi$ is homogeneous and $e_1, \dots, e_d$ are algebraically
independent, and it lands in the alternating polynomials with all exponents at most $b - 1$, a space of the same dimension $\binom bd$. Hence it is
bijective, and the coefficients of the monomials $v^{l - \mathbf 1}$ with $0 \le l_1 - 1 < \cdots < l_d - 1 \le b - 1$ are independent linear
forms in $\phi$. Hence the pairings with the $\mathcal P_l$ are independent.
\end{proof}

Since $\mathcal P_l$ is homogeneous of weight $\sum_i (ip - l_i) = pq - \sum_i l_i$ and $\sum_i l_i \ge q$ for distinct $l_i$, the
elements of $\mathcal K_d$ have weights at most $qb$, and the forms of weight $qb$ are the multiples of $\mathcal P_{(1, \dots, d)}(A)$.

\begin{corollary}\label{cor:top-coefficient}
$[Y_0^d Y_1^b \cdots Y_d^b]\, \mathcal P_{(1, \dots, d)}(A) = (-1)^d/d!$, and the same holds for the coefficient of $X_0^d X_1^b \cdots X_d^b$.
\end{corollary}

\begin{proof}
Take $\phi = Y_0^{b-d}$ and $l = (1, \dots, d)$ in the proof of Theorem~\ref{thm:basis}. Then $\phi(e(v)) = 1$, and the coefficient of
$v_1^0 v_2^1 \cdots v_d^{d-1}$ in $\Delta(v) = \det(v_i^{j-1})$ is $1$. Keeping the signs, $(\prod_i u_i)^{b-1} \prod_i v_i^{i-1} = \prod_i (-1)^{i-1}
u_i^{b-i}$, so $d!\, [Y^{b\mathbf 1}]\, Y_0^{b-d}\, \mathcal P_{(1,\dots,d)} = (-1)^{q + \binom d2} = (-1)^d$. Finally $X_i = i!\, Y_i$ and
$\prod_i (i!)^b \equiv 1$.
\end{proof}

\subsection{Several blocks and long cycles}\label{subsec:several-blocks}

The coefficients $h_s(m)$ are hard to compute directly. The next three subsections express $H_{dp}$ on the $d + 1$ consecutive
seed positions $0, 1, \dots, d$ by an explicit formula. The first step compares block circulant tables of any size with the cyclic
form. For $k \ge 1$ and a $k \times k$ matrix $m = (m_{uv})$ of seeds with nonnegative integer entries less than $p$, let
$M(m) = (C(m_{uv}))_{u,v}$ be the block circulant table of order $kp$. If it is regular with border $s$, put
$h_{s,k}(m) = G_s(M(m))/p^{B(s)} \bmod p$, and let
\[
  H_{s,k}(x) = \sum_m h_{s,k}(m)\, \frac{x^m}{m!}
\]
in the truncated ring of the seed variables $x_{uv, j}$, where $m! = \prod_{u,v,j} m_{uv,j}!$.

\begin{lemma}\label{lem:several-blocks}
For every $k \ge 1$ the numbers $G_s(M(m))$ are divisible by $p^{B(s)}$, and $H_{s,k}(x) = H_s(\det_{\mathsf A} x)$, where $x$ is the $k \times k$
matrix of seeds and $\det_{\mathsf A} x$ its determinant over the group algebra.
\end{lemma}

\begin{proof}
For $k = 1$ there is nothing to prove. For $k > 1$ let the generic matrix of order $kp$ consist of an upper part
$X = [B \mid C_0]$ with $(k-1)p$ rows, $B$ square, and a lower part $Y$ with $p$ rows. As in the proof of
Lemma~\ref{lem:covariance}, for every exponent table $E$ of $Y$ with entries less than $p$ the coefficient $[Y^E] \det(YL)^s$, now
with the $kp \times p$ matrix $L = \binom{-B^{-1}C_0}{I_p}$, is $p^{B(s)}$ times $[Y^E] \mathcal G(YL)$ modulo $p^{B(s)+1}$. Since
$\det\binom XY = \det(B) \det(YL)$ and $\det B$ is primitive, Gauss's lemma shows that $[Y^E] \det\binom XY^s$ is divisible by
$p^{B(s)}$ as a polynomial in $X$, and modulo $p$ its quotient is $\det(B)^s\, [Y^E]\, \mathcal G(YL)$.

Specialise the upper part to block circulants with seeds $x' = [b \mid c]$, without truncating, and let $\Delta = \det_{\mathsf A} b$. Then
$\det B \equiv \bar\Delta^{\,p}$, and $L$ is a block column of circulants with seeds $l = \binom{-b^{-1}c}{1}$. Apply to the lower
variables the map $\Phi$ of the proof of Lemma~\ref{lem:covariance}; as there, $\Phi(\mathcal G(YL)) = H_s(\sum_u y_u l_u^{[p]})$, where
$y_u$ are the seeds of the lower block row. On the left side, after fixing a circulant exponent in the lower part, the
simultaneous rotation of all rows and columns cancels every exponent of the upper part that is not block circulant, and a
block circulant exponent $(C(m'_{uv}))$ becomes the monomial $x'^{\,p m'}$. Both sides are now functions of the $p$-th powers
of the upper seed variables, and replacing these $p$-th powers by the variables themselves is an isomorphism of fields of
rational functions. The right side becomes $\bar\Delta^{\,s} H_s(y\, l) = H_s(y\, \Delta\, l) = H_s(\det_{\mathsf A} \binom{x'}{y})$ by
Lemma~\ref{lem:covariance}, since $\Delta l$ is the vector of cofactors of the last block row. This is a polynomial. Truncating the
upper variables at exponent $p$ now gives $H_{s,k}$ on the left, because $M(m)! = (m!)^p \equiv m!$.
\end{proof}

\begin{corollary}\label{cor:long-cycles}
Let $0 \le w \le b$, let $m = (m_0, \dots, m_w)$ have entries less than $p$ and sum $s$, let $n = p^r$ with $r \ge 1$, and let
$C_n(m)$ be the cyclic $n \times n$ table with entries $m_j$ at the positions $(i, i+j)$, $0 \le j \le w$, and zeros elsewhere. Then
$G_s(C_n(m))/p^{B(s)} \equiv h_s(m) \pmod p$, where $m$ is extended by zeros to a profile.
\end{corollary}

\begin{proof}
For $r = 1$ this is the definition. For $r \ge 2$ put $c = p^{r-1}$ and write the indices as $i + ca$ with $0 \le i < c$ and
$a \in \Z/p$. A step $j$ from $i$ leads to $i + j \bmod c$ and shifts the inner index by $\lfloor (i+j)/c \rfloor$; the steps
$0, \dots, w$ stay distinct since $c \ge p > w$. Hence $C_n(m)$ is the block circulant table $M(m')$ with
$m'_{i, i+j} = m_j\, t^{\lfloor (i+j)/c \rfloor}$, and by Lemma~\ref{lem:several-blocks} its normalised weighted coefficient is
$(m!)^c$ times the coefficient of $\prod_{i,j} y_{ij}^{m_j}$ in $H_s(\det_{\mathsf A} Y)$, where $Y$ is the $c \times c$ matrix over $\mathsf A$ with the
entries $y_{ij} t^{\lfloor (i+j)/c \rfloor}$ at the positions $(i, i+j \bmod c)$ and zeros elsewhere. A permutation with steps
$j_i$ has total exponent $\sum_i \lfloor (i + j_i)/c \rfloor = \sum_i j_i / c$ at $t$, so $\det_{\mathsf A} Y$ is invariant under the cyclic
shift of the row index of the $y_{ij}$. On invariant polynomials the map that discards the nonfixed monomials and sends
$\prod_i y_{ij}$ to $x_j$ is multiplicative, since the orbits of nonfixed monomials have length a power of $p$. The fixed terms of
$\det_{\mathsf A} Y$ are the $w+1$ constant steps, all with sign $+1$ because $c$ is odd; so the image of $\det_{\mathsf A} Y$ is the seed
$\sum_j x_j t^j$. Hence the coefficient is $(m!)^{c-1} h_s(m) \equiv h_s(m)$, as $p - 1$ divides $c - 1$.
\end{proof}

\subsection{The norm reduction}\label{subsec:norm}

In this subsection and the next, $s = dp$ with $1 \le d \le b$ and $q = \binom{d+1}{2}$. On the $d + 1$ consecutive positions
$0, \dots, d$ the cyclic form $H_{dp}$ is obtained by reducing a single power modulo norm
relations. For $x = (x_0, \dots, x_d)$ let $f_x(t) = \sum_{j=0}^d x_j t^j$ and define integral forms $\Psi_j$ of degree $p$ by
\[
  \prod_{\omega^p = 1} f_x(\omega t) = \sum_{j=0}^d \Psi_j(x)\, t^{pj} .
\]
The left side is the determinant of multiplication by $f_x(tu)$ on $\Z[x, t][u]/(u^p - 1)$, so the $\Psi_j$ have integer
coefficients; modulo $p$ one has $\Psi_j \equiv x_j^p$ by \eqref{eq:circ-det}, and the coefficient of $x_j^p$ in $\Psi_j$ is $1$ because
$p$ is odd. Every other monomial $x^a$ of $\Psi_j$ has $\sum_i i a_i = pj$ and $\sum_i i^2 a_i > p j^2$, so replacing $x_j^p$ by
$x_j^p - \Psi_j$ repeatedly terminates. Reducing $(x_0 + \cdots + x_d)^s$ in this way gives an identity
\begin{equation}\label{eq:norm-reduction}
  (x_0 + \cdots + x_d)^s = B_0(x) + \sum_{j=0}^d \Psi_j(x)\, B_j^*(x)
\end{equation}
with integral forms $B_j^*$ of degree $s - p$ and $B_0 = \sum_m b_m x^m$ having all exponents less than $p$.

The idea of the proof is to read the norm relations as sums over permutations of a $p$-fold cyclic covering of a long cycle; the
shift by one step acts on them with orbits of full length.

\begin{proposition}\label{prop:norm}
For every $m = (m_0, \dots, m_d)$ with $|m| = s$ and all entries less than $p$, $p^q$ divides $b_m$ and
$h_s(m) \equiv m!\, b_m/p^q \pmod p$.
\end{proposition}

\begin{proof}
Let $n = p^q$, and let $Z_n(t)$ be the $n \times n$ matrix with the entry $x_{ij}\, t^{\lfloor (i+j)/n \rfloor}$ at the position
$(i, i + j \bmod n)$, $0 \le i < n$, $0 \le j \le d$, and zeros elsewhere, with independent variables $x_{ij}$. A permutation of $\Z/n$
with steps $j_i \in \{0, \dots, d\}$ has the total exponent $\sum_i \lfloor (i + j_i)/n \rfloor = \sum_i j_i/n$ at $t$, its
\emph{winding}. Hence $\det Z_n(t) = \sum_{w=0}^d z_w t^w$, where $z_w$ is the signed sum over the permutations of winding $w$, and
$\det Z_n(1) = z_0 + \cdots + z_d$. Let $Z_{pn}(T)$ be the analogous $pn \times pn$ matrix with the periodic variables
$x_{i + n, j} = x_{ij}$ and the variable $T$ for the winding. Writing its indices as $i + na$ with $0 \le i < n$ and $a \in \Z/p$,
$Z_{pn}(T) = A_0 \otimes I + A_1 \otimes S_T$, where $Z_n(t) = A_0 + t A_1$ and $S_T$ is the cyclic shift of $\Z/p$ with the entry $T$ at
the step from $p - 1$ to $0$. The eigenvalues of $S_T$ are the $\lambda$ with $\lambda^p = T$, so
\[
  \det Z_{pn}(t^p) = \prod_{\omega^p = 1} \det Z_n(\omega t) = \sum_{j=0}^d \Psi_j(z)\, t^{pj} .
\]
Thus $\Psi_j(z)$ is the signed sum over the permutations of $\Z/pn$ of winding $j$, with the periodic variables.

Substitute $x = z$ in \eqref{eq:norm-reduction} and extract the monomial $\prod_{i,j} x_{ij}^{m_j}$. The left side gives
$d_m = [\prod_{i,j} x_{ij}^{m_j}] \det Z_n(1)^s$, and $(m!)^n d_m = G_s(C_n(m))$. In a term $z^\alpha \Psi_j(z)$ the coefficient is a signed
count of tuples formed by permutations of $\Z/n$ with prescribed windings and one permutation of $\Z/pn$ of winding $j$. The shift of all
indices by one, on $\Z/n$ and on $\Z/pn$ at once, generates a group of order $pn = p^{q+1}$ that preserves the signs, the windings and the
extracted monomial. An orbit of smaller length has length dividing $n$, so it is fixed by the shift by $n$. Then the permutation of
$\Z/pn$ uses the same step at the $p$ lifts of each row $i$, so some variable $x_{ij}$ occurs with exponent at least $p$, which is impossible
since all $m_j < p$. Hence these terms are divisible by $p^{q+1}$. In a term $z^\alpha$ of $B_0$ the coefficient $T_{m,\alpha}$ counts tuples
of permutations of $\Z/n$; under the shift on $\Z/n$ the nonfixed tuples lie in orbits of length a power of $p$, and the fixed tuples
consist of the permutations with a constant step; the step $l$ has winding $l$ and sign $+1$, because $n$ is odd, so the fixed tuple of
$z^\alpha$ consists of $\alpha_l$ copies of the step $l$ for each $l$ and gives the monomial $\prod_{i,l} x_{il}^{\alpha_l}$. Thus $T_{m,\alpha} \equiv \delta_{m\alpha} \pmod p$. Hence the vector of the $d_m$ is congruent modulo
$p^{q+1}$ to $T$ times the vector of the $b_\alpha$, with $T \equiv I \pmod p$. By Corollary~\ref{cor:content}, $p^q$ divides every $d_m$,
so $p^q$ divides every $b_m$ and $b_m/p^q \equiv d_m/p^q \pmod p$. Corollary~\ref{cor:long-cycles} and $(m!)^n \equiv m!$ finish the proof.
\end{proof}

\subsection{The alternating formula}\label{subsec:alternating}

In this subsection $x = (x_0, \dots, x_d)$ is a seed supported on $\{0, 1, \dots, d\}$, and $H_{dp}(x)$ is the restriction. On
polynomials in one variable define, for $1 \le r \le b$,
\[
  L_r(t^a) = \begin{cases} (-1)^a/(a+1)^r, & p \nmid a + 1, \\ 0, & p \mid a + 1. \end{cases}
\]
For $d$ variables $t_1, \dots, t_d$ let $\Delta(t) = \prod_{i < j} (t_j - t_i)$ and $e(t) = (1, e_1(t), \dots, e_d(t))$ with the
elementary symmetric polynomials $e_j$.

\begin{proposition}\label{prop:alternating}
For every homogeneous polynomial $\phi(x_0, \dots, x_d)$ of degree $b - d$,
\[
  [x_0^b \cdots x_d^b]\, H_{dp}(x)\, \phi(x) = C_d\, (L_1 \otimes \cdots \otimes L_d) \bigl(\Delta(t)\, \phi(e(t))\bigr), \qquad
  C_d = \prod_{i=1}^d i \binom di \prod_{1 \le i < j \le d} (j - i) ,
\]
where $L_r$ acts on $t_r$. For $d = 4$, $C_4 = 27648$.
\end{proposition}

\begin{proof}
\emph{Step 1.} For an integral homogeneous polynomial $P$ of degree $(d+1)b$ put
$\mathcal I(P) = [t_1^{p-1} t_2^{2p-1} \cdots t_d^{dp-1}]\, \Delta(t)\, P(e(t))$. Since
$\prod_\omega (1 + \omega u) = 1 + u^p$, one has $\Psi_j(e(t)) = e_j(t_1^p, \dots, t_d^p)$. For $j > 0$ this lowers the target
exponents by $p$ on a nonempty set of positions; at the smallest such position the exponent becomes negative or equal to that
of the previous position, and the coefficient of the alternating polynomial vanishes. For $j = 0$ the remaining factor has
degree at most $(d+1)b - p + d - 1 = dp - 2$ in each $t_i$, too small for $t_d^{dp-1}$. Thus $\mathcal I$ vanishes on multiples of
the $\Psi_j$. Furthermore $\mathcal I(x_0^b \cdots x_d^b) = 1$: to reach $t_d^{dp-1}$ every factor $e_j$, $j \ge 1$, must contribute
$t_d$ and $\Delta$ must contribute $t_d^{d-1}$, and the same argument applies to the remaining variables. Hence, modulo $p$,
$\mathcal I$ vanishes on multiples of the $x_j^p$ and is the extraction of $x_0^b \cdots x_d^b$ in degree $(d+1)b$. With an
integral lift of $\phi$, \eqref{eq:norm-reduction} and Proposition~\ref{prop:norm} give
\[
  [x^{b \mathbf 1}]\, H_{dp}\, \phi \equiv p^{-q}\, \mathcal I\bigl((x_0 + \cdots + x_d)^{dp}\, \phi\bigr) \pmod p .
\]

\emph{Step 2.} Under the substitution the power becomes $\prod_i (1 + t_i)^{dp}$, and $\Delta\, \phi(e(t))$ is an integral
combination of alternants $\det(t_i^{a_j})$ with $0 \le a_1 < \cdots < a_d \le (b - d) + d - 1 = p - 2$. For such an alternant the
undivided value is $\det_{i,j} \binom{dp}{ip - k_j}$ with $k_j = a_j + 1 \in \{1, \dots, b\}$, and the right side of the proposition
is $C_d \det_{r,j} L_r(t^{k_j - 1})$. For $1 \le k \le b$, in the localisation at $p$,
\[
  \binom{dp}{ip - k} = p\, i \binom{dp}{ip} f_k(ip), \qquad
  f_k(X) = (-1)^{k-1} \frac{\prod_{u=1}^{k-1} (u - X)}{\prod_{u=1}^{k} (u + dp - X)} ,
\]
and modulo $p$ the Taylor coefficients of $f_k$ at $0$ are those of $(-1)^{k-1}/(k - X)$. After the $d$ row factors $p$, expand the
columns in the vectors $((ip)^a)_{i=1}^d$. Equal exponents give zero, and $d$ distinct exponents have sum at least $\binom d2$, with
equality only for $\{0, 1, \dots, d-1\}$. Since $d + \binom d2 = q$, the determinant divided by $p^q$ is congruent to
\[
  \Bigl(\prod_{i=1}^d i \binom di\Bigr) \prod_{1 \le i < j \le d} (j - i)\, \det_{r,j}\Bigl(\frac{(-1)^{k_j - 1}}{k_j^{\,r}}\Bigr)
  = C_d\, \det_{r,j} L_r(t^{k_j - 1}) ,
\]
using $\binom{dp}{ip} \equiv \binom di$. Linearity gives the proposition.
\end{proof}

The same functionals describe the pairing of every basis form of Theorem~\ref{thm:basis} with the seeds on $d + 1$ positions.

\begin{lemma}\label{lem:pairing}
Let $l = (l_1, \dots, l_d)$ with $1 \le l_i \le b$, and let $\phi(x_0, \dots, x_d)$ be homogeneous of degree $b - d$. On the seeds supported
on $\{0, \dots, d\}$,
\[
  [x_0^b \cdots x_d^b]\, \phi(x)\, \mathcal P_l(A) = (-1)^{\binom d2} \prod_{i=1}^d (l_i - 1)!\; (L_{l_1} \otimes \cdots \otimes L_{l_d})
  \bigl(\Delta(t)\, \phi(e(t))\bigr) ,
\]
where $L_{l_i}$ acts on $t_i$.
\end{lemma}

\begin{proof}
Let $f(z) = \sum_{j=0}^d x_j z^j$ and $E(u) = \sum_{k=0}^b u^k/k!$. Since $E(u)^j \equiv E(ju)$ modulo $u^p$, the polynomial $f(E(u))$ is
congruent to $A(u) = \sum_j x_j E(ju)$ modulo $u^p$, and its coefficients lie in the ideal of the $x_j$. By Lemma~\ref{lem:invariance}(c)
and (b), applied to $f(E(u))$,
\[
  \Bigl(\prod_i l_i\Bigr) \mathcal P_l = \Bigl[\prod_{i=1}^d u_i^{b-l_i}\Bigr]\, \frac{\prod_i \mathcal N(u_i)}{\Delta(u)^p}, \qquad
  \mathcal N(u) = f(E(u))^b\, f'(E(u))\, E'(u) .
\]
The quotient $B(x, z) = \prod_{i=1}^d f(z_i)^b\, z_i f'(z_i)/\Delta(z)^p$ is a polynomial by Lemma~\ref{lem:interpolation}, and as power series
$\prod_i \mathcal N(u_i)/\Delta(u)^p = B(x, E(u))\, \vartheta(u)^p \prod_i E'(u_i)/E(u_i)$ with $\vartheta(u) = \Delta(E(u))/\Delta(u)$. Here
$\vartheta^p$ is a power series in the $u_i^p$ with constant term $1$, and $E'(u)/E(u) = 1 + u^b/E(u)$. All target exponents $b - l_i$ are
less than $b$, so $(\prod_i l_i)\, \mathcal P_l = [\prod_i u_i^{b - l_i}]\, B(x, E(u))$. By Lemma~\ref{lem:interpolation}, multiplied by
$\prod_i z_i$,
\[
  [x^{b \mathbf 1}]\, \phi(x)\, B(x, z) = (-1)^q \Bigl(\prod_i z_i\Bigr)^b \Delta(v)\, \phi(e(v)), \qquad v_i = -1/z_i .
\]
Substitute $z_i = E(u_i)$. For $0 \le a \le b - 1$ and $1 \le l \le b$,
\[
  [u^{b-l}]\, E(u)^b \bigl(-1/E(u)\bigr)^a = (-1)^a\, [u^{b-l}]\, E\bigl((b - a)u\bigr) = (-1)^a \frac{(b-a)^{b-l}}{(b-l)!}
  = -\, l!\, L_l(t^a) ,
\]
since $b - a \equiv -(a+1)$, $(a+1)^{p-1} = 1$ and $(b - l)!\, l! \equiv (-1)^{l+1}$. Hence
$(\prod_i l_i)\, [x^{b\mathbf 1}]\, \phi\, \mathcal P_l = (-1)^{q+d} \prod_i l_i!\, (L_{l_1} \otimes \cdots \otimes L_{l_d})(\Delta(t)\phi(e(t)))$,
and $q + d \equiv \binom d2 \pmod 2$.
\end{proof}

\subsection{The product formula}\label{subsec:product}

Let
\begin{equation}\label{eq:eps}
  \varepsilon_d = (-1)^{\binom d2}\, \frac{(d!)^d}{\bigl(\prod_{j=1}^{d-1} j!\bigr)^2}, \qquad
  C_d = \prod_{i=1}^d i \binom di \prod_{1 \le i < j \le d} (j - i) = \frac{(d!)^d}{\prod_{j=1}^{d-1} j!} ;
\end{equation}
the second form of $C_d$ follows from $\prod_{i<j} (j - i) = \prod_{j=0}^{d-1} j!$ and $\prod_{i=1}^d \binom di = (d!)^{d+1}/(\prod_{i=0}^d i!)^2$.

The proof compares both sides on $d + 1$ seed positions, where the alternating formula describes the cyclic form and
Lemma~\ref{lem:pairing} the product.

\begin{theorem}\label{thm:product}
Let $p$ be an odd prime and $1 \le d \le p - 1$. For the moment series $A$ of the seed,
\[
  H_{dp} = \varepsilon_d\, P_b(A)\, P_{2b}(A) \cdots P_{db}(A) = \varepsilon_d\, \mathcal P_{(1, 2, \dots, d)}(A) .
\]
In particular $H_{dp}$ is homogeneous of weight $\binom{d+1}{2} b$, and for $d = 4$
\[
  H = 2304\, P_b(A)\, P_{2b}(A)\, P_{3b}(A)\, P_{4b}(A) .
\]
\end{theorem}

\begin{proof}
Write $\Pi = \mathcal P_{(1, \dots, d)}(A)$; note $ib = ip - i$. By Theorem~\ref{thm:basis}, $\Pi \in \mathcal K_d$, so $H_{dp} - \varepsilon_d \Pi$ is a form of degree $dp$ that
satisfies the lowering equations, and by Corollary~\ref{cor:support} it suffices to show that it vanishes on the seeds supported on
$\{0, \dots, d\}$. There the forms of degree $dp$ in the truncated ring of $x_0, \dots, x_d$ are separated by the extractions
$[x^{b \mathbf 1}]\, (\cdot)\, \phi$ with $\phi$ homogeneous of degree $(d+1)b - dp = b - d$. By Proposition~\ref{prop:alternating} and Lemma~\ref{lem:pairing} with $l = (1, \dots, d)$, both extractions are multiples of
$(L_1 \otimes \cdots \otimes L_d)(\Delta(t)\, \phi(e(t)))$, with the factors $C_d$ for $H_{dp}$ and $(-1)^{\binom d2} \prod_{j<d} j!$ for $\Pi$.
Their ratio is $\varepsilon_d$ by \eqref{eq:eps}. Finally $\varepsilon_4 = 24^4/12^2 = 2304$.
\end{proof}

For instance $H_p = P_b$, $H_{2p} = -4 P_b P_{2b}$ and $H_{3p} = -54 P_b P_{2b} P_{3b}$. The case $d = 1$ can be checked by hand. For a
profile with $m_0 = p - k$ and $m_1 = k$, $1 \le k \le b$, the only permutations that use the two diagonals of $C(m)$ are the identity
and the cyclic shift, so $[Y^{C(m)}] \det(Y)^p = \binom pk$ and $G_p(C(m)) = ((p-k)!\, k!)^p \binom pk$. Hence $h_p(m) = ((p-k)!\, k!)^{p-1}
(p-1)! \equiv -1$. On the other side, the multinomial theorem applied to $A(u) \equiv \sum_j x_j E(ju)$, with $E(u) = \sum_{k \le b} u^k/k!$, shows that the coefficient of
$x^m/m!$ in $P_b(A)$ is $[u^b]\, E(u)^k = [u^b]\, E(ku) = k^b/b! \equiv -1$, by Wilson's theorem.

The raising operator $R = \sum_{i=0}^{b-1} X_{i+1}\, \partial_{X_i}$ in the unscaled moments acts on the moment series as
$R A = A'$.

\begin{corollary}\label{lem:raising}
$R\, H_{dp} = 0$.
\end{corollary}

\begin{proof}
By Lemma~\ref{lem:invariance}(d) with $j = 0$, $R$ replaces a factor $P_{ib}$ of $\Pi$ by $(ib + 1) P_{ib + 1}$. For $i = 1$ the index is
$p$, and for $i \ge 2$ it is $ip - (i - 1)$, which repeats the index $l_{i-1} = i - 1$; in both cases the term vanishes, the second by
Lemma~\ref{lem:invariance}(b).
\end{proof}

Let $T = X_1\, \partial_{X_b}$. On the moment series $TA = X_1 u^b/b! \equiv -u^b A'$ modulo $u^p$. In the seed coordinates $R + T$ is the
derivation $\sum_j j\, x_j \partial_{x_j}$, because $j^p = j$; it multiplies the monomial $x^m$ by the \emph{index moment}
$\mu(m) = \sum_j j\, m_j \in \F_p$.

\begin{lemma}\label{lem:stable}
For $1 \le d \le b$ the derivations $R$ and $T$ map $\mathcal K_d$ into itself.
\end{lemma}

\begin{proof}
A derivation $\delta$ that maps each $Y_i$ to a linear form acts on the moment series by an $\F_p$-linear operator $\lambda_\delta$ of $\F_p[u]/(u^p)$,
extended to series with coefficients in the moment ring, namely $\lambda_{D_k} g = u^k g$, $\lambda_R g = g'$ and $\lambda_T g = -u^b g'$, all modulo $u^p$.
Applying $\delta$ coefficientwise commutes with these operators, so $[\delta, \delta']$ acts by $[\lambda_{\delta'}, \lambda_\delta]$. Hence
$[D_k, R] = k D_{k-1}$ and $[D_k, T] = -\mathbf 1_{k=1} D_b$, where $D_0 = \sum_i Y_i \partial_{Y_i}$ is the Euler operator, because
$(u^k g)' - u^k g' = k u^{k-1} g$ and $u^b \cdot k u^{k-1} g \equiv \mathbf 1_{k=1} u^b g$ modulo $u^p$. On forms of degree $dp$ the Euler
operator is multiplication by $dp \equiv 0$. For $G \in \mathcal K_d$ therefore $D_k R G = k D_{k-1} G = 0$ and $D_k T G = -\mathbf 1_{k=1} D_b G = 0$
for $1 \le k \le b$.
\end{proof}

\subsection{Other borders}\label{subsec:borders}

The product formula determines the cyclic forms of all borders up to $bp$. Note $H_0 = 1$.

\begin{corollary}\label{cor:borders}
The exponents $B(s)$ and the cyclic forms of the borders next to $dp$ are as follows.
\begin{enumerate}[label=(\alph*)]
\item For $0 \le d \le b$ and $0 \le t \le b - d$, $B(dp + t) = \binom{d+1}{2}$ and $H_{dp + t} = X_0^t\, H_{dp}$.
\item For $1 \le d \le b$ and $0 \le a \le d$, $B(dp - a) = \binom{d+1}{2} - a$ and $\partial_{X_b}^a H_{dp} = d^a H_{dp - a}$.
\end{enumerate}
Every border $0 \le s \le bp$ is of one of these forms, so every $H_s$ is an explicit multiple of a product of the $P_n(A)$, of $X_0$
and of derivatives in $X_b$, and it is homogeneous of weight $B(s)\, b$.
\end{corollary}

\begin{proof}
For $1 \le j \le d$ one has $g_j(dp + t) = \lceil (dp + t - j(p-1))/p \rceil = d - j + 1$, since $1 \le t + j \le b$, and for
$j \ge d + 1$ the numerator is at most $dp + b - d - (d+1)(p-1) = 0$, so $g_j(dp + t) = 0$. Likewise $g_j(dp - a) = d - j + [j > a]$ for
$j \le d$, and $g_j(dp - a) = 0$ for $j > d$, where the expression inside the maximum may be negative. This gives the two values of $B$.

(a) Let $E$ be a $p \times p$ table with entries less than $p$. Every table $T \le E$ has entries less than $p$, so $T!$ is a unit, and
$p^{B(dp)}$ divides $[Y^T] \det(Y)^{dp} = G_{dp}(T)/T!$. Since $B(dp + t) = B(dp)$,
\[
  \frac{[Y^E] \det(Y)^{dp+t}}{p^{B(dp)}} = \sum_{T \le E} [Y^{E - T}] \det(Y)^t\, \frac{[Y^T] \det(Y)^{dp}}{p^{B(dp)}} ,
\]
which says $\mathcal G_{dp+t}(Y) = \det(Y)^t\, \mathcal G_{dp}(Y)$ in the truncated ring, with $\mathcal G_s$ as in the proof of
Lemma~\ref{lem:covariance}. Apply the map $\Phi$ of that proof. It is multiplicative on invariant polynomials,
it sends $\mathcal G_s$ to $H_s$, and the fixed terms of $\det Y$ are the $p$ translations, with sign $+1$, so $\Phi(\det Y) = \sum_e y_e = X_0$.

(b) Cayley's identity $\det(\partial_Z) \det(Z)^t = \prod_{j=0}^{b} (t + j) \det(Z)^{t-1}$ for $p \times p$ matrices
\cite[Theorem~2.1]{CSS}, applied $a$ times,
gives $\det(\partial_Z)^a \det(Z)^{dp} = c_a \det(Z)^{dp - a}$ with $c_a = \prod_{i=0}^{a-1} \prod_{j=0}^{b} (dp - i + j)$. For each $i$
exactly the factor with $j = i$ is divisible by $p$, namely $dp$, and the others have product congruent to $\prod_{j \ne i} (j - i) \equiv -1$;
so $c_a/p^a \equiv (-d)^a$. Let $m$ be a profile with $|m| = dp - a$ and all entries less than $p$, and extract $C(m)!\, [Z^{C(m)}]$ from both
sides. The left side becomes the signed sum, over ordered $a$-tuples of permutation matrices, of $G_{dp}(C(m) + P_1 + \cdots + P_a)$, and
the right side becomes $c_a\, G_{dp-a}(C(m))$. Divide by $p^{B(dp)}$. The simultaneous rotation of rows and columns preserves values and
signs, so modulo $p$ only tuples of translations remain; translations are even permutations, and terms with an entry at least $p$ vanish
by Corollary~\ref{cor:content}. This gives $(\sum_j \partial_{x_j})^a H_{dp} = (-d)^a H_{dp - a}$. In moments
$\sum_j \partial_{x_j} = \sum_i (\sum_j j^i)\, \partial_{X_i} = -\partial_{X_b}$, because $\sum_j j^i$ vanishes for $i < b$ and equals $-1$ for
$i = b$.

The intervals $[dp - d, dp + b - d] = [db, (d+1) b]$, $0 \le d \le b$, cover $[0, bp]$. The weights follow from
Theorem~\ref{thm:product}, since $X_0$ has weight $0$ and $\partial_{X_b}$ lowers the weight by $b$.
\end{proof}

\subsection{Sharpness of the common factor}\label{subsec:sharp}

The cyclic forms are nonzero, and this shows that the bound of Proposition~\ref{prop:content} cannot be improved for any border up to
$bp$.

\begin{theorem}\label{thm:sharp}
Let $p$ be an odd prime and $1 \le s \le bp$.
\begin{enumerate}[label=(\alph*)]
\item For every set $S \subset \F_p$ with $|S| = \lceil s/b \rceil$ there is a profile $m$ with support $S$, all entries less than $p$ and
border $s$ such that $v_p(G_s(C(m))) = B_p(s)$.
\item For every $n \ge 1$ the minimum of $v_p(G_s(T))$ over the regular $n \times n$ tables $T$ with border $s$ is $B_n(s)$.
\end{enumerate}
\end{theorem}

\begin{proof}
(a) Write $\lceil s/b \rceil = d + 1$, so that $db < s \le (d+1) b$, and let $S$ have $d + 1$ elements. It suffices to show that the
restriction of $H_s$ to the seeds supported on $S$ is nonzero: then some profile $m$ with support in $S$ has $h_s(m) \ne 0$, and its support
is all of $S$, since $d$ positions carry at most $db < s$. On these seeds $X_0, \dots, X_d$ are coordinates, by the Vandermonde matrix on
$S$, and the higher moments are combinations of lower ones, so as in Corollary~\ref{cor:support} it suffices to find a monomial of $H_s$ in
$X_0, \dots, X_d$ alone; $H_s$ is homogeneous by Corollary~\ref{cor:borders}. If $s = dp + t$ with $0 \le t \le b - d$, then
$H_s = X_0^t H_{dp}$, with $H_0 = 1$ for $d = 0$, and $H_{dp}$ contains $X_0^d X_1^b \cdots X_d^b$ with the nonzero coefficient
$(-1)^d \varepsilon_d/d!$ by Theorem~\ref{thm:product} and Corollary~\ref{cor:top-coefficient}, so $H_s$ contains $X_0^{d+t} X_1^b \cdots X_d^b$. Otherwise $s = dp - a$ with $1 \le a \le d - 1$. Then
$\partial_{X_b}^{d-a} H_s = d^{-a} \partial_{X_b}^d H_{dp} = d^{d-a} H_{db}$ by Corollary~\ref{cor:borders}(b), and $H_{db} = X_0^{b-d+1}
H_{(d-1)p} \ne 0$ by the first case, so $H_s \ne 0$. The first part of the proof of Proposition~\ref{prop:triangular} does not use the
degree: the lexicographically smallest monomial $X^\alpha$ of $H_s$, with last nonzero exponent $\alpha_k$, satisfies
$\sum_{t < k} (p - \alpha_t) \le b$. With $p - \alpha_k \le b$ this gives $(k+1)p \le s + 2b < (d+2)p$, so $k \le d$.

(b) By (a) the bound is attained for $n = p$. If $T$ is a regular $n \times n$ table with $n \ge 2$ and $v_p(G_s(T)) = B_n(s)$, expand it by
Lemma~\ref{lem:transport} along its first row. The factor $a!\,\gamma!$ has valuation at least $g_n(s)$, every child has valuation at least
$B_{n-1}(s)$, and $B_n(s) = B_{n-1}(s) + g_n(s)$; so some child $C + U$ has $v_p(G_s(C + U)) = B_{n-1}(s)$. This gives the bound for all
$n \le p$. For $n > p$ choose $n' = p^r \ge n$. By Corollary~\ref{cor:long-cycles}, the table $C_{n'}(m)$ for a profile $m$ from (a), placed on
the positions $0, \dots, b$, has $v_p(G_s(C_{n'}(m))) = B(s)$, and $B_{n'}(s) = B_p(s)$ because $g_j(s) = 0$ for $j \ge p$. Descending from $n'$ to
$n$ as before gives the bound for $n$.
\end{proof}

For $s \le p(p-1)$, part (b) also follows from McBee's determination of the stable exponent \cite[Theorem~1]{McBee}, which
equals $B_n(s)$ for large $n$ in this range, together with the monotonicity of $e_p(s, n) - B_n(s)$ in $n$ given by
Lemma~\ref{lem:transport}, where $e_p(s, n)$ is the minimum in (b); the proof above is independent and gives cyclic witnesses on every
minimal support.

Theorem~\ref{thm:sharp} determines a representation-theoretic invariant. For a partition $\lambda$ the $p$-Schaper number $\nu_p(\lambda)$ of the Specht
lattice $S^\lambda$ is the $p$-adic valuation of the greatest common divisor of the inner products of its integral polytabloids. For the
rectangle $(n^s)$, with $s$ rows of length $n$, Fayers's graph interpretation of the Gram form \cite[Proposition~3.6]{Fayers} identifies this
greatest common divisor with the greatest common divisor of the numbers $G_s(T)$ over the regular $n \times n$ tables $T$ with border $s$,
as stated in \cite[Section~3.2]{Ercan2}.

\begin{corollary}\label{cor:schaper}
Let $p$ be an odd prime, $n \ge 1$ and $1 \le s \le p(p-1)$. Then $\nu_p((n^s)) = B_n(s)$ for the rectangular partition $(n^s)$. In
particular $\nu_p((n^{dp})) = \binom{d+1}{2}$ for $1 \le d < p$ and $n \ge d$.
\end{corollary}

\begin{proof}
By the identification above and Theorem~\ref{thm:sharp}(b), and by Corollary~\ref{cor:content} for $s = dp$.
\end{proof}

For $s = 2p - 1$ and for $2p \le s \le 3p - 3$ and $n \ge 2$ this gives the values $2$ and $3$ found by Ercan \cite[Theorem~14]{Ercan2}. As for Theorem~\ref{thm:sharp}(b), the corollary also follows from \cite[Theorem~1]{McBee},
where the greatest common divisor is identified with the rectangular $p$-Schaper number as well.

The proof of Theorem~\ref{thm:sharp} also gives the sum of the coefficients on a minimal support.

\begin{corollary}\label{cor:support-sums}
Let $1 \le s \le bp$, write $s = db + r$ with $0 \le d \le b$ and $1 \le r \le b$, and let $S \subset \F_p$ have $d + 1$ elements. Then
\[
  \sum_{\operatorname{supp} m = S} h_s(m) = \begin{cases} 0, & r < d, \\ \varepsilon_d\, r!/d!, & r \ge d, \end{cases}
\]
the sum over the profiles with support $S$, border $s$ and all entries less than $p$, with $\varepsilon_0 = 1$. In particular
$\sum_{\operatorname{supp} m = S} h_{dp}(m) = \varepsilon_d$ for every set $S$ of $d + 1$ elements, and for $d = 4$ the sum is $2304$.
\end{corollary}

\begin{proof}
By Theorem~\ref{thm:product} and Corollary~\ref{cor:top-coefficient} the coefficient of $X_0^d X_1^b \cdots X_d^b$ in $H_{dp}$ is
$(-1)^d \varepsilon_d/d!$. As $H_{dp}$ has the largest possible weight, this coefficient is also the
top coefficient of $X_0^{b-d} H_{dp}$ restricted to any set $S$ of $d + 1$ positions. Now let $S$ be arbitrary and multiply the restriction of
$H_s$ to $S$ by $X_0^{b-r}$. If $r < d$, then $s = dp - (d - r)$ and $H_s$ has weight less than $\binom{d+1}{2} b$ by
Corollary~\ref{cor:borders}, so the top coefficient vanishes. If $r \ge d$, then $H_s = X_0^{r-d} H_{dp}$ and the top coefficient is
$(-1)^d \varepsilon_d/d!$. In the seed variables the same top coefficient is, by Lemma~\ref{lem:top},
\[
  (b - r)! \sum_m \frac{h_s(m)}{\prod_{j \in S} m_j!\, (b - m_j)!} = (-1)^{r+1} \frac{1}{r!}\, (-1)^{s + d + 1} \sum_m h_s(m)
  = \frac{(-1)^d}{r!} \sum_m h_s(m) ,
\]
by $m!\, (b - m)! \equiv (-1)^{m+1}$ and $s \equiv r \pmod 2$; every profile here has support $S$. This gives the corollary.
\end{proof}

These sums are universal, although the single coefficients $h_s(m)$ depend on the profile. They can be refined by the
index moment.

\begin{corollary}\label{cor:index-moments}
Let $1 \le d \le b$, $q = \binom{d+1}{2}$, $S \subset \F_p$ with $d + 1$ elements and $a \in \F_p$. Then
\[
  \sum_{\substack{\operatorname{supp} m = S \\ \mu(m) = a}} h_{dp}(m) = \varepsilon_d\, (\mathbf 1_{a = 0} - q) ,
\]
the sum over the profiles with border $dp$ and all entries less than $p$.
\end{corollary}

\begin{proof}
Let $Z = R + T$; then $\pi_a = 1 - (Z - a)^b$ multiplies $x^m$ by $1$ if $\mu(m) = a$ and by $0$ otherwise. Write
$\Pi = \mathcal P_{(1,\dots,d)}(A)$. By Corollary~\ref{lem:raising} $R \Pi = 0$, and by Lemma~\ref{lem:invariance}(d) with $j = b$ applied to
$-T$, $T \Pi = -\mathcal P_{(b, 2, \dots, d)}(A)$: the first factor $P_b$ becomes $P_1$, the second an index divisible by $p$, and the other
factors give products with $\sum_i \lfloor n_i/p \rfloor < \binom d2$, which vanish by (b). The operator $R$ raises the weight by $1$ and $T$
changes it by $1 - b$. In a word of $(Z - a)^b$ applied to $\Pi$, the first letter different from $-a$ must be $T$, since $R \Pi = 0$; so no
word raises the weight above $qb$, and the weight stays $qb$ only for the word $(-a)^b$ and for $R^{b-1} T$. By (d) with $j = 0$, $R$ replaces
$P_{ip - l}$ by $(1 - l) P_{ip - (l-1)}$. After $k$ steps the surviving indices are distinct positive integers, by the alternation, with sum $q$, hence a permutation $\sigma$ of
$1, \dots, d$; the allocation of $l_i - \sigma(i)$ steps to the factor $i$ contributes $(-1)^k k! \prod_i \binom{l_i - 1}{\sigma(i) - 1}$, and the
alternation contributes $\sgn(\sigma)$. For $k < p$ this gives
\begin{equation}\label{eq:raising-power}
  R^k \mathcal P_l = (-1)^k k!\, \det_{i,j} \binom{l_i - 1}{j - 1}\, \Pi = (-1)^k k!\, \frac{\Delta(l_1 - 1, \dots, l_d - 1)}{\prod_{j<d} j!}\, \Pi
  \qquad \Bigl(\sum_i l_i = q + k\Bigr) ,
\end{equation}
and $(-1)^k k! \equiv -1$ for $k = b - 1$ and for $k = b$. For $l = (b, 2, \dots, d)$ the quotient is
$\prod_{j=2}^d (j + 1) \cdot \prod_{j \le d-2} j!/\prod_{j \le d-1} j! = q$. Hence $R^{b-1} T \Pi = q\, \Pi$: the form $\pi_a H_{dp}$ has no component of weight above $qb$, and its component of weight $qb$ is
$(\mathbf 1_{a=0} - q) H_{dp}$. As in the proof of Corollary~\ref{cor:support-sums}, with $r = d$, the top coefficient of
$X_0^{b-d}\, \pi_a H_{dp}$ restricted to $S$ is $(-1)^d/d!$ times the sum in question, and by the weights it is
$(\mathbf 1_{a=0} - q)(-1)^d \varepsilon_d/d!$.
\end{proof}

For $d = 4$ the sum over the profiles with index moment $0$ is $-9 \cdot 2304$, and $(p - 5)!\, (-9 \cdot 2304) \equiv 864$, because
$(p-5)! \equiv -1/24$. Theorem~\ref{thm:kernel-functional} shows that this is the constant of
Theorem~\ref{thm:main}.

\section{The block reduction at orders \texorpdfstring{$dp$}{dp}}\label{sec:filter}

In this section $d \ge 4$ is even, $p > d + 1$ is a prime, $n = dp$, $b = p - 1$, $q = \binom{d+1}{2}$ and
\[
  e_d = q + 2d - 1 .
\]
The aim is to prove $p^{e_d} \mid D_n$ and to express $D_n/p^{e_d}$ modulo $p$ through the cyclic form $H_{dp}$ of
Section~\ref{sec:gram-form} (Theorem~\ref{thm:double-star}). The idea is to split the rows of a matrix of order $n$ into $d - 1$ upper
blocks and one lower block of $p$ rows. The lower block contributes the factor $p^{q+1}$, and a group of cyclic rotations of the
$(d-1)d$ blocks of size $p \times p$ of the upper part contributes $2d - 2$ more (Figure~\ref{fig:blocks}). For $d = 4$ one has
$e_4 = 17$; this case is used in Sections~\ref{sec:factorisation} and~\ref{sec:colours}.

\begin{figure}[ht]
\centering
\resizebox{\textwidth}{!}{\begin{tikzpicture}[font=\footnotesize, >={Stealth[length=1.8mm]}]
  \def\s{0.95}
  \foreach \i in {1,2,3} \foreach \j in {1,2,3,4}
    \draw[black!60, fill=blue!6] ({(\j-1)*\s},{-(\i-1)*\s}) rectangle ++(\s,-\s);
  \foreach \i in {1,2,3} \foreach \j in {1,2,3,4} {
    \pgfmathtruncatemacro{\jj}{\j-1}
    \node at ({(\j-0.5)*\s},{-(\i-0.5)*\s}) {$X_{\i\jj}$};
  }
  \draw[black!60, fill=orange!15] (0,{-3*\s}) rectangle ({4*\s},{-4*\s});
  \node at ({2*\s},{-3.5*\s}) {lower block $Y$};
  \foreach \i in {1,2,3} {
    \coordinate (c) at (-0.42,{-(\i-0.5)*\s});
    \draw[->, thick, black!65] ($(c)+(60:0.26)$) arc[start angle=60, end angle=300, radius=0.26];
    \node[left] at ($(c)+(-0.24,0)$) {$r_\i$};
  }
  \foreach \j in {1,2,3,4} {
    \coordinate (c) at ({(\j-0.5)*\s},0.34);
    \draw[->, thick, black!65] ($(c)+(150:0.26)$) arc[start angle=150, end angle=30, radius=0.26];
    \pgfmathtruncatemacro{\jj}{\j-1}
    \node[above] at ($(c)+(0,0.22)$) {$s_{\jj}$};
  }
  \draw[decorate, decoration={brace, amplitude=4pt}] ({4*\s+0.12},0) -- ({4*\s+0.12},{-3*\s})
    node[midway, right=6pt, align=left] {$3p$ rows: rotations\\ $\Gamma = (\Z/p)^7$, factor $p^6$};
  \draw[decorate, decoration={brace, amplitude=4pt}] ({4*\s+0.12},{-3*\s-0.03}) -- ({4*\s+0.12},{-4*\s})
    node[midway, right=6pt, align=left] {$p$ rows: factor $p^{11}$};
  \begin{scope}[xshift=8.6cm, yshift=-0.35cm]
    \foreach \i in {1,2,3} \node[circle, draw=black!60, fill=blue!6, inner sep=1.5pt, minimum size=5mm] (R\i) at (0,{-(\i-1)*1.0-0.5}) {$\i$};
    \foreach \j in {0,1,2,3} \node[circle, draw=black!60, fill=orange!15, inner sep=1.5pt, minimum size=5mm] (C\j) at (2.6,{-\j*1.0}) {$\j$};
    \foreach \i/\j in {2/1,2/2,2/3,3/1,3/2,3/3} \draw[dashed, black!45] (R\i) -- (C\j);
    \foreach \i/\j in {1/0,2/0,3/0,1/1,1/2,1/3} \draw[very thick, black!75] (R\i) -- (C\j);
    \node[above] at (0,0.05) {row blocks};
    \node[above] at (2.6,0.3) {column blocks};
  \end{scope}
\end{tikzpicture}}
\caption{The case $d = 4$. Left: a matrix of order $4p$ in blocks of size $p$. Expanding along the lower block row $Y$ gives the factor
$p^{11}$ (Lemma~\ref{lem:lower}). The rotations $r_i$ of the rows inside the three upper row blocks and $s_j$ of the columns inside the
four column blocks form $\Gamma = (\Z/p)^7$; their orbits give six more factors $p$, and modulo $p$ only circulant blocks remain. Right:
the complete bipartite graph on the row blocks and the column blocks of the upper part, with the spanning tree $\mathsf T'$ (solid). The
binary seeds on the tree are normalised modulo translation, and the six off-tree blocks (dashed) carry the squarefree extraction.}
\label{fig:blocks}
\end{figure}

Index the row blocks of the upper part by $1, \dots, d-1$ and the column blocks by $0, \dots, d-1$; the lower block row has the index
$0$. A \emph{binary seed} is a seed with entries in $\{0,1\}$; it is \emph{constant} if it is $0$ or $(1, \dots, 1)$. A nonconstant binary
seed has trivial stabiliser under translation, since $p$ is prime. Let $\mathcal B$ be a set of representatives of the nonconstant binary
seeds modulo translation, and for a binary seed $a$ write $|a| = \bar a$ for its number of ones. For a seed $v$ and indeterminates
$z = (z_k)_{k \in \Z/p}$ let $\nu(v; z) = \prod_{j \in \Z/p} \sum_{k \in \Z/p} v_{k - j}\, z_k$ be the product of the entries of the vector
$C(v) z$. Write $h = h_{dp}$ and $H = H_{dp}$ in this section, $H^{\mathrm S}$ for $H$ as a polynomial in the seed variables with all
exponents less than $p$, and $H^{\mathrm M}$ for its representative in the moments $X_0, \dots, X_b$ with all exponents less than $p$; they
agree modulo the $p$-th powers of the seed variables.

\subsection{The lower block}\label{subsec:lower}

Let $X$ be a $(d-1)p \times n$ and $Y$ a $p \times n$ matrix of indeterminates, and put
\[
  F(X) = [Y^{J}] \det\begin{pmatrix} X \\ Y \end{pmatrix}^{n} ,
\]
where $J$ is the all-ones matrix of the size of $Y$. Then $D_n = [X^J] F(X)$. For an $n \times p$ matrix $L$ and a row
profile $m \in \Z_{\ge 0}^p$ with $|m| = n$ let
\[
  a_m(L) = [z^m] \prod_{j=1}^{n} \sum_{i=1}^p L_{ji} z_i ,
\]
and for formal variables $(a_m)_m$ let
\[
  U(a) = \sum_T G_n(T) \prod_{i=1}^p a_{T_i} ,
\]
the sum over all regular $p \times p$ tables $T$ with border $n$, where $T_i$ is the $i$-th row of $T$.

\begin{lemma}\label{lem:lower}
With $F$, $a_m(L)$ and $U$ as above, the following hold.
\begin{enumerate}[label=(\alph*)]
\item $U(a(L)) = [Y^J] \det(YL)^n$.
\item If $X = [B \mid C_0]$ with $B$ of size $(d-1)p \times (d-1)p$, then over the ring with $\det B$ inverted
$F(X) = \det(B)^n\, U(a(L))$ with $L = \binom{-B^{-1} C_0}{I_p}$.
\item As a polynomial in the variables $a_m$, $U$ has all coefficients divisible by $p^{q+1}$, and $p^{q+1}$ divides every
coefficient of $F$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Expand $\det(YL)^n = \sum_T ([Z^T] \det(Z)^n) \prod_{i,k} (YL)_{ik}^{T_{ik}}$. In row $i$ the coefficient of
$\prod_j y_{ij}$ in $\prod_k (\sum_j y_{ij} L_{jk})^{T_{ik}}$ is $T_i!\, a_{T_i}(L)$: one distributes the $n$ indices $j$ to the
factors, $T_{ik}$ of them to the factor $k$, and the orderings within each factor give $\prod_k T_{ik}!$. Since
$T! = \prod_i T_i!$, the claim follows.

(b) By the Schur complement, $\det \binom{B \;\, C_0}{Y_1 \; Y_2} = \det(B) \det(Y_2 - Y_1 B^{-1} C_0) = \det(B) \det(YL)$
for $Y = [Y_1 \mid Y_2]$. Raise to the power $n$, extract $[Y^J]$ and use (a).

(c) The coefficient of a monomial $\prod_i a_{T_i}$ in $U$ is the number of distinct orderings of the rows of $T$ times
$G_n(T)$, since permuting the rows does not change $G_n(T)$ for even $n$. By Corollary~\ref{cor:content}, $p^q$ divides
$G_n(T)$. If the rows of $T$ are not all equal, the number of orderings is a multinomial coefficient $p!/\prod \mu!$ with all
multiplicities $\mu < p$, hence divisible by $p$. If all rows are equal, then each row has column sums $n/p = d$ in every
column, so $T = dJ_p$, and Lemma~\ref{lem:four-J} gives $p^{q+1}$. For $F$, (b) shows that $\det(B)^k F \in p^{q+1}\Z[X]$ for
some $k$, because the entries of $L$ lie in $\Z[X][\det(B)^{-1}]$. Since $\det(B)$ is a primitive polynomial, Gauss's lemma
gives $F \in p^{q+1} \Z[X]$.
\end{proof}

\subsection{Rotations of the upper blocks}\label{subsec:rotations}

The upper part $X$ consists of the $(d-1)d$ blocks $X_{ij}$, $1 \le i \le d-1$, $0 \le j \le d-1$. The monomial $X^J$ has degree $p^2$
in the entries of each block. Let $\Pi$ be the projection of polynomials in $X$ onto the terms of degree exactly $p^2$ in each block,
and let $\Phi = \Pi(F)/p^{q+1}$, a polynomial with integer coefficients by Lemma~\ref{lem:lower}(c). Then $D_n/p^{q+1} = [X^J] \Phi$.

\begin{lemma}\label{lem:rank-one}
If some block of a matrix $X$ has rank at most one, then $\Phi(X) = 0$.
\end{lemma}

\begin{proof}
Laplace expansion of $\det\binom XY$ along the rows of $X$ shows that $F$ is a linear combination of products of $n$ maximal
minors of $X$. Multiply each block $X_{ij}$ by its own scalar $\lambda_{ij}$. Then $\Phi(X)$ is the coefficient of
$\prod \lambda_{ij}^{p^2}$ in $F/p^{q+1}$ evaluated at the scaled matrix. If $X_{ij}$ has rank at most one, every maximal minor of
the scaled matrix has degree at most one in $\lambda_{ij}$, since the scaled entries form a matrix of rank at most one
inside the minor. Hence $F$ has degree at most $n = dp < p^2$ in $\lambda_{ij}$, and the coefficient vanishes.
\end{proof}

\begin{proposition}\label{prop:p17}
$p^{e_d}$ divides $D_n$.
\end{proposition}

\begin{proof}
The polynomial $\Phi$ is homogeneous of degree $(d-1)d\, p^2$, which is the number of entries of $X$ and even. For a polynomial $P$ of
degree at most $r$ in $r$ variables one has $[x_1 \cdots x_r] P = \sum_{x \in \{0,1\}^r} (-1)^{r - |x|} P(x)$, because the sum
annihilates every monomial that misses a variable. Hence
\begin{equation}\label{eq:binary}
  \frac{D_n}{p^{q+1}} = \sum_{X \in \{0,1\}^{(d-1)p \times n}} (-1)^{|X|}\, \Phi(X) ,
\end{equation}
where $|X|$ is the number of ones. Let the group $\Gamma = (\Z/p)^{2d-1}$ act on $(0,1)$-matrices by cyclic rotation of the rows
inside each of the $d - 1$ row blocks and of the columns inside each of the $d$ column blocks. Permuting the rows of $X$
changes $\det\binom XY^n$ by $(\pm 1)^n = 1$, and permuting the columns of $X$ and $Y$ together fixes $Y^J$; both respect the
blocks. Hence $\Phi$ and $|X|$ are constant on $\Gamma$-orbits.

Let $X$ be binary with $\Phi(X) \ne 0$, and let $g = (r_1, \dots, r_{d-1}; s_0, \dots, s_{d-1}) \in \Gamma$ be a nonzero element
fixing $X$. If some coordinate of $g$ is zero, there is a block $X_{ij}$ for which exactly one of $r_i$, $s_j$ is nonzero.
That block is then invariant under a nontrivial rotation of its columns alone, or of its rows alone; since $p$ is prime, its
rows, or its columns, are constant, and it has rank at most one. This contradicts Lemma~\ref{lem:rank-one}. Thus every
nonzero element of the stabiliser has all coordinates nonzero. A subgroup of dimension two would contain a nonzero
element with a zero coordinate, so the stabiliser has order $1$ or $p$, and the orbit of $X$ has $p^{2d-1}$ or $p^{2d-2}$ elements.
Grouping \eqref{eq:binary} by orbits shows $p^{2d-2} \mid D_n/p^{q+1}$.
\end{proof}

Modulo $p$, only the orbits whose stabiliser is a line $\ell \subset \Gamma$ with all coordinates nonzero remain:
\[
  \frac{D_n}{p^{e_d}} \equiv \sum_{\ell} \sum_{O} (-1)^{|X_O|}\, \Phi(X_O) \pmod p ,
\]
where $O$ runs over the orbits with stabiliser $\ell$ and $X_O \in O$. There are $(p-1)^{2d-2}$ such lines. Multiplying the row
indices of the $i$-th row block by a unit $\rho_i$ and the column indices of the $j$-th column block by a unit $\sigma_j$
permutes rows and columns inside the blocks, preserves $\Phi$ and $|X|$, and maps the orbits with stabiliser $\ell$
bijectively to those with stabiliser $\ell'$, for suitable choices, between any two such lines. All lines therefore give the
same inner sum, and $(p-1)^{2d-2} \equiv 1$. It suffices to take the line spanned by $(1, \dots, 1)$. A $(0,1)$-matrix fixed by it is
invariant under the simultaneous rotation of all row and column indices, so each block is a circulant: $X = (C(x_{ij}))$ with
binary seeds $x_{ij}$.

The group $\Gamma/\ell$ acts on these matrices by translating the seed $x_{ij}$ by $s_j - r_i$. Let $\mathsf T'$ be the spanning tree of
the complete bipartite graph $K_{d-1,d}$ on the row blocks and column blocks with the $2d - 2$ edges $(i, 0)$, $1 \le i \le d-1$, and
$(1, j)$, $1 \le j \le d - 1$. The differences $s_j - r_i$ on the tree edges determine $(r, s)$ modulo $\ell$, so translating the tree
seeds independently describes the action of $\Gamma/\ell$. By Lemma~\ref{lem:rank-one} only matrices whose seeds are all nonconstant
contribute, and a nonconstant seed has trivial stabiliser. Hence each relevant orbit has exactly one representative with
$x_e = a_e \in \mathcal B$ for $e \in \mathsf T'$, while the $(d-1)(d-2)$ seeds $x_{ij}$ with $i \ge 2$, $j \ge 1$ are arbitrary binary
seeds. Allowing constant seeds there adds only zero terms. Thus
\begin{equation}\label{eq:tree-sum}
  \frac{D_n}{p^{e_d}} \equiv \sum_{a \in \mathcal B^{\mathsf T'}} \; \sum_{y} (-1)^{|X|}\, \Phi(X(a, y)) \pmod p ,
\end{equation}
where $y$ runs over the binary seeds of the off-tree blocks and $X(a, y)$ is the block circulant matrix with these seeds.

\subsection{The Frobenius root}\label{subsec:frobenius}

On block circulant matrices $X = (C(x_{ij}))$, consider $F/p^{q+1}$ as a polynomial in the seed entries $x_{ij,k}$. Write
$F/p^{q+1} = \sum_E f_E X^E$ with exponent matrices $E$. The simultaneous rotation of all row and column indices permutes the
$E$, fixes the $f_E$, and does not change the image of $X^E$ in the seed variables. Orbits of length $p$ therefore cancel
modulo $p$. A fixed $E$ is itself block circulant, $E = (C(m_{ij}))$, and $X^E$ becomes $\prod x_{ij}^{p\, m_{ij}}$ in the
multi-index notation for seeds. Hence
\[
  (F/p^{q+1})\bigl((C(x_{ij}))\bigr) \equiv Q(x)^p \pmod p, \qquad Q(x) = \sum_{m} f_{(C(m_{ij}))}\, x^{m} ,
\]
by the Frobenius congruence $(\sum c_k u_k)^p \equiv \sum c_k u_k^p$ for integers $c_k$. The projection $\Pi$ corresponds to the
part of $Q$ of degree $p$ in each seed. At binary points $Q(x)^p \equiv Q(x)$. The exponent matrices of $F$ have row sums $n = dp$
and column sums $n - p = (d-1)p$, so each block row of $Q$ has degree $dp$ and each block column degree $(d-1)p$.

Now fix $a \in \mathcal B^{\mathsf T'}$ and sum \eqref{eq:tree-sum} over the off-tree seeds $y$. The part of $Q$ of degree $p$ in
each seed has degree $(d-1)(d-2)p$ in the $(d-1)(d-2)p$ variables $y_{ij,k}$, so by the inclusion and exclusion identity above, and since
$(-1)^{|X|} = (-1)^{p(|a| + |y|)} = (-1)^{|a| + |y|}$ with $|a| = \sum_e |a_e|$, the sum over $y$ extracts the coefficient of
$Y_* = \prod_{i \ge 2,\, j \ge 1} \prod_k y_{ij,k}$ with sign $(-1)^{|a|}$. Once each off-tree seed has degree $p$, the border
conditions force degree $p$ on every tree edge: in column block $j \ge 1$ the seed $x_{1j}$ has degree $(d-1)p - (d-2)p = p$, and then
in row block $i$ the seed $x_{i0}$ has degree $dp - (d-1)p = p$. The projection can therefore be dropped, and
\begin{equation}\label{eq:Y-extraction}
  \frac{D_n}{p^{e_d}} \equiv \sum_{a \in \mathcal B^{\mathsf T'}} (-1)^{|a|}\, [Y_*]\, Q(a, y) \pmod p .
\end{equation}

It remains to compute $Q$ from the lower block. Let $x = (x_{ij})$ be the $(d-1) \times d$ matrix of upper seeds, over the group algebra
$\mathsf A$, and let $\ell_j \in \mathsf A$, $0 \le j \le d-1$, be its signed maximal minors, so that the expansion of a $d \times d$
determinant along a further row of seeds $y_0, \dots, y_{d-1}$ is $\sum_j y_j \ell_j$. Put $P_\ell(z) = \prod_{j=0}^{d-1} \nu(\ell_j; z)$.

\begin{lemma}\label{lem:Q-minors}
As a polynomial identity in the upper seeds,
\[
  Q = - \sum_{[m]} h(m)\, [z^m] P_\ell(z) + \eta \prod_j \bar\ell_j^{\,p} ,
\]
where $[m]$ runs over the translation classes of nonconstant profiles with border $n$ and $\eta = G_n(dJ_p)/p^{q+1} \bmod p$.
\end{lemma}

\begin{proof}
The block column $L_\ell = (C(\ell_j))_j$ satisfies $X L_\ell = 0$ by Cramer's rule, so on the chart where the minor $\ell_{d-1}$ of the
first $d - 1$ column blocks is invertible, $L_\ell = L\, C(\ell_{d-1})$ with $L$ as in Lemma~\ref{lem:lower}(b). By Lemma~\ref{lem:lower}(a),
$U(a(L C(\ell_{d-1}))) = \det C(\ell_{d-1})^n\, U(a(L))$, and $\det C(\ell_{d-1}) \equiv \bar\ell_{d-1}^{\,p}$ by \eqref{eq:circ-det}, which up to
sign is the factor $\det(B)$ of Lemma~\ref{lem:lower}(b). As $n$ is even, the reduction of $F/p^{q+1}$ at the upper seeds is
$(U/p^{q+1})(a(L_\ell))$, and $a_m(L_\ell) = [z^m] P_\ell(z)$, since the rows of $C(\ell_j)$ give the factor $\nu(\ell_j; z)$.

Group the monomials $\prod_i a_{T_i}$ of $U/p^{q+1}$ by the multiset of rows of $T$. A simultaneous rotation of the columns of
$T$ permutes these multisets, preserves their coefficients, and after the substitution $a_m = a_m(L_\ell)$ preserves the
monomials, because $a_m(L_\ell)$ is invariant under translation of $m$. Multisets in orbits of length $p$ cancel modulo $p$. A fixed
multiset of $p$ rows consists either of one full translation class of a nonconstant profile $m$, or of $p$ copies of a constant profile,
which must be $d \cdot \mathbf 1$. In the first case $T$ is $C(m)$ up to the order of the rows, there are $p!$ orderings, and the coefficient is
$p!\, G_n(C(m))/p^{q+1} \equiv (p-1)!\, h(m) \equiv -h(m)$. In the second case $T = dJ_p$, and the coefficient is $\eta$. Therefore the
reduction is $-\sum_{[m]} h(m)\, a_m(L_\ell)^p + \eta\, a_{d\mathbf 1}(L_\ell)^p$, which is the $p$-th power of the claimed expression by the
Frobenius congruence; here profiles with an entry at least $p$ have $h(m) = 0$. In $a_{d\mathbf 1}(L_\ell)$ the rotation of the indices cancels
all choices except those with a constant offset in each factor $\nu(\ell_j; z)$, which gives $\prod_j \bar\ell_j^{\,p}$. In a field of
characteristic $p$ the Frobenius map is injective, and both sides are polynomials, so the identity holds without the chart.
\end{proof}

\subsection{The double star and the phases}\label{subsec:double-star}

Index the rows and columns of a $d \times d$ matrix by $0, \dots, d-1$. Let $\mathsf T$ be the set of the $2d - 1$ positions in row $0$
or column $0$, and $\mathsf U = \{1, \dots, d-1\}^2$ the other $(d-1)^2$; $\mathsf T$ is a spanning tree of the complete bipartite graph on
the rows and columns, a \emph{double star} (Figure~\ref{fig:doublestar}).

\begin{figure}[ht]
\centering
\begin{tikzpicture}[font=\footnotesize]
  \def\s{0.8}
  \foreach \i in {0,1,2,3} \foreach \j in {0,1,2,3} {
    \pgfmathsetmacro{\t}{(\i==0 || \j==0) ? 1 : 0}
    \ifdim\t pt>0.5pt
      \draw[black!60, fill=orange!20] ({\j*\s},{-\i*\s}) rectangle ++(\s,-\s);
    \else
      \draw[black!60, fill=blue!6] ({\j*\s},{-\i*\s}) rectangle ++(\s,-\s);
      \node at ({(\j+0.5)*\s},{-(\i+0.5)*\s}) {$r_{\i\j}$};
    \fi
  }
  \foreach \i in {0,1,2,3} \node[left] at (0,{-(\i+0.5)*\s}) {$\i$};
  \foreach \j in {0,1,2,3} \node[above] at ({(\j+0.5)*\s},0) {$\j$};
  \node[right, align=left] at ({4*\s+0.3},{-0.5*\s}) {$\mathsf T$: row $0$ and column $0$};
  \node[right, align=left] at ({4*\s+0.3},{-2.5*\s}) {$\mathsf U = \{1,2,3\}^2$:\\ nine free phases};
\end{tikzpicture}
\caption{The double star $\mathsf T$ (shaded) and the nine positions of $\mathsf U$ for $d = 4$. In Theorem~\ref{thm:double-star} the
positions of $\mathsf T$ carry normalised seeds and those of $\mathsf U$ the phases $r_e$.}
\label{fig:doublestar}
\end{figure}

For $a \in \mathcal B$ put $B_a = a/|a|$, a seed with augmentation $1$, and $w(a) = (-1)^{|a|} |a|$. Then
$\sum_{a \in \mathcal B} w(a) = \sum_{k=1}^{b} (-1)^k k \binom pk/p = \sum_{k=1}^b (-1)^k \binom{b}{k-1} = 1$. For normalised seeds $(B_e)$ on the
$d^2$ positions, scalar variables $(y_e)$, phases $r \in \F_p^{\mathsf U}$, extended by $r_e = 0$ on $\mathsf T$, and a form $G$ of degree
$dp$ in the moments, let
\[
  \mathcal F_G((B_e)) = \sum_{r \in \F_p^{\mathsf U}} [y^p]\, G\bigl(\det\nolimits_{\mathsf A} (y_e\, \delta_{r_e} B_e)\bigr) ,
\]
where $\delta_r$ is the seed with a single $1$ at $r$, $[y^p]$ extracts the coefficient of $\prod_e y_e^p$, and $G$ is evaluated at the
moment vector of the seed.

\begin{lemma}\label{lem:representatives}
$\mathcal F_G((B_e))$ does not depend on the representative of $G$ modulo the $p$-th powers of the moments.
\end{lemma}

\begin{proof}
Two representatives differ by an element of the ideal generated by the $p$-th powers of the components $D_k$ of the argument. Modulo $p$,
$D_k^p$ is a signed sum over permutations $\sigma$ of terms $y_\sigma^p\, (B_\sigma)_{k - \sum_{e \in \sigma} r_e}^p$, with
$y_\sigma = \prod_{e \in \sigma} y_e$ and $B_\sigma$ the product of the $B_e$, $e \in \sigma$. Since $[y^p]$ asks for degree exactly $p$ in each
$y_e$, the cofactor of $y_\sigma^p$ does not involve the positions of $\sigma$. A permutation has at least $d - 2 \ge 2$ positions in
$\mathsf U$, and the phases there occur only through their sum; the sum over these phases is then a multiple of $p$.
\end{proof}

\begin{theorem}\label{thm:double-star}
Let $d \ge 4$ be even and $p > d + 1$ a prime. Then $p^{e_d}$ divides $D_{dp}$, and
\[
  \frac{D_{dp}}{p^{e_d}} \equiv - \sum_{(a_e) \in \mathcal B^{d^2}} \Bigl(\prod_e w(a_e)\Bigr)\, \mathcal F_H\bigl((B_{a_e})\bigr) \pmod p .
\]
\end{theorem}

\begin{proof}
The divisibility is Proposition~\ref{prop:p17}. Let the upper row blocks be the rows $1, \dots, d-1$ of a $d \times d$ matrix $M$ over
$\mathsf A$ and the column blocks its columns. As in \eqref{eq:Y-extraction}, the positions of the tree $\mathsf T'$ carry the seeds
$a_e \in \mathcal B$ and the off-tree positions $(i, j)$, $i \ge 2$, $j \ge 1$, carry independent seeds of variables. Let row $0$ consist
of seeds $y_0, \dots, y_{d-1}$ of variables, with $Y_0 = \prod_{j,k} y_{j,k}$; then $\det_{\mathsf A} M = \sum_j y_j \ell_j$.

\emph{Step 1.} The monomials $x^m$ with $h(m) \ne 0$ lie in free translation orbits, since the only constant profile $d \cdot \mathbf 1$ has
$h = 0$ by Lemma~\ref{lem:four-J}. Choose one monomial in each orbit, let $F_1$ be the sum of the chosen terms $h(m) x^m/m!$, rewrite it in
the moments and reduce it modulo the $X_i^p$. Then $F_1$ has degree at most $b$ in $X_b$, and $\mathcal T F_1 = H^{\mathrm S}$ modulo the
$x_k^p$, where $\mathcal T$ is the sum of the $p$ translations of the seed $x$. Distributing the $dp$ variables $y_{j,k}$ to the
components of the seed $\sum_j y_j \ell_j$ gives
\[
  [Y_0]\, F_1\Bigl(\sum_j y_j \ell_j\Bigr) = \sum_m m!\, [x^m] F_1 \cdot [z^m] P_\ell(z) = \sum_{[m]} h(m)\, [z^m] P_\ell(z),
\]
since the factorials kill all exponents at least $p$ and $[z^m] P_\ell$ is constant on translation orbits. By Lemma~\ref{lem:Q-minors},
$Q \equiv -[Y_0]\, F_1(\det_{\mathsf A} M) + \eta \prod_j \bar\ell_j^{\,p}$. The last term is a $p$-th power in the upper seeds and is killed by
the squarefree extraction on the off-tree positions. With \eqref{eq:Y-extraction},
\[
  \frac{D_n}{p^{e_d}} \equiv - \sum_{a \in \mathcal B^{\mathsf T'}} (-1)^{|a|}\, [Y_*]\, [Y_0]\, F_1(\det\nolimits_{\mathsf A} M) .
\]

\emph{Step 2.} Add the position $(0,0)$ to the tree; the new tree consists of row $1$ and column $0$. Extract squarefree on the
$(d-1)^2$ positions outside it, and let $g$ be what remains as a polynomial in the seed $y_0 = a_{00}$. It is homogeneous of degree $p$,
since row $0$ has total degree $dp$ and its other $d - 1$ seeds have degree $p$ each. Moreover $g(\mathbf 1) = 0$: replacing $y_0$ by
$y_0 + t\mathbf 1$ adds $t \bar\ell_0 \mathbf 1$ to $\det_{\mathsf A} M$, which changes only the moment $X_b$, and $F_1$ has degree at most $b$
in $X_b$, so the coefficient of $t^p$, which is $g(\mathbf 1)$, vanishes. By inclusion and exclusion,
$-[y_0^{\mathbf 1}]\, g = \sum_{a} (-1)^{|a|} g(a)$ over the nonconstant binary seeds $a$. A common translation of the $d$ seeds of row $0$
preserves the squarefree extractions already made and translates $\det_{\mathsf A} M$; grouping the sum by translation orbits therefore
replaces $F_1$ by $\mathcal T F_1$ and keeps one representative $a_{00} \in \mathcal B$ per orbit.

\emph{Step 3.} The difference between $\mathcal T F_1$ and $H^{\mathrm S}$, or $H^{\mathrm M}$, lies in the ideal generated by the
$p$-th powers of the components of $\det_{\mathsf A} M$. By the Frobenius congruence each term of such a $p$-th power contains $p$-th powers
of variables on all $d$ positions of a permutation. A permutation meets row $1$ and column $0$ in at most two positions, so it has at least
$d - 2 \ge 2$ positions among those that are extracted squarefree, and the term does not contribute. Exchanging the rows $0$ and $1$ changes
$\det_{\mathsf A} M$ by a sign, which $H$ does not see since its degree $dp$ is even. After the exchange the extracted positions are those of $\mathsf U$; let $Z_*$ be the product of all variables of the seeds on
$\mathsf U$. This gives the binary double star formula
\[
  \frac{D_{dp}}{p^{e_d}} \equiv \sum_{(a_e)_{e \in \mathsf T} \in \mathcal B^{\mathsf T}} (-1)^{\sum_{e \in \mathsf T} |a_e|}\,
  [Z_*]\, H^{\mathrm S}(\det\nolimits_{\mathsf A} M) \pmod p ,
\]
with $\mathsf T$ the double star of row $0$ and column $0$, and the same holds with $H^{\mathrm M}$ in place of $H^{\mathrm S}$.

\emph{Step 4: phases.} Insert the projection onto the terms of degree exactly $p$ in each of the $d^2$ seeds, for all positions at once;
with all squarefree extractions present this does not change the coefficient, by the border conditions. After the squarefree extraction
on $\mathsf U$, the polynomial in the tree seeds is invariant under separate translation of each tree seed and homogeneous of degree $p$
in it, so $(-1)^{|a|} \Phi(a) = (-1)^{|a|} |a|^p \Phi(B_a) = w(a)\, \Phi(B_a)$ on each
tree position. On a position $e \in \mathsf U$ the squarefree extraction of a polynomial $\Psi$ homogeneous of degree $p$ in the seed $a_e$ is
$-\sum_{a} (-1)^{|a|} \Psi(a)$ over all binary seeds. The empty seed gives zero. Before these extractions are replaced, switch to $H^{\mathrm M}$, which is allowed by
Step~3 while all of them are present, and keep $H^{\mathrm M}$ during the replacement. For the full seed $\Psi(\mathbf 1) = 0$ as in Step~2,
since $H^{\mathrm M}$ has degree at most $b$ in $X_b$ and the projection keeps $\Psi$ homogeneous of degree $p$ in $a_e$. Every other binary seed is
$\delta_r \cdot |a|\, B_a$ for exactly one phase $r$ and one $a \in \mathcal B$, which turns the binary sum into the weighted sum over
$\mathcal B$ together with the sum over the phase $r_e$. The $(d-1)^2$ positions of $\mathsf U$ give the sign $(-1)^{(d-1)^2} = -1$. Finally
switch back to $H^{\mathrm S}$ by Lemma~\ref{lem:representatives}.
\end{proof}

The phases only see weights. Let $z_{e,j} = X_j(B_e)$, $1 \le j \le b$, be the moments of the normalised seeds; together with
$X_0(B_e) = 1$ they are coordinates on the normalised seeds. The seed $\delta_r$ has the moments $r^i$, and $E(u) = \sum_{k \le b} u^k/k!$
satisfies $E(ru)E(tu) \equiv E((r+t)u)$ modulo $u^p$, so in scaled moments the product of seeds is the product of truncated power series.
Hence the moment series $\sum_j X_j u^j/j!$ of $\det_{\mathsf A}(y_e \delta_{r_e} B_e)$ is
$\det(y_e E(r_e u) \hat B_e(u))$ modulo $u^p$, with $\hat B_e(u) = \sum_j z_{e,j} u^j/j!$. Give $r_e$ and $z_{e,j}$ the weights $1$ and $j$.

\begin{lemma}\label{lem:phase-weights}
If $G$ has weight $w$, then $\mathcal F_G$ is a polynomial in the $z_{e,j}$ whose monomials have weights $w - mb$ with
$m \ge (d-1)^2$.
\end{lemma}

\begin{proof}
By the formula for the moment series, $G$ of the moment vector is a polynomial in the $y_e$, $r_e$ and $z_{e,j}$ whose monomials have
weight $w$ in the $r_e$ and $z_{e,j}$. Since $\sum_{r \in \F_p} r^k$ is $-1$ for positive $k$ divisible by $b$ and $0$ otherwise, a monomial
survives the sum over the $(d-1)^2$ phases only if every phase has a positive exponent divisible by $b$.
\end{proof}

\begin{corollary}\label{cor:2kp}
Let $k \ge 3$ and $p > 2k + 1$. Then $p^{2k^2 + 5k}$ divides $D_{2kp}$.
\end{corollary}

\begin{proof}
Let $d = 2k \ge 6$; then $e_d = k(2k+1) + 4k - 1 = 2k^2 + 5k - 1$. By Theorem~\ref{thm:product}, $H$ has weight $\binom{d+1}{2} b$, and
$\binom{d+1}{2} < (d-1)^2$ for $d \ge 6$. By Lemma~\ref{lem:phase-weights}, $\mathcal F_H = 0$, so
$D_{dp}/p^{e_d} \equiv 0 \pmod p$ by Theorem~\ref{thm:double-star}.
\end{proof}

\begin{table}[ht]
\centering
\small
\begin{tabular}{lccccc}
\toprule
blocks $d$ & $2$ & $4$ & $6$ & $8$ & $10$\\
\midrule
weight of $H_{dp}$, in units of $b$ & $3$ & $10$ & $21$ & $36$ & $55$\\
weight needed by the phases & $1$ & $9$ & $25$ & $49$ & $81$\\
\bottomrule
\end{tabular}
\caption{Available and needed weight at the orders $dp$. The column $d = 2$ is listed for comparison only; the block reduction of this
section assumes $d \ge 4$.}
\label{tab:weights}
\end{table}

Table~\ref{tab:weights} compares the two weights. At $d = 4$ the cyclic form has exactly one unit of $b$ more than the phases need, which
is why the first residue at $4p$ is a single coefficient (Section~\ref{sec:factorisation}). For $d \ge 6$ every term dies.

\section{The residue at order \texorpdfstring{$4p$}{4p}}\label{sec:factorisation}

In this section $p \ge 7$, $d = 4$, $s = n = 4p$, $H = H_{4p}$, and $\mathsf T$, $\mathsf U = \{1,2,3\}^2$ and $\mathcal F_G$ are as in
Section~\ref{subsec:double-star}; there are nine phases. By Theorem~\ref{thm:product}, $H = 2304\, \mathcal P_{(1,2,3,4)}(A)$ has weight $10b$,
one more unit of $b$ than the nine phases need. One derivation on the normalised seeds shows that $\mathcal F_G$ does not depend on the
seeds for every $G$ in the lowering kernel, and at the trivial seeds the forms of weight $9b$ become a single coefficient of a $4 \times 4$
determinant.

\subsection{A derivation on normalised seeds}\label{subsec:derivation}

Treat the moments $z_{e,j} = X_j(B_e)$, $1 \le j \le b$, of the normalised seeds as independent variables, so that each $B_e(k)$ is an affine
linear polynomial in them, and let $\mathcal E$ be the derivation of the polynomial ring in the $z_{e,j}$ with
\[
  \mathcal E\, z_{e,j} = z_{e,j+1} - z_{e,1} z_{e,j} \qquad (1 \le j \le b), \qquad z_{e,p} = z_{e,1} .
\]
Since $\sum_k k^{j+1} B_e(k) = X_j(k B_e)$ and $k^p = k$, this means $\mathcal E\, B_e(k) = (k - z_{e,1})\, B_e(k)$ for $k \in \F_p$, as an identity of
polynomials; on the points of $\F_p$ the relations $z^p = z$ would make the derivation ill defined. With
$T = X_1\, \partial_{X_b}$ as in Section~\ref{subsec:product}, $R + T$ is the derivation $\sum_j j\, x_j \partial_{x_j}$ in the seed coordinates.

\begin{lemma}\label{lem:derivation}
For every form $G$ of degree $4p$ in the moments, $\mathcal E\, \mathcal F_G = \mathcal F_{(R+T) G}$.
\end{lemma}

\begin{proof}
Fix the phases $r$ and extend $\mathcal E$ to the scalars by $\mathcal E\, y_e = (r_e + z_{e,1})\, y_e$. On the components
$c(k) = y_e B_e(k - r_e)$ of the seed $y_e \delta_{r_e} B_e$ this gives $\mathcal E\, c(k) = k\, c(k)$. Since the product in $\mathsf A$ adds the
indices, $\mathcal E$ multiplies the $k$-th component of $\det_{\mathsf A}(y_e \delta_{r_e} B_e)$ by $k$ as well. It therefore acts on the
moments of this seed by $X_i \mapsto X_{i+1}$, with $X_p = X_1$, which is the action of $R + T$ on $G$. The part
$\sum_e (r_e + z_{e,1})\, y_e \partial_{y_e}$ of the extended derivation multiplies the coefficient of $\prod_e y_e^p$ by a multiple of $p$.
Hence $[y^p]$ commutes with $\mathcal E$, and the sum over $r$ gives the lemma.
\end{proof}

Let $\mathcal K_4$ be the lowering kernel of Section~\ref{subsec:kernel} for $d = 4$; it contains $H$, and by
Theorem~\ref{thm:basis} it is spanned by the forms $\mathcal P_l(A)$. Its elements have weights at most $10b$, and $H$ spans its part of
weight $10b$; by Lemma~\ref{lem:stable} it is stable under $R$ and $T$.

\begin{proposition}\label{prop:independent}
For every $G \in \mathcal K_4$ the value $\mathcal F_G((B_e))$ does not depend on the normalised seeds, and it vanishes unless $G$ has a
component of weight $9b$ or $10b$. Moreover $D_{4p}/p^{17} = -\mathcal F_H((\delta_0))$ in $\F_p$.
\end{proposition}

\begin{proof}
Let $\mathcal W$ be the space of the polynomials $\mathcal F_G$, $G \in \mathcal K_4$, in the $z_{e,j}$. By Lemma~\ref{lem:stable},
$(R + T) \mathcal K_4 \subset \mathcal K_4$, so $\mathcal E\, \mathcal W \subset \mathcal W$ by Lemma~\ref{lem:derivation}. The elements of
$\mathcal K_4$ have weights at most $10b$, so by Lemma~\ref{lem:phase-weights} the monomials of every element of $\mathcal W$ have weight at
most $b$, hence degree at most $b$. Suppose some element of $\mathcal W$ involves the coordinates of a position $e$, let $m$ be the largest
total degree in $z_{e,1}, \dots, z_{e,b}$ that occurs in $\mathcal W$, so $1 \le m \le b$, and let $W_m \ne 0$ be the part of this degree of
an element $W \in \mathcal W$. The only part of $\mathcal E$ that raises the degree in these variables is
$-z_{e,1} \sum_j z_{e,j}\, \partial_{z_{e,j}}$, which multiplies $W_m$ by $-m\, z_{e,1}$. So $\mathcal E W \in \mathcal W$ has the part
$-m\, z_{e,1} W_m \ne 0$ of degree $m + 1$, as $0 < m < p$, a contradiction. Hence every $\mathcal F_G$ is constant. Each weight component of
$G$ lies in $\mathcal K_4$, and for $G$ of weight $w$ the constant has weight $0 = w - mb$ with $m \ge 9$ by Lemma~\ref{lem:phase-weights};
so it vanishes unless $w \in \{9b, 10b\}$. Theorem~\ref{thm:double-star} with $\sum_{a \in \mathcal B} w(a) = 1$ gives the last statement.
\end{proof}

\subsection{The trivial seeds}\label{subsec:descent}

At the trivial seeds $B_e = \delta_0$ the phase sum is a single coefficient. Let $Y = (Y_e)$ be a $4 \times 4$ matrix of variables indexed by
$\{0,1,2,3\}^2$, in the role of the scalars $y_e$ of Section~\ref{subsec:double-star}, let $r_e$, $e \in \mathsf U$, be further variables, the phases, with $r_e = 0$ for $e \in \mathsf T$, let
$E(z) = \sum_{k=0}^b z^k/k!$,
\[
  f(t) = \det\bigl(Y_e\, E(t r_e)\bigr), \qquad X_j = j!\, [t^j] f(t) \quad (0 \le j \le b),
\]
and let $\mathcal R$ extract the coefficient of $\prod_{e \in \mathsf U} r_e^b$.

\begin{lemma}\label{lem:trivial-seeds}
Let $G \in \mathcal K_4$ have weight $9b$, and let $G^{\mathrm M}$ be its representative with all exponents less than $p$. Then
\[
  \mathcal F_G((\delta_0)) = -\Bigl[\prod_e Y_e^p\Bigr]\, \mathcal R\, G^{\mathrm M}(X_0, \dots, X_b) .
\]
\end{lemma}

\begin{proof}
For phases $r_e \in \F_p$ the moment vector of $\det_{\mathsf A}(Y_e \delta_{r_e})$ is $(X_j)_j$, because $\delta_r$ has the moment series
$E(r u)$ modulo $u^p$. By Lemma~\ref{lem:representatives} the representative $G^{\mathrm M}$ may be used. As a polynomial in the phases,
$G^{\mathrm M}(X)$ is homogeneous of degree $9b$, since $X_j$ has degree $j$. The sum over the nine phases keeps the monomials in which every
phase has a positive exponent divisible by $b$, each with the factor $-1$; here every phase has the exponent $b$, and the factor is
$(-1)^9 = -1$.
\end{proof}

Section~\ref{sec:colours} computes these coefficients through the four-colour sum and then the phase functional on all of $\mathcal K_4$.

\section{The four-colour sum and the phase functional}\label{sec:colours}

This section evaluates the phase functional of Section~\ref{sec:factorisation} on the whole lowering kernel $\mathcal K_4$. At the trivial
seeds the forms of weight $9b$ expand into the four-colour sum \eqref{eq:cp}, and the derivation of Section~\ref{subsec:derivation} then
determines the value on the top form (Theorem~\ref{thm:kernel-functional}); Theorem~\ref{thm:main} follows. The proof needs that the residue
weight has square zero (Lemma~\ref{lem:square-zero}). The last subsection collects the symmetries of
the colour sum that the computation of Section~\ref{sec:computation} uses, its description by ranks and its equidistribution.

Throughout this section $p \ge 7$ is a prime, and $a(M)$, $V$, $A$ and $\mathcal C$ are as in Section~\ref{subsec:results}.

\subsection{The square of the residue weight}\label{subsec:square}

The colour sum rests on one extra factor $p$ in the coefficients of $\det_3(X)^{2p}$.

\begin{lemma}\label{lem:square-zero}
For every $S \in V$,
\[
  \sum_{W \in V} A(W)\, A(S - W) = 0 .
\]
\end{lemma}

\begin{proof}
Identify $V$ with $\F_p^9$ through the nine entries outside the last row and column, and consider the group algebra
$\F_p[V] = \F_p[Y_1, \dots, Y_9]/(Y_1^p - 1, \dots, Y_9^p - 1)$ and the element $\mathcal A = \sum_{W} A(W)\, Y^W$. The
lemma states $\mathcal A^2 = 0$.

In the $4 \times 4$ determinant set the seven entries of the last row and column equal to $1$ and the other nine equal to
$Y_1, \dots, Y_9$, in the integral group ring $\Z[V]$. A monomial $Y^M$ becomes $Y^W$ with $W = M \bmod p$, so $\mathcal A$ is the reduction
modulo $p$ of the specialised polynomial $\Xi_p$ of Section~\ref{subsec:results}. The matrix $Y^{[p]}$ specialises to the all-ones matrix,
whose determinant vanishes. Hence $\det(Y)^p$ specialises to an element of $p\, \Z[V]$, and $\mathcal A$ is the reduction of $\det(Y)^p/p$ after
this specialisation. By the Schur complement at the corner,
the specialised determinant is $\det_3(X)$ with the $3 \times 3$ matrix $X = (Y_{kl} - 1)$.

By Proposition~\ref{prop:group-ring} for the $3 \times 3$ matrix $X$ in the integral group ring, with $B_3(p) = 1$ and
$B_3(2p) = 2 + 1 + 0 = 3$, $\det_3(X)^p \in p\, \Z[V]$ and $\det_3(X)^{2p} \in p^3\, \Z[V]$. Hence $\mathcal A^2$ is the reduction of
$\det_3(X)^{2p}/p^2$, which is divisible by $p$.
\end{proof}

In the same way, Proposition~\ref{prop:group-ring} gives $(\det_n(X)^p/p)^k \in p^{\binom k2}\, \Z[\Gamma]$ for $n \ge k$ and $k < p$,
because $B_n(kp) = \binom{k+1}{2}$; so the residue weight of a determinant of any size $n \ge 3$ has square zero.

\subsection{From the trivial seeds to the colour sum}\label{subsec:colour-formula}

Throughout, $Y$, $\mathsf T$, $\mathsf U$, $E$, $f$, $X_j$ and $\mathcal R$ are as in Section~\ref{subsec:descent}, and the phases $r_e$ are
computed modulo their $p$-th powers; this does not affect $\mathcal R$, which asks for the exponent $b$.

\subsubsection*{Step 1: the neutral element}

Let $\mathfrak A = \F_p[Y_e]/(Y_e^p - 1)$ be the group algebra of $(\Z/p)^{16}$, with the coefficient $\tau = \tau_\emptyset$ at the neutral element. In
$\mathfrak A$ the constant coefficient $X_0 = \det Y$ has $X_0^p = \det(Y_e^p) = 0$, and the other $X_j$ contain phases; so multiples
of the $X_j^p$ vanish, and $G(X)$ does not depend on the representative of a form $G$.

\begin{lemma}\label{lem:extraction}
For $S \subset \mathsf T$ let $\tau_S$ be the coefficient at the neutral element in the group algebra of the variables $Y_e$, $e \notin S$,
after setting $Y_e = 0$ for $e \in S$. Let $\Phi$ be a polynomial in the sixteen $Y_e$ whose monomials have all row and column degrees $4p$
and contain every $Y_e$ with $e \in \mathsf U$. Then
\[
  \Bigl[\prod_e Y_e^p\Bigr] \Phi = \sum_{S \subset \mathsf T} (-1)^{|S|}\, \tau_S(\Phi) ,
\]
and $(\det Y)^p = 0$ in each of the rings of the $\tau_S$. In particular two such polynomials that differ by a multiple of $(\det Y)^p$
have the same coefficient of $\prod_e Y_e^p$.
\end{lemma}

\begin{proof}
A monomial with all exponents divisible by $p$ and all sixteen exponents positive has all row sums $4p$, so it is $\prod_e Y_e^p$. A
monomial of $\Phi$ with all exponents divisible by $p$ can have exponent zero only on positions of $\mathsf T$, and inclusion and exclusion
over this set of positions gives the formula. In the ring of $\tau_S$ one has $(\det Y)^p = \det(Y_e^p) = \det(\mathbf J - \mathbf 1_S)$,
where $\mathbf J$ is the all-ones matrix and $\mathbf 1_S$ the indicator of $S$. Since $S$ lies in row $0$ and column $0$, the rows
$1, 2, 3$ of this matrix lie in the span of $(1,1,1,1)$ and $(1,0,0,0)$, so the determinant vanishes.
\end{proof}

\begin{lemma}\label{lem:neutral}
For every $G \in \mathcal K_4$ of weight $9b$, $[\prod_e Y_e^p]\, \mathcal R\, G^{\mathrm M}(X) = \tau\, \mathcal R\, G(X)$.
\end{lemma}

\begin{proof}
\emph{Change of the double star.} Let $\mathfrak C$ be a quotient of the polynomial ring in which $(\det Y)^p = 0$, and let $\mathsf T'$ be
another double star, a row and a column. Making the phases vanish on $\mathsf T'$ amounts to adding row and column phases, which
multiplies $f(t)$, modulo $t^p$, by $E(\theta t)$ with a linear form $\theta$ in the phases, $\theta^p = 0$. Since
$\frac{d}{dt} E(\theta t) = \theta E(\theta t) + \theta^p t^b$ and $E(\theta t)^p = 1$, one has
$\mathcal N(fE) = \mathcal N(f) E^p + \theta f^p E^p = \mathcal N(f)$ for $\mathcal N(g) = g^b g'$, because the coefficients of $f$ have vanishing
$p$-th powers in $\mathfrak C$. Hence every $\mathcal P_l(f)$ is unchanged by Lemma~\ref{lem:invariance}(c), and so is
$G(X)$, a combination of the $\mathcal P_l$ by Theorem~\ref{thm:basis}. The change of the nine free phases is linear and
invertible and multiplies the top coefficient by the $b$-th power of its determinant, that is by $1$. Hence $\mathcal R\, G(X)$ computed with
$\mathsf T$ equals the analogous expression computed with $\mathsf T'$, in $\mathfrak C$.

\emph{Inclusion and exclusion.} A positive degree in $r_e$ requires the variable $Y_e$, so $\Phi = \mathcal R\, G^{\mathrm M}(X)$ satisfies the
hypothesis of Lemma~\ref{lem:extraction}, and $[\prod_e Y_e^p]\, \Phi = \sum_S (-1)^{|S|} \tau_S(\Phi)$. In the ring of $\tau_S$ the
$X_j$ have vanishing $p$-th powers, so the representative does not matter, and the change of the double star is available. If $S$ contains
a position $e$, choose a double star $\mathsf T'$ that avoids $e$. With $\mathsf T'$ the phase at $e$ is free, but it occurs only together
with $Y_e = 0$, so its extraction gives zero. Hence only $S = \emptyset$ remains.
\end{proof}

\subsubsection*{Step 2: four colours}

From now on work in $\mathfrak A$, with the phases as before. By Lemma~\ref{lem:invariance}(c), applied to the ideal generated by the
coefficients of $f$, the series $f$ may replace the moment series in the forms $\mathcal P_l$, since $f(t) \equiv \sum_j X_j t^j/j! \pmod{t^p}$.
Let $V_e = Y_e E(t r_e)$ and $\mathcal F(t) = \Xi_p(V(t))$. Since the phases have vanishing $p$-th powers, $E(t r_e)^k = E(k t r_e)$, so
$V^M = Y^W \prod_{e \in \mathsf U} E(t W_e r_e)$ with $W = M \bmod p$, and
\[
  \mathcal F(t) = \sum_{W \in V} A(W)\, Y^W \prod_{e \in \mathsf U} E(t W_e r_e) .
\]
Over the integers $\partial_{Y_e} \Xi_p = \det(Y)^{p-1} C_e(Y) - Y_e^{p-1} C_e(Y^{[p]})$, where $C_e$ is the cofactor at $e$. In $\mathfrak A$ the
matrix $V(t)^{[p]}$ has all entries $1$, since $Y_e^p = 1$ and $E(t r_e)^p = 1$, and the cofactors of the all-ones $4 \times 4$ matrix vanish.
The chain rule therefore gives
\[
  \mathcal F'(t) = \det(V)^b\, \frac{d}{dt} \det V = f(t)^b f'(t) .
\]

By Lemma~\ref{lem:square-zero}, $\mathcal F(t)^2 = 0$, because $Y_e \mapsto Y_e E(t r_e)$ is a homomorphism of the group algebra. Hence
$\mathcal F \mathcal F' = 0$. By Lemma~\ref{lem:invariance}(a), $(v - w)^p$ divides $\mathcal F'(v) \mathcal F'(w)$; differentiating $j - 2$
times in $w$ and setting $w = v$ gives $\mathcal F' \mathcal F^{(j-1)} = 0$ for $2 \le j < p$, and then $\mathcal F \mathcal F^{(j)} = 0$
follows inductively from the derivative of $\mathcal F \mathcal F^{(j-1)} = 0$. The Taylor expansion of $\mathcal F(w)$ at $v$ up to
degree $p - 1$, with the Hasse derivatives $\mathcal F^{(j)}/j!$, shows that $(v - w)^p$ divides $\mathcal F(v) \mathcal F(w)$, and as in
Lemma~\ref{lem:invariance}(a) $\Delta(u)^p$ divides $\prod_{i=0}^3 \mathcal F(u_i)$, coefficientwise in the phases. In the product, $\tau$
forces $\sum_i W_i = 0$, and the extraction of $r_e^b$ from $\prod_i E(u_i W_{i,e} r_e)$ gives $(\sum_i u_i W_{i,e})^b/b!$. With
$(1/b!)^9 \equiv -1$,
\begin{equation}\label{eq:Q-colours}
  \tau\, \mathcal R \prod_{i=0}^3 \mathcal F(u_i) = - \sum_{\substack{W_0, \dots, W_3 \in V \\ \sum_i W_i = 0}} \prod_i A(W_i)
  \prod_{e \in \mathsf U} \Bigl(\sum_i u_i W_{i,e}\Bigr)^b = \Delta(u)^p\, Q(u)
\end{equation}
with a polynomial $Q$ that is homogeneous of degree $9b - 6p = 3p - 9$, alternating, because the sum is symmetric in $u$, and
translation invariant, because $\sum_i W_i = 0$.

\begin{lemma}\label{lem:colour-sum}
$c_p = \sum_{a, c, d \in \F_p} \Delta(0, a, c, d)\, Q(0, a, c, d)$.
\end{lemma}

\begin{proof}
For field values, $1 - x^b$ is $1$ at $x = 0$ and $0$ elsewhere. Hence $\mathcal C(u) = \sum_{S \subset \mathsf U} (-1)^{|S|} C_S(u)$ with
$C_S(u) = \sum \prod_i A(W_i) \prod_{e \in S} (\sum_i u_i W_{i,e})^b$, the sum over $W_0, \dots, W_3 \in V$ with $\sum_i W_i = 0$. By
\eqref{eq:Q-colours}, $(-1)^9 C_{\mathsf U} = \Delta^p Q$. For $S \ne \mathsf U$, $C_S$ is a multiple of the coefficient of
$\prod_{e \in S} r_e^b \prod_{e \notin S} r_e^0$ in $\tau \prod_i \mathcal F(u_i)$, so $C_S = \Delta^p Q_S$ with $Q_S$ of degree $|S| b - 6p$.
At the points $u = (0, a, c, d) \in \F_p^4$ one has $\Delta^p = \Delta$, and $\Delta Q_S$ has degree at most $8b - 6p + 6 < 3b$. A
monomial with nonzero sum over $\F_p^3$ needs a positive exponent divisible by $b$ in each variable, so $\sum_{a,c,d} C_S(0, a, c, d) = 0$ for
$S \ne \mathsf U$, and $c_p = \sum_{a,c,d} \mathcal C(0, a, c, d) = \sum_{a,c,d} \Delta Q (0, a, c, d)$.
\end{proof}

\subsubsection*{Step 3: the coefficients of the quotient}

The colour sum determines every coefficient of $Q$ below the $p$-th powers.

\begin{proposition}\label{prop:Q-coefficients}
For every exponent vector $e = (e_0, \dots, e_3)$ with $0 \le e_i < p$ and $\sum_i e_i = 3b - 6$,
\[
  [u_0^{e_0} u_1^{e_1} u_2^{e_2} u_3^{e_3}]\, Q = -\frac{c_p}{288}\, \Delta(e), \qquad \Delta(e) = \prod_{i<j} (e_j - e_i) .
\]
In particular $c_p = 0$ if and only if $Q \equiv 0$ modulo $(u_0^p, \dots, u_3^p)$.
\end{proposition}

\begin{proof}
Put $a_i = b - e_i$, so that $\sum_i a_i = b + 6$. Since $Q$ is alternating,
\[
  [u^e]\, Q = \frac1{24}\, [u_0^b \cdots u_3^b]\, Q(u) \det(u_i^{a_j}) ;
\]
both sides vanish if two $e_i$ coincide. Change the coordinates by
$u_0 = t$ and $u_i = t + x_i$ for $i = 1, 2, 3$, put $x_0 = 0$, and use Lemma~\ref{lem:top}, with determinant $1$. By translation invariance
$Q(u) = Q(0, x_1, x_2, x_3)$, so only $[t^b] \det((t + x_i)^{a_j})$ is needed. Before setting $x_0 = 0$ it is alternating in $x_0, \dots, x_3$ of degree $6$, hence
a multiple of $\Delta(x_0, \dots, x_3)$, and expanding $(t + x_i)^{a_j}$ binomially gives
\[
  [t^b] \det\bigl((t + x_i)^{a_j}\bigr) = \det_{0 \le k \le 3,\ j} \binom{a_j}{k}\, \Delta(0, x_1, x_2, x_3)
  = \frac{\Delta(a)}{0!\, 1!\, 2!\, 3!}\, \Delta(0, x_1, x_2, x_3) ,
\]
with $\Delta(a) = \Delta(e)$. By Lemma~\ref{lem:colour-sum}, $c_p = \sum_{x \in \F_p^3} \Delta Q(0, x)$, a polynomial of degree $3b$, so
$[x_1^b x_2^b x_3^b]\, \Delta Q(0, x) = -c_p$. Together $[u^e]\, Q = \frac{1}{24} \cdot \frac{\Delta(e)}{12} \cdot (-c_p)$.
\end{proof}

For $e = (0, b-1, b-2, b-3)$ one has $\Delta(e) \equiv 48$, and Proposition~\ref{prop:Q-coefficients} gives a formula without derivatives,
\begin{equation}\label{eq:derivative-free}
  c_p = -6\, [a^{b-1} c^{b-2} d^{b-3}]\, Q(0, a, c, d) = -6\, [a^{2b} c^{3b} d^{4b}]\; \tau\, \mathcal R\, \mathcal F(0)\, \mathcal F(a)\, \mathcal F(c)\,
  \mathcal F(d) ,
\end{equation}
where for the second form only the diagonal term $a^p c^{2p} d^{3p}$ of $\Delta(0, a, c, d)^p$ reaches the exponents $(2b, 3b, 4b)$.

\begin{proposition}\label{prop:weight-9b}
Let $l = (l_1, \dots, l_4)$ with $1 \le l_i \le b$ and $\sum_i l_i = b + 10$, so that $\mathcal P_l(A)$ has weight $9b$. Then
\begin{equation}\label{eq:weight-9b}
  \tau \mathcal R\, \mathcal P_l(X) = -\frac{\Delta(l)}{288}\, c_p, \qquad \mathcal F_{\mathcal P_l} = \frac{\Delta(l)}{288}\, c_p .
\end{equation}
\end{proposition}

\begin{proof}
By Lemma~\ref{lem:invariance}(b) and $f^b f' = \mathcal F'$, $(\prod_i l_i)\, \mathcal P_l(f) = [u^{b\mathbf 1 - l}] \prod_i \partial_i \mathcal F(u_i)/
\Delta(u)^p$ with $\partial_i = \partial/\partial u_i$. Since $\partial_i \Delta(u)^p = 0$, applying $\tau \mathcal R$ and \eqref{eq:Q-colours} gives
$(\prod_i l_i)\, \tau \mathcal R\, \mathcal P_l = [u^{b\mathbf 1 - l}]\, \partial_0 \cdots \partial_3 Q = \prod_i (p - l_i)\, [u^{p\mathbf 1 - l}]\, Q$, and
$\prod_i (p - l_i) \equiv \prod_i l_i$. Proposition~\ref{prop:Q-coefficients} and $\Delta(p\mathbf 1 - l) = \Delta(l)$ give the first formula. By
Proposition~\ref{prop:independent}, Lemma~\ref{lem:trivial-seeds} and Lemma~\ref{lem:neutral},
$\mathcal F_{\mathcal P_l} = \mathcal F_{\mathcal P_l}((\delta_0)) = -\tau \mathcal R\, \mathcal P_l(X)$, which gives the second.
\end{proof}

\subsection{The phase functional on the lowering kernel}\label{subsec:kernel-functional}

The derivation of Section~\ref{subsec:derivation} transports the values of weight $9b$ to the top form $\Pi = \mathcal P_{(1,2,3,4)}(A)$, through the
projection onto the index moment $0$ of Section~\ref{subsec:sharp}.

\begin{theorem}\label{thm:kernel-functional}
Let $\pi_0 = 1 - (R + T)^b$ and $L(G) = [X_0^4 X_1^b X_2^b X_3^b X_4^b]\, \pi_0 G$, the coefficient taken in the moments. For every
$G \in \mathcal K_4$ and every set $S \subset \F_p$ with five elements,
\[
  \mathcal F_G = c_p\, L(G) = \frac{c_p}{24} \sum_{\substack{\operatorname{supp} m = S \\ \mu(m) = 0}} m!\, [x^m]\, G ,
\]
the sum over the profiles with border $4p$ and all entries less than $p$. On the basis of Theorem~\ref{thm:basis}, $\mathcal F_{\mathcal P_l}$ is
$-\frac38 c_p$ for $l = (1,2,3,4)$, $\frac{\Delta(l)}{288} c_p$ for $\sum_i l_i = b + 10$, and $0$ otherwise.
\end{theorem}

\begin{proof}
\emph{Invariance.} Let $G \in \mathcal K_4$. By Lemma~\ref{lem:stable}, $(R + T) G \in \mathcal K_4$, and by Lemma~\ref{lem:derivation} and
Proposition~\ref{prop:independent}, $\mathcal F_{(R+T)G} = \mathcal E\, \mathcal F_G = 0$, since $\mathcal F_G$ is constant. Hence
$\mathcal F_{(R+T)^b G} = 0$ and $\mathcal F_{\pi_0 G} = \mathcal F_G$. Since $\pi_0$ multiplies each monomial $x^m$ by $0$ or $1$, $\pi_0^2 = \pi_0$
and $L(\pi_0 G) = L(G)$.

\emph{The values of $L$.} A word in $R$ and $T$ of length $b$ with $t$ letters $T$ changes the weight by $(b - t) + t(1 - b) = b(1 - t)$. In the
basis only $\Pi$ has weight $10b$, so by Corollary~\ref{cor:top-coefficient} $L(G)$ is $\frac1{24}$ times the coefficient of $\Pi$ in $\pi_0 G$.
For $\sum_i l_i = b + 10$ the component of weight $10b$ of $\pi_0 \mathcal P_l$ is $-R^b \mathcal P_l = \frac{\Delta(l)}{12}\, \Pi$ by
\eqref{eq:raising-power}, so $L(\mathcal P_l) = \Delta(l)/288$. For a basis form of weight $w < 10b$ with $w \ne 9b$, $\pi_0 \mathcal P_l$ has no
component of weight $10b$, so $L(\mathcal P_l) = 0$. For $\Pi$ the proof of Corollary~\ref{cor:index-moments} with $a = 0$ gives
$\pi_0 \Pi = -9\, \Pi + G'$ with $G' \in \mathcal K_4$ of weights below $10b$, so $L(\Pi) = -\frac38$.

\emph{Comparison.} Let $\Theta = \mathcal F - c_p L$ on $\mathcal K_4$. By Proposition~\ref{prop:independent} and the values of $L$, $\Theta$ vanishes
on the basis forms of weight different from $9b$ and $10b$, and by Proposition~\ref{prop:weight-9b} on those of weight $9b$. Hence
$\Theta(G') = 0$, and by the invariance $\Theta(\Pi) = \Theta(\pi_0 \Pi) = -9\, \Theta(\Pi)$. Since $p \ge 7$, $10$ is a unit, so $\Theta(\Pi) = 0$
and $\Theta = 0$. The second form follows as in the proof of Corollary~\ref{cor:support-sums}, with $r = d = 4$, since $\mathcal K_4$ has no
weight above $10b$ and $\pi_0$ keeps exactly the monomials $x^m$ with $\mu(m) = 0$.
\end{proof}

In particular $c_p = 0$ implies $\mathcal F_G = 0$ for all $G \in \mathcal K_4$.

\begin{proof}[Proof of Theorem~\ref{thm:main}]
The divisibility is Proposition~\ref{prop:p17} for $d = 4$. By Proposition~\ref{prop:independent}, $D_{4p}/p^{17} \equiv -\mathcal F_H$. By
Theorem~\ref{thm:product}, $H = 2304\, \Pi$, and by Theorem~\ref{thm:kernel-functional}, $\mathcal F_H = 2304 \cdot (-\frac38)\, c_p = -864\, c_p$.
\end{proof}

Equivalently, with the second form and Corollary~\ref{cor:index-moments}, $\mathcal F_H = \frac{c_p}{24} \cdot (-9 \cdot 2304)$: the constant
$864 = \frac{2304}{4!} \bigl(\binom 52 - 1\bigr)$ comes from the projection onto the index moment $0$. The first form evaluates the functional on
any element of the kernel without expanding it in the basis.

\subsection{Affine classes, ranks and equidistribution}\label{subsec:collisions}

In the sum $\mathcal C(u)$ the vector $u$ assigns a \emph{colour} $u_i \in \F_p$ to each of the four matrices $W_i$. By
Lemma~\ref{lem:square-zero}, colourings in which two colours coincide contribute nothing.

\begin{lemma}\label{lem:colour-symmetry}
Let $u \in \F_p^4$.
\begin{enumerate}[label=(\alph*)]
\item $\mathcal C(u) = 0$ if two coordinates of $u$ are equal.
\item $\mathcal C(\lambda u + \mu \mathbf 1) = \mathcal C(u)$ for $\lambda \in \F_p^\times$ and $\mu \in \F_p$, where $\mathbf 1 = (1,1,1,1)$, and
$\mathcal C$ is invariant under permutations of the coordinates.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Suppose $u_2 = u_3$; the other cases follow from (b). For fixed $W_0, W_1$ both conditions on $(W_2, W_3)$ depend only
on $S = W_2 + W_3$, so the sum over $(W_2, W_3)$ with $W_2 + W_3 = S$ is $\sum_W A(W) A(S - W) = 0$ by
Lemma~\ref{lem:square-zero}. (b) Since $\sum_i W_i = 0$, the condition $\sum_i u_i W_i = 0$ is unchanged when $u$ is replaced by
$\lambda u + \mu \mathbf 1$. Permuting the coordinates of $u$ permutes the $W_i$.
\end{proof}

By Lemma~\ref{lem:colour-symmetry}, only $x \ne 0$ contributes to \eqref{eq:cp}; scaling by $x^{-1}$ and using
$p - 1 \equiv -1$ gives
\begin{equation}\label{eq:cp-normalised}
  c_p = - \sum_{\substack{x, y \in \F_p \setminus \{0, 1\} \\ x \ne y}} \mathcal C(0, 1, x, y) .
\end{equation}
The ordered pairs $(x, y)$ can be grouped by the class of the set $B = \{0, 1, x, y\}$ under the affine group of
$\F_p$. Since $4$ is a unit, every set has exactly one translate with sum zero. Two such \emph{centred} sets lie in the
same class if and only if they differ by a scaling, and the affine maps that fix a centred set $B$ are the scalings
$\lambda$ with $\lambda B = B$; let $h_B$ be their number. Since the affine group acts
simply transitively on ordered pairs of distinct elements, a class of $4$-element sets yields $24/h_B$ ordered quadruples
$(0, 1, x, y)$ of distinct elements. By Lemma~\ref{lem:colour-symmetry}(b),
\begin{equation}\label{eq:cp-classes}
  c_p = - \sum_{[B]} \frac{24}{h_B}\, \mathcal C(B),
\end{equation}
where $B$ runs over the centred representatives and $\mathcal C(B)$ is $\mathcal C(u)$ for any ordering $u$ of $B$.

The sum also has a description by ranks. For a quadruple with $\sum_i W_i = 0$ the equation $a W_1 + c W_2 + d W_3 = 0$ has
$p^{3 - \rho}$ solutions $(a, c, d)$, where $\rho$ is the rank of $W_1, W_2, W_3$, that is the dimension of the span of $W_0, \dots, W_3$.
Exchanging the summations in \eqref{eq:cp} therefore gives
\[
  c_p = \sum_{\substack{W_0 + \cdots + W_3 = 0 \\ \dim \langle W_0, \dots, W_3 \rangle = 3}} \prod_{i=0}^3 A(W_i)
  = - \sum_{\substack{W_0 + \cdots + W_3 = 0 \\ \dim \langle W_0, \dots, W_3 \rangle \le 2}} \prod_{i=0}^3 A(W_i) ,
\]
where the second form holds because $\sum_{W_0 + \cdots + W_3 = 0} \prod_i A(W_i)$ is the coefficient of the neutral element in $\mathcal A^4 = 0$, by Lemma~\ref{lem:square-zero}. So
$c_p$ is the signed weight of the quadruples of residue classes with sum zero that span a space of the largest possible dimension.

Finally, the colour sum does not change when the condition $\sum_i u_i W_i = 0$ is moved to another target.

\begin{corollary}\label{cor:equidistribution}
For $h, v \in V$ let $C_p(h, v) = \sum_{a,c,d \in \F_p} \sum \prod_i A(W_i)$, the inner sum over $W_0 + \cdots + W_3 = h$ and
$a W_1 + c W_2 + d W_3 = v$. Then $C_p(h, v) = C_p(h, 0)$ for all $h, v$; in particular $C_p(0, v) = c_p$.
\end{corollary}

\begin{proof}
As in the proof of Lemma~\ref{lem:colour-sum}, with $L = \sum_i u_i W_i$ at $u = (0, a, c, d)$, write the condition as
$\prod_{e \in \mathsf U} (1 - (L_e - v_e)^b)$ and expand. The coefficient of the group element $Y^h$ in $\prod_i \mathcal F(u_i)$, that is the sum over the $W_i$ with $\sum_i W_i = h$, is divisible
by $\Delta(u)^p$ as well, in each of its components of fixed degree in the phases. Hence every term of degree $m < 9b$ in $u$ becomes $\Delta$ times a polynomial of degree $m - 6p$ at the points of
$\F_p^4$, and its sum over $a, c, d$ vanishes as before. The only remaining term has degree $9b$ and does not involve $v$.
\end{proof}

Two consequences of the equidistribution are worth stating.

\begin{corollary}\label{cor:independent-quadruples}
In the notation of Corollary~\ref{cor:equidistribution}:
\begin{enumerate}[label=(\alph*)]
\item For every $h \in V$, $\sum \prod_i A(W_i) = 0$, the sum over the quadruples with $W_0 + \cdots + W_3 = h$ and
$\dim \langle W_0, \dots, W_3 \rangle = 4$.
\item Let $\pi: V \to V'$ be a linear map with nonzero kernel, and let $\pi_* A(W') = \sum_{\pi(W) = W'} A(W)$ on $V'$. Then the colour
sum \eqref{eq:cp} formed on $V'$ with $\pi_* A$ in place of $A$ vanishes.
\end{enumerate}
\end{corollary}

\begin{proof}
(a) Exchanging the summations, $C_p(h, v)$ is the sum of $\prod_i A(W_i)$ times the number of $(a, c, d)$ with $a W_1 + c W_2 + d W_3 = v$,
over the quadruples with $\sum_i W_i = h$. Modulo $p$ this number is $1$ for $v = 0$ if $W_1, W_2, W_3$ are independent, and for $v = h$ if
moreover $h$ lies in their span; otherwise it is $0$. Since $h \in \langle W_1, W_2, W_3 \rangle$ if and only if
$W_0 \in \langle W_1, W_2, W_3 \rangle$, the difference $C_p(h, 0) - C_p(h, h)$ is the sum in (a), and it vanishes by
Corollary~\ref{cor:equidistribution}. (b) The colour sum on $V'$ is $\sum_{h, v \in \ker \pi} C_p(h, v) = |\ker \pi| \sum_{h \in \ker \pi} C_p(h, 0)$,
and $|\ker \pi|$ is a positive power of $p$.
\end{proof}

By (b), the colour sum sees the whole residue weight: the same formula applied to the image of $A$ under a linear map with nonzero kernel
gives zero.

\section{Computations}\label{sec:computation}

Throughout this section $p \ge 7$ is a prime, and $a(M)$, $V$, $A$ and $\mathcal C$ are as in Section~\ref{subsec:results}. For
the computations it is convenient to have the weights $a(M)$ for matrices of any size $n$: if $M$ is an $n \times n$ matrix
of nonnegative integers with all row and column sums $p$, write $a_n(M) = [Y^M] \det(Y)^p$, with $Y$ an $n \times n$ matrix
of indeterminates. As in the case $n = 4$, the prime $p$ divides $a_n(M)$ unless $M$ is $p$ times a permutation matrix.

\subsection{The weights}\label{subsec:weights}

The first lemma evaluates $a_n(M)/p$ modulo $p$ by a single cofactor. For a square matrix $M$ let $C_{ij}(M)$ be its
signed cofactor at $(i,j)$, and let $M! = \prod_{k,l} M_{kl}!$.

\begin{lemma}\label{lem:cofactor}
Let $n \ge 2$ and let $M$ be an $n \times n$ matrix of nonnegative integers with all row and column sums $p$.
\begin{enumerate}[label=(\alph*)]
\item If every entry of $M$ is less than $p$, then for all $i, j$
\[
  \frac{a_n(M)}{p} \equiv (-1)^n\, \frac{C_{ij}(M)}{M!} \pmod p .
\]
In particular $a_n(M)/p \not\equiv 0 \pmod p$ if and only if $M$ has rank $n - 1$ over $\F_p$.
\item If $M_{ij} = p$, then $a_n(M) = (-1)^{i+j} a_{n-1}(M')$, where $M'$ is obtained from $M$ by deleting row $i$ and
column $j$.
\end{enumerate}
\end{lemma}

The proof uses the following description of $\det(Y)^{p-1}$ modulo $p$. Let $b = p - 1$ and let $T$ be an $n \times n$
table with all row and column sums $b$. Then
\begin{equation}\label{eq:det-b}
  [Y^T] \det(Y)^b \equiv \frac{(b!)^n}{T!} \pmod p .
\end{equation}
This is Glynn's formula \cite[Section~3 and Theorem~3.1]{Glynn}: the modular determinant $\det_p(A)$, which is $(-1)^n$ times the
sum of $A^T/T!$ over the tables $T$ with all row and column sums $p - 1$, equals $\det(A)^{p-1}$; note that
$(b!)^n \equiv (-1)^n$. For completeness, here is a short derivation from Lemma~\ref{lem:top}. Let $\phi(Y)$ be the coefficient of $z_1^b \cdots z_n^b$ in
\[
  \prod_{i=1}^n \Bigl(\sum_j y_{ij} z_j\Bigr)^b ,
\]
computed modulo the $z_j^p$. By Lemma~\ref{lem:top} over the field $\F_p(Y)$, with $G = Y$, $\phi(Y) = \det(Y)^b \phi(I) = \det(Y)^b$. Expanding each factor
$(\sum_j y_{ij} z_j)^b$ by the multinomial theorem
gives $\phi(Y) = \sum_T (b!)^n\, Y^T / T!$, and \eqref{eq:det-b} follows.

\begin{proof}[Proof of Lemma~\ref{lem:cofactor}]
(a) Choose $(i,j)$ with $M_{ij} > 0$. Differentiating $\det(Y)^p$ with respect to $y_{ij}$ over the integers gives
$p \det(Y)^b C_{ij}(Y)$, where $C_{ij}(Y)$ is the cofactor of the generic matrix. Let $E_{ij}$ be the matrix with a single
entry $1$ at $(i,j)$. Comparing the coefficients of $Y^{M - E_{ij}}$ gives
\[
  M_{ij}\, \frac{a_n(M)}{p} = [Y^{M - E_{ij}}]\, \det(Y)^b\, C_{ij}(Y)
  = \sum_{\sigma(i) = j} \sgn(\sigma)\, [Y^{M - P_\sigma}] \det(Y)^b ,
\]
where $P_\sigma$ is the permutation matrix of $\sigma$ and the coefficient is zero when $M - P_\sigma$ has a negative entry.
By \eqref{eq:det-b} each term is congruent to $\sgn(\sigma) (b!)^n \prod_k M_{k\sigma(k)} / M!$ modulo $p$, and the sum of
$\sgn(\sigma) \prod_k M_{k\sigma(k)}$ over the permutations with $\sigma(i) = j$ is $M_{ij} C_{ij}(M)$. Since
$0 < M_{ij} < p$ and $b! \equiv -1$ by Wilson's theorem, the congruence follows for this $(i,j)$. Over $\F_p$ the vector of
ones lies in the kernel of $M$ and of its transpose. If $M$ has rank $n - 1$, its adjugate is therefore a nonzero multiple of
the all-ones matrix, and if the rank is smaller the adjugate is zero. In both cases all cofactors of $M$ agree modulo $p$,
which gives the statement for every $(i,j)$.

(b) Row $i$ and column $j$ of $M$ have no other nonzero entry. In each of the $p$ factors of $\det(Y)^p$ the term must
therefore use $y_{ij}$, and its other entries form a term of the determinant of the minor at $(i,j)$, with the sign
$(-1)^{i+j}$. Hence $a_n(M) = ((-1)^{i+j})^p a_{n-1}(M') = (-1)^{i+j} a_{n-1}(M')$, as $p$ is odd.
\end{proof}

The lemma determines $A$ on all of $V$. Let $W \in V$ and let $\bar W$ be the integer matrix whose entries are the
representatives of the entries of $W$ in $\{0, 1, \dots, p-1\}$. The row and column sums of $\bar W$ are multiples of $p$.
A matrix $M$ with all row and column sums $p$ and $M \equiv W$ is obtained from $\bar W$ by changing some zero entries into $p$, and
such an entry forces its row and column of $\bar W$ to be zero.

\begin{corollary}\label{cor:weight-cases}
Let $W \in V$.
\begin{enumerate}[label=(\alph*)]
\item If all row and column sums of $\bar W$ are $p$, then $A(W) \equiv C_{44}(\bar W)/\bar W! \pmod p$, and $A(W) \ne 0$ if
and only if $W$ has rank $3$.
\item If $\bar W$ has exactly one zero row $i$ and one zero column $j$, and all other row and column sums are $p$, then
$A(W) \equiv -(-1)^{i+j}\, C(\bar W')/\bar W'! \pmod p$, where $\bar W'$ is the $3 \times 3$ matrix obtained by deleting
row $i$ and column $j$ and $C(\bar W')$ is any of its cofactors.
\item In all other cases $A(W) = 0$.
\end{enumerate}
\end{corollary}

\begin{proof}
In case (a) the only lift is $M = \bar W$, and Lemma~\ref{lem:cofactor}(a) with $n = 4$ applies. In case (b) the only lift
puts $p$ at $(i,j)$, and Lemma~\ref{lem:cofactor}(b) and then (a) with $n = 3$ give the formula. If some line of
$\bar W$ has sum at least $2p$, there is no lift. Otherwise all row and column sums of $\bar W$ are $0$ or $p$, and counting the
total sum by rows and by columns shows that the numbers of zero rows and zero columns agree, say both are $k$. The lifts
correspond to the bijections between the zero rows and the zero columns. If $k \ge 3$, every lift is of the form $pP$ and
is excluded. If $k = 2$, there are two lifts. In both, every factor of $\det(Y)^p$ uses the two full entries and a term of
the complementary $2 \times 2$ minor, and the two Laplace signs of the full entries are opposite. Since $p$ is odd, the two
coefficients cancel.
\end{proof}

\subsection{Pairs of rows}\label{subsec:row-pairs}

For four distinct colours $u$ the sum $\mathcal C(u)$ has $p^{18}$ terms. Lemma~\ref{lem:row-pairs} reduces it to sums over pairs of rows, and this
reduction made the computation at $p = 31$ possible. Let $L = \{x \in \F_p^4 : \sum_j x_j = 0\}$; a matrix $W \in V$ has its four rows in $L$. Call a row
$x \in L$ \emph{admissible} if it is zero or the representatives of its entries in $\{0, \dots, p-1\}$ add up to $p$, and put
$r(x) = 1/\prod_j \bar x_j!$ for admissible $x$ and $r(x) = 0$ otherwise. For $s \in L$, $s \ne 0$, let $h$ be the first of the
coordinates $1, 2, 3$ with $s_h \ne 0$, let $v_s = -\mathbf 1 + 4 e_h \in L$, and let $(h, j, k)$ be a cyclic order of $1, 2, 3$. Put
\[
  a_s(x, y) = x + (\mathbf 1_{x = 0} - \mathbf 1_{y = 0})\, v_s, \qquad
  q_s(a) = (s_h a_j - s_j a_h,\ s_h a_k - s_k a_h) .
\]

\begin{lemma}\label{lem:row-pairs}
Let $W \in V$ have rows $x, y, z, w$, and put $s = x + y = -z - w$. If $s = 0$, then $A(W) = 0$. Otherwise
\[
  A(W) = -\frac{r(x)\, r(y)\, r(z)\, r(w)}{s_h}\, \det\bigl(q_s(a_s(x,y)),\ q_s(a_{-s}(z,w))\bigr) ,
\]
where $v_{-s} = v_s$ and $q_{-s}$ is replaced by $q_s$.
\end{lemma}

\begin{proof}
Expanding shows $\det(q_s(a), q_s(b)) = s_h \cdot s \cdot (a \times b)$ for the first three coordinates, so the right side is
$r(x) r(y) r(z) r(w) \det(a; s; b)$, with the $3 \times 3$ determinant of the first three coordinates of the rows $a = a_s(x,y)$, $s$,
$b = a_{-s}(z,w)$. Compare with Corollary~\ref{cor:weight-cases}. If a row of $\bar W$ has sum at least $2p$, both sides vanish.
If $s = 0$, the rows lie in at most two directions and all cofactors vanish; a zero row would force its partner to vanish too. Let
$s \ne 0$. Without zero rows, $\det(a; s; b) = \det(x; y; z)$ is the cofactor $C_{44}(\bar W)$. If it is nonzero, $W$ has rank $3$, so no
column of $\bar W$ vanishes, and the column sums of $\bar W$ are four positive multiples of $p$ with total $4p$, hence all equal to $p$;
this is case (a). With two zero rows, one lies in each pair, both arguments are $\pm v_s$ modulo $s$, and both sides vanish. With
exactly one zero row the column sums of $\bar W$ are multiples of $p$ with total $3p$, so some column $j$ vanishes; if two vanish,
the rank is at most one and both sides vanish, and otherwise this is case (b). If the zero row is $x$, then $y = s$, $a = v_s$, and
$s_j = 0$, so $j \ne h$ and $(v_s)_j = -1$. For $j \le 3$, expanding $\det(v_s; s; z)$ along column $j$ gives
$(-1)^{1+j}(-1)$ times the $2 \times 2$ minor of $s, z$ in the other two of the columns $1, 2, 3$, which is the formula of case (b);
for $j = 4$ one adds the first two columns to the third, which becomes $(1, 0, 0)^{\mathsf T}$ because the rows lie in $L$. The other
positions of the zero row follow from $a_s(y, x) = s - a_s(x, y)$, which changes the sign of both sides, and from exchanging the two
pairs, which preserves both sides.
\end{proof}

Now fix four distinct colours $u = (u_0, \dots, u_3)$. In $\mathcal C(u)$ the conditions $\sum_i W_i = 0$ and $\sum_i u_i W_i = 0$ hold row by row.
For a spatial row index, the four rows of the matrices $W_0, \dots, W_3$ form a \emph{state} $X = (x_0, \dots, x_3) \in L^4$ with
$\sum_i x_i = \sum_i u_i x_i = 0$; it is determined by $x_0, x_1$ through
\[
  x_2 = \alpha x_0 + \beta x_1, \quad x_3 = -(1 + \alpha) x_0 - (1 + \beta) x_1, \qquad
  \alpha = \frac{u_3 - u_0}{u_2 - u_3}, \quad \beta = \frac{u_3 - u_1}{u_2 - u_3} .
\]
Put $r_*(X) = \prod_i r(x_i)$. The four spatial rows are states $X, Y, Z, W$ with $X + Y + Z + W = 0$, which expresses the zero column
sums. For a state $S = (s_i)$ with all $s_i \ne 0$ let $Q_i = q_{s_i}$ and $v_i = v_{s_i}$, and define the tensors with $16$ components
\[
  T_S^{\pm} = \sum_{X + Y = \pm S} r_*(X)\, r_*(Y) \bigotimes_{i=0}^3 Q_i\bigl(x_i + (\mathbf 1_{x_i = 0} - \mathbf 1_{y_i = 0})\, v_i\bigr) ,
\]
with the same projections $Q_i$ for both signs.

\begin{proposition}\label{prop:blocks}
For four distinct colours,
\[
  \mathcal C(u) = \sum_S \frac{\sum_{I \in \{0,1\}^4} (-1)^{|I|}\, (T_S^+)_I\, (T_S^-)_{\bar I}}{\prod_i s_{i,h(i)}} ,
\]
the sum over the states $S$ with all $s_i \ne 0$, where $\bar I = \mathbf 1 - I$ and $h(i)$ is the pivot of $s_i$.
\end{proposition}

\begin{proof}
Group the terms of $\mathcal C(u)$ by $S = X + Y$. By Lemma~\ref{lem:row-pairs}, $\prod_i A(W_i)$ is $\prod_i (-1/s_{i,h(i)})$ times the product of
the four determinants of $2 \times 2$ matrices, and $\det(q, q') = \sum_{I \in \{0,1\}} (-1)^I q_I q'_{1-I}$. Multiplying out and
summing over the pairs $X + Y = S$ and $Z + W = -S$ gives the formula; the four signs $-1$ have product $1$. States with some
$s_i = 0$ contribute nothing by the lemma.
\end{proof}

Only states with $s_i \ne 0$ and both $s_i$ and $-s_i$ of representative sum at most $2p$ occur, since they are sums of two
admissible rows. The value of the inner sum over the second colour is unchanged under the $24$ simultaneous permutations of the
spatial columns, which multiply each $A(W_i)$ by the same sign, and under $S \mapsto -S$, which exchanges the two pairs of rows.
One may therefore normalise the first colour $s_0$ under these operations and weight it with its orbit length; at $p = 31$ there are
$590$ such blocks. Exchanging $X$ and $Y$ negates all four projections, since $Q_i(s_i) = 0$, and leaves the tensors unchanged, so each
unordered pair is counted once with the factor $2$; the diagonal pairs $X = Y = S/2$ contribute nothing, since then the indicators cancel
and $Q_i(s_i/2) = 0$.

I carried out the computation with two programs. The first evaluates Proposition~\ref{prop:blocks} block by block as described. The
second uses the same reduction, but evaluates the pairing through $2 \times 2$ minors, with another free colour, the opposite
orientation of the blocks and the opposite order of the pairs. For $p \le 13$ a third program sums over all six coordinates of the pair
sum at once. For $7 \le p \le 31$ the first program gives the values of Theorem~\ref{thm:values}, and the second program agrees with it
in every class for every one of these primes; at $p = 31$, with four threads, it takes about two minutes per class on a laptop. For
$p = 7, 11, 13$ the third program agrees as well. In addition, $c_7 = 0$ and $c_{11} = 3$ were obtained earlier from the value at the trivial seeds of the form $\mathcal P_{(b,2,3,5)}(A)$
(Lemma~\ref{lem:trivial-seeds}) by other finite reductions, before the four-colour formula was available. The programs, the class values $\mathcal C(B)$
for all eight primes and instructions for reproducing the computation are provided as ancillary files.

By \eqref{eq:cp-classes}, $c_p$ is a weighted sum over the affine classes of four-element subsets of $\F_p$. For $p = 31$
there are $38$ classes; Table~\ref{tab:classes31}
lists them with the values $\mathcal C(B)$. The sum of $(24/h_B)\, \mathcal C(B)$ over the table is $11748 = 379 \cdot 31 - 1$, hence
$c_{31} = 1$ and, by Theorem~\ref{thm:main}, $D_{124}/31^{17} \equiv 864 \equiv 27 \pmod{31}$.

\begin{table}[ht]
\centering
\small
\begin{tabular}{lrrlrr}
\toprule
$B$ & $24/h_B$ & $\mathcal C(B)$ & $B$ & $24/h_B$ & $\mathcal C(B)$\\
\midrule
$\{0,1,2,28\}$ & $24$ & $17$ & $\{1,3,8,19\}$ & $24$ & $22$\\
$\{0,1,3,27\}$ & $24$ & $18$ & $\{1,3,12,15\}$ & $24$ & $3$\\
$\{0,1,4,26\}$ & $24$ & $21$ & $\{1,3,13,14\}$ & $24$ & $0$\\
$\{0,1,5,25\}$ & $8$ & $15$ & $\{1,3,28,30\}$ & $12$ & $0$\\
$\{0,1,11,19\}$ & $24$ & $26$ & $\{1,4,6,20\}$ & $24$ & $14$\\
$\{1,2,3,25\}$ & $24$ & $9$ & $\{1,4,9,17\}$ & $24$ & $26$\\
$\{1,2,4,24\}$ & $24$ & $5$ & $\{1,4,11,15\}$ & $24$ & $30$\\
$\{1,2,5,23\}$ & $24$ & $3$ & $\{1,4,27,30\}$ & $12$ & $24$\\
$\{1,2,6,22\}$ & $24$ & $9$ & $\{1,4,28,29\}$ & $24$ & $19$\\
$\{1,2,7,21\}$ & $24$ & $22$ & $\{1,5,6,19\}$ & $24$ & $18$\\
$\{1,2,8,20\}$ & $24$ & $18$ & $\{1,5,26,30\}$ & $12$ & $15$\\
$\{1,2,9,19\}$ & $24$ & $19$ & $\{1,6,9,15\}$ & $24$ & $23$\\
$\{1,2,10,18\}$ & $24$ & $20$ & $\{1,6,10,14\}$ & $24$ & $9$\\
$\{1,2,11,17\}$ & $24$ & $5$ & $\{1,6,27,28\}$ & $24$ & $24$\\
$\{1,2,13,15\}$ & $24$ & $4$ & $\{1,7,10,13\}$ & $24$ & $15$\\
$\{1,2,29,30\}$ & $12$ & $27$ & $\{1,7,24,30\}$ & $12$ & $4$\\
$\{1,3,4,23\}$ & $24$ & $18$ & $\{1,11,20,30\}$ & $12$ & $7$\\
$\{1,3,5,22\}$ & $24$ & $8$ & $\{1,12,19,30\}$ & $12$ & $16$\\
$\{1,3,7,20\}$ & $24$ & $6$ & $\{1,14,18,29\}$ & $24$ & $7$\\
\bottomrule
\end{tabular}
\caption{The $38$ classes of four-element subsets $B \subset \F_{31}$ under affine maps, normalised to sum zero, with the
number $24/h_B$ of ordered pairs $(x, y)$ in \eqref{eq:cp-normalised} that they represent and the value $\mathcal C(B) \bmod 31$.}
\label{tab:classes31}
\end{table}

\subsection{Formalisation}\label{subsec:lean}

All numbered statements of Sections~\ref{sec:gram} to~\ref{sec:rem}, and Theorems~\ref{thm:main}, \ref{thm:values},
\ref{thm:intro-product} and~\ref{thm:intro-blocks} and Corollary~\ref{cor:124}, are formalised in Lean~4 with Mathlib, both at release
v4.34.0, and checked by the Lean kernel; the formal proofs use only the axioms of propositional extensionality, choice and quotient
soundness. The formal statements use the coefficient $D_n$ of Section~\ref{sec:introduction} and, for Corollary~\ref{cor:124}, the
difference $L_n^e - L_n^o$, linked by a formal proof of Janssen's identity.

Two inputs are not formalised. First, the class values $\mathcal C(B)$ of the eight primes of Theorem~\ref{thm:values}, computed as
described in this section (Table~\ref{tab:classes31} for $p = 31$), enter as explicit hypotheses; from them the formal proof derives the
multiplicities $24/h_B$, the covering of the ordered pairs $(x, y)$ of \eqref{eq:cp-normalised} by the classes, the values of $c_p$ and of
$D_{4p}/p^{17}$, and Corollary~\ref{cor:124}. Proposition~\ref{prop:blocks}, the formula that the programs evaluate, is formalised; the
programs are not. Second, Corollary~\ref{cor:schaper} is formalised for the $p$-adic valuation of the greatest common divisor of the
numbers $G_s(T)$, and its identification with the $p$-Schaper number is taken from \cite[Proposition~3.6]{Fayers} and \cite[Section~3.2]{Ercan2}; the consequence of
Corollary~\ref{cor:124} for the orders up to $206$ rests on \cite{AT2p}.

Several formal proofs follow other routes than the text, with the same statements. For example, Theorem~\ref{thm:basis} is proved with a
triangular pairing matrix instead of the dimension count, the Frobenius root of Lemma~\ref{lem:Q-minors} comes from an exact identity over
$\Z$, and the double star formula of Theorem~\ref{thm:double-star} is derived on binary arrays of size $d \times d$. The sources
accompany this paper as ancillary files and are checked with \texttt{lake build}.

\section{The universal sequence and open problems}\label{sec:rem}

\subsection{A universal sequence}\label{subsec:universal}

The residue $c_p$ can be written as a coefficient of a fixed power series, in which $p$ enters only through the exponents. Let
$Y = (y_{ij})$ and $R = (r_{ij})$ be $3 \times 3$ matrices of variables, and put
\[
  g(t) = \det_{1 \le i, j \le 3} \bigl(y_{ij}\, e^{t r_{ij}} - 1\bigr), \qquad
  \Psi = g(0)\, g(a)\, g(c)\, g(d), \qquad \Theta = g'(0)\, g'(a)\, g'(c)\, g'(d)
\]
with three further variables $a, c, d$. For $n \ge 1$ let
\[
  T_n = (n!)^9 \Bigl[\prod_{i,j} y_{ij}^{n+1} r_{ij}^n \cdot a^{2n-1} c^{3n-1} d^{4n-2}\Bigr]\, \Theta\, \Psi^n .
\]

\begin{proposition}\label{prop:universal}
The numbers $T_n$ are integers, and for every prime $p \ge 7$
\[
  c_p \equiv -\frac{T_{p-1}}{45}, \qquad \frac{D_{4p}}{p^{17}} \equiv -\frac{96}{5}\, T_{p-1} \pmod p .
\]
\end{proposition}

\begin{proof}
The variable $r_{ij}$ enters $\Theta \Psi^n$ only through the factors $e^{t r_{ij}}$ and their derivatives in $t$. In the coefficient of
$r_{ij}^n$ the denominators are therefore products $\prod_l k_l!$ with $\sum_l k_l \le n$, which divide $n!$; this gives $T_n \in \Z$.

Let $n = b$ and $\Gamma_p = T_b/(b!)^9 \equiv -T_b$. Each $r_{ij}$ has total degree $b < p$ in the extracted monomial, so $\Gamma_p$ is a
$p$-integral rational number whose reduction does not change if $e^z$ is replaced by $E(z) = \sum_{k \le b} z^k/k!$. Let $g_E$ be $g$ with this
replacement, a polynomial in $t$, and $\mathcal N(t) = g_E(t)^b g_E'(t)$; then $\Gamma_p \equiv [\prod y_{ij}^p r_{ij}^b\, a^{2b-1} c^{3b-1}
d^{4b-2}]\, \mathcal N(0) \mathcal N(a) \mathcal N(c) \mathcal N(d)$. Let $\Omega = \mathcal P_{(b,2,3,5)}(A) = P_1(A) P_{2b}(A) P_{3b}(A) P_{4b-1}(A)$, a form of weight $9b$ in $\mathcal K_4$. By the definition of
the $P_n$ with $n = 1, 2b, 3b, 4b - 1$, whose product is congruent to $-30$, one has $\Omega(A) = -\frac1{30} [u_1^{2b-1} u_2^{3b-1} u_3^{4b-2}]\, \mathcal N_A(0) \mathcal N_A(u_1) \mathcal N_A(u_2)
\mathcal N_A(u_3)$ for every polynomial $A$ with nilpotent coefficients, where $\mathcal N_A = A^b A'$.

Pass to the $4 \times 4$ setting of Section~\ref{subsec:descent}, with $f(t) = \det(Y_e E(t r_e))$ as a polynomial in $t$; by the Schur
complement at the corner it corresponds to $g_E$. Let $\Phi = \mathcal R \Omega^{\mathrm M}(X)$ and let $\Phi'$ be $\mathcal R$ applied to the
expression above with $A = f$. In $\F_p[Y, r]/((\det Y)^p, r_e^p)$ all coefficients of $f$ have vanishing $p$-th powers and
$f \equiv \sum_j X_j t^j/j!$ modulo $t^p$, so $\Phi \equiv \Phi'$ there by Lemma~\ref{lem:invariance}(c); after the extraction $\mathcal R$ the
difference is a multiple of $(\det Y)^p$. Both satisfy the hypothesis of Lemma~\ref{lem:extraction}, so
$[\prod_e Y_e^p]\, \Phi = [\prod_e Y_e^p]\, \Phi' = -\Gamma_p/30$. By Lemma~\ref{lem:neutral} and \eqref{eq:weight-9b} with
$\Delta(b, 2, 3, 5) \equiv \Delta(-1, 2, 3, 5) = 432$, $[\prod_e Y_e^p]\, \Phi = \tau \mathcal R\, \Omega(X) = -\frac32 c_p$, so $\Gamma_p = 45\, c_p$,
and the second congruence follows from Theorem~\ref{thm:main}, since $864/45 = 96/5$.
\end{proof}

In the form of a constant term, $c_p \equiv \frac1{45} \operatorname{CT}(\mathcal B \mathcal L^{p-1})$ with the Laurent series
\[
  \mathcal L = \frac{\Psi}{a^2 c^3 d^4 \prod_{i,j} y_{ij} r_{ij}}, \qquad \mathcal B = \frac{a c d^2\, \Theta}{\prod_{i,j} y_{ij}} ,
\]
neither of which depends on $p$. The question whether $c_p \ne 0$ is thus the question whether $p \nmid T_{p-1}$ for the single integer sequence $(T_n)$.

\subsection{Beyond four blocks}\label{subsec:beyond}

For even $d \ge 6$ the first residue of the block reduction vanishes (Corollary~\ref{cor:2kp}), and the first digit that might be nonzero
is that of $D_{dp}/p^{e_d + 1}$. Among the even orders up to $400$ that were open (Section~\ref{subsec:background}), $124 = 4 \cdot 31$ is settled
here. For $208 = 16 \cdot 13$ and $220 = 20 \cdot 11$ the condition $p > d + 1$ fails for every factorisation. For $304 = 16 \cdot 19$
Corollary~\ref{cor:2kp} gives $19^{168} \mid D_{304}$, and for $328 = 8 \cdot 41$ it gives $41^{52} \mid D_{328}$; the residues of
$D_{304}/19^{168}$ and $D_{328}/41^{52}$ modulo the prime are the first digits that the present reduction does not determine. At $d = 4$,
Theorem~\ref{thm:kernel-functional} shows that for $c_p = 0$, as at $p = 7$ and $p = 17$, the phase functional vanishes on the whole
lowering kernel $\mathcal K_4$; a description of the next digit through the same functional would therefore need forms outside the kernel. 
This raises the following questions: which terms survive the weight cancellation for $d \ge 6$; whether the next digit can be expressed through
the lowering kernel and the first weighted coefficients, as the first one at $d = 4$; and whether the first possibly nonzero digit has a
uniform description for all even $d$.

\subsection{Open problems}\label{subsec:open}

The hypothesis $p \ge 7$ cannot be dropped in the proof. At $p = 5$ the only profile with border $20$ and all entries less than $5$ is the
constant profile $4 \cdot \mathbf 1$, so Corollary~\ref{cor:support-sums} gives $h_{20}(4 \cdot \mathbf 1) = \varepsilon_4 \equiv 4 \pmod 5$, and the
conclusion of Lemma~\ref{lem:four-J} fails.
Theorem~\ref{thm:main} reduces the order $4p$ to a single residue, but it does not decide every order by itself: $c_p$ vanishes at
$p = 7$ and $p = 17$. At these primes it only gives $p^{18} \mid D_{4p}$, and a nonvanishing result would need the next $p$-adic digit.
Both orders, $28$ and $68$, are covered by earlier results. The two zeros are of different kinds. At $p = 7$ both affine classes of
\eqref{eq:cp-classes} have $\mathcal C(B) = 0$. At $p = 17$ ten of the eleven class values are nonzero, and the zero comes from cancellation in the
weighted sum, which is $1530 = 90 \cdot 17$. I do not know whether $c_p$ vanishes for infinitely many primes; the eight values of
Theorem~\ref{thm:values} are too few to suggest a law.

For the orders $2p$ the analogous residue is the Wolstenholme quotient, $D_{2p}/p^6 \equiv 5 W_p$ \cite{AT2p}, a quantity of classical
number theory with a closed form. For $4p$ no such interpretation is known. Proposition~\ref{prop:universal} replaces the definition
\eqref{eq:cp} by the single integer sequence $T_n$, which does not depend on $p$, and \eqref{eq:derivative-free} gives a form without
derivatives; the evaluation of Proposition~\ref{prop:blocks} costs about $p^{14}$ operations. None of these establishes nonvanishing for infinitely many primes, and three problems remain open:
\begin{enumerate}[label=(\arabic*)]
\item to evaluate $T_{p-1}$ modulo $p$ in terms of classical arithmetic quantities;
\item to describe the primes $p$ with $p \mid T_{p-1}$, that is with $c_p = 0$;
\item to determine the next $p$-adic digit of $D_{4p}$ when $c_p = 0$.
\end{enumerate}
The first order $4p$ not covered by the results cited in Section~\ref{sec:introduction} is $428 = 4 \cdot 107$.

\section*{Use of AI}
AI tools (Claude by Anthropic and Codex by OpenAI) were used in the course of this research to explore mathematical
ideas, develop and check proofs, implement and test computations, and prepare the manuscript. The author critically
reviewed the mathematical arguments and references, cross-checked them with the Lean formalisation described in
Section~\ref{subsec:lean} and the computer-assisted results as described in Section~\ref{sec:computation}, and takes full
responsibility for the content.

\bibliographystyle{plainurl}
{\small\raggedright\bibliography{references}}
\end{document}